\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}
\hypersetup{
  pdftitle={Superquadratic All-Affine F2-Rigidity and Exponential Approximate Real Rank for Depth-Three Majority Circuits},
  pdfauthor={Zachary A. Hampton and Bilal Khan}
}

\newcommand{\idunderscore}{\textunderscore\penalty0\hskip0pt\relax}
\DeclareRobustCommand{\id}[1]{{\ttfamily\let\_\idunderscore #1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Bit}{\mathbb{F}_2}
\newcommand{\MAJ}{\mathrm{MAJ}}
\newcommand{\rk}{\operatorname{rk}_2}
\newcommand{\rankR}{\operatorname{rank}_{\mathbb{R}}}
\newcommand{\rankFp}{\operatorname{rank}_{\mathbb{F}_p}}
\newcommand{\ar}{\mathrm{ar}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\dHam}{d_{\mathrm{Ham}}}
\newcommand{\normcirc}[1]{\|#1\|_{\R/\Z}}
\newcommand{\Nmat}{N_{\mathrm{mat}}}

\begin{document}

\preprinttitle{Superquadratic All-Affine $\Bit$-Rigidity and\\
Exponential Approximate Real Rank for\\
Depth-Three Majority Circuits}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
Fix integers $\alpha\ge 4$ and $A\ge 0$, and fix $0\le\delta<1$.
Set $R=n^\alpha$ and $D=2^{\lfloor 3\lfloor\log_2 n\rfloor/2\rfloor-200}$.
For every sufficiently large $n$ there is a full-row-rank $H\in\mathbb{F}_2^{n\times R}$ such that
$G_H(w)=(-1)^{\lfloor |H^\top w|/D\rfloor}$ is computed by a nonuniform depth-three majority circuit ($\mathrm{MAJ}^3$) with polynomially many wires.
One choice of $H$ works on every injective affine chart $w=w_0+L_x x+L_y y$ with at least $\lfloor n/8\rfloor$ bits per side.
On each chart, for every $\gamma\in[n^{-A},1]$, a binary matrix $Q$ whose sign pattern $(-1)^Q$ has absolute correlation at least $\gamma$ with $G_H$ must satisfy
$\operatorname{rank}_{\mathbb{F}_2}(Q)+2=\Omega(\gamma\sqrt{nR/\log(2/\gamma)})$.
This holds even with arbitrary real row and column factors of magnitude at most one.
On every such chart the sign matrix of $G_H$ has entrywise $\delta$-approximate real rank and $\delta$-approximate $\gamma_2$-norm both at least $2^{n/65536}$.
At constant correlation the binary rank lower bound grows as $n^{(\alpha+1)/2}$, superquadratic exactly when $\alpha>3$.
To exceed a prescribed power $(\log N)^c$ for matrix side length $N=2^{\Theta(n)}$, we choose $\alpha>2c-1$ within the stated range.
Lean 4 verifies this joint existence theorem.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Can a small majority circuit produce a table that is hard to approximate even when the approximator chooses how to split the input?
For an $n$-bit sign function $G$, the split determines a matrix
\begin{equation}
  F(x,y)=G(w_0+L_x x+L_y y),\qquad
  x\in\Bit^{b_1},\quad y\in\Bit^{b_2},\quad [L_x\ L_y]\ \text{injective}.
  \label{eq:intro-chart}
\end{equation}
The offset and the two linear maps can be chosen after seeing $G$.
This freedom matters. If $G(w)=f(Pw)$ with $\operatorname{rank}(P)\le n/4$, a chart can place both input blocks inside $\ker P$ and make the table constant, regardless of its behavior on a fixed coordinate split.

Our construction reads one bit of a Hamming weight.
Choose an $n\times R$ binary matrix $H$ and a power of two $D=2^r$, and put
\begin{equation}
  S(w)=|H^\top w|,\qquad
  G_H(w)=\psi(S(w))=(-1)^{\lfloor S(w)/D\rfloor}
        =(-1)^{\mathrm{bit}_r(S(w))}.
  \label{eq:intro-GH}
\end{equation}
Each column of $H$ specifies a parity of the input. We count how many of those parities equal one and return a sign that switches at every multiple of $D$. Section~\ref{sec:maj3-realization} shows how to implement both operations in three layers of majority gates.
We choose $H$ by the probabilistic method and hardwire it into the circuit at each length. We give no deterministic algorithm for selecting a good $H$.

The two approximation problems use different encodings of this table. Over $\Bit$ we ask how well a low-rank matrix predicts the output \emph{bit} on average. Over $\R$ we ask how well a low-rank matrix or a factorization with short vectors approximates the output \emph{sign} at every entry.
The same circuit must resist all these approximations, even if each uses a different chart.

\newpage
\subsection{One code for all charts}
\label{sec:intro-results}

Write $\rk(Q)$ for the binary rank of a bit matrix $Q$.
For a sign matrix $F$, let $\ar_\delta(F)$ and $g_\delta(F)$ be the least real rank and least factorization norm $\gamma_2$, respectively, among real matrices within $\delta$ of $F$ in every entry (Section~\ref{sec:defs}).
All averages over a chart use independent uniform $x,y$.

\begin{theorem}[Joint existence on the certified dyadic schedule]
\label{thm:joint}
Fix integers $\alpha\ge 4$, $A\ge 0$ and a real $0\le\delta<1$. Put
\[
 R=n^\alpha,\qquad b_*=\lfloor n/8\rfloor,\qquad
 D=2^{\lfloor 3\lfloor\log_2 n\rfloor/2\rfloor-200}.
\]
There are constants $c_1=c_1(\alpha,A)>0$ and $n_0=n_0(\alpha,A,\delta)$ such that for each $n\ge n_0$ there exists a full-row-rank $H\in\Bit^{n\times R}$ with the following properties.
An unweighted $\MAJ^3$ circuit with at most $3Rn^2+6\lfloor R^2 n/D\rfloor+2$ wires computes $G_H$.
On every chart~\eqref{eq:intro-chart} with $b_1,b_2\ge b_*$, the matrix $F$ of $G_H$ satisfies
\begin{equation}
  \ar_\delta(F)\ge 2^{n/65536},\qquad g_\delta(F)\ge 2^{n/65536}.
  \label{eq:joint-real}
\end{equation}
Simultaneously, for every real $\gamma\in[n^{-A},1]$, every binary matrix $Q$ and all real functions $V,W$ with $|V|,|W|\le 1$,
\begin{equation}
  \left|\E_{x,y}\big[F(x,y)(-1)^{Q(x,y)}V(x)W(y)\big]\right|\ge\gamma
  \quad\Longrightarrow\quad
  \rk(Q)+2\ge c_1\gamma\sqrt{\frac{nR}{\log(2/\gamma)}}.
  \label{eq:joint-binary}
\end{equation}
\end{theorem}

Section~\ref{sec:lean-status} gives the proof of Theorem~\ref{thm:joint} from the finite estimates, including the rounding and simultaneous choice of $H$. The theorem is formalized in Lean~4.36.0.
Throughout, $\log$ is base two and $\ln$ is natural.
For a square chart of side $\Nmat=2^{\Theta(n)}$, agreement on a fraction $1/2+\varepsilon$ of the bits gives correlation $2\varepsilon$ by taking $V=W=1$.
For fixed $\varepsilon>0$, use $A=1$ to get rank $\Omega(n^{(\alpha+1)/2})$.
Thus $R=n^4$ already gives exponent $5/2$.
The lower bound is superquadratic exactly for $\alpha>3$. To beat $(\log\Nmat)^c$ one first fixes $c$ and then chooses an integer $\alpha\ge4$ with $\alpha>2c-1$. The circuit size depends on that choice.

\paragraph{How the two bounds fit together.}
First we sample a rectangle on which a correlated binary predictor must still agree with the function. The sampling leaves independent random signs for different groups of rows. A small-ball estimate and a Fourier majorant make the probability of agreement small enough to count all low-rank predictors (Sections~\ref{sec:small-ball} and~\ref{sec:rigidity}).
A second argument bounds products of entries on random grids. Raising the grid average to a high power pays for the number of possible affine charts (Section~\ref{sec:grid}). The order-two grid controls the operator norm, which bounds both real approximation measures by trace duality (Section~\ref{sec:real-qcc}). A union bound then gives one matrix satisfying both requirements.

\paragraph{Scope of the extensions.}
The general estimates below use $R=\Theta(n^\alpha)$ with real $\alpha>2$ and specify their own mixing hypotheses. They use $b=\lceil n/8\rceil$ as the minimum two-party dimension, so every such chart is also covered by Theorem~\ref{thm:joint} on its schedule.
The broader high-probability limits are prose arguments.
Corollary~\ref{cor:protocol} uses an external protocol factorization theorem to obtain linear bounded-error quantum communication complexity.
Appendices~\ref{sec:per-column}--\ref{sec:odd-phase} treat weighted residues, central transitions, polynomial approximation and harmonic lookups. Table~\ref{tab:lean-plan} records which steps are formalized.

\subsection{Comparison with explicit rigidity}
\label{sec:intro-bg}

Matrix rigidity measures the number of entries that must change to reduce rank over a specified field~\citep{Valiant77,Razborov89,Lokam09}.
Classical constructions use codes and structured matrices~\citep{Friedman93,SSS97}. Other approaches use random Toeplitz matrices~\citep{GoldreichTal18} or stronger computational resources to construct rigid matrices~\citep{AlmanChen19,BHPT20,ChenLyu21}.
Our question adds a constraint on computing the entries. A single depth-three majority circuit must give hard matrices on all the charts in~\eqref{eq:intro-chart}.

\citet{ZhouLi26CharRigid} give explicit constructions over each fixed finite field, including $\Bit$, with a squared-logarithmic rank lower bound at constant edit fraction.
Our larger binary rank exponent comes with nonuniform advice in the form of $H$.
Table~\ref{tab:comparison} compares these guarantees for square matrices.

For Walsh--Hadamard matrices, \citet{KominersThaler26} prove that changing at most $1\%$ of entries leaves rank $2^{\Omega(\sqrt{\log\Nmat})}$ over every field of characteristic other than two (see also \citealp{AlmanLiang25,Alman26}).
The field restriction is essential. Over $\Bit$ the signs $+1$ and $-1$ coincide, so the reduced sign matrix has rank one. Encoding the signs as bits gives instead the inner-product matrix $(x\cdot y)_{x,y}$ of binary rank $\log\Nmat$.
The latter encoding is the one used for binary edit rigidity here.

\begin{table}[htbp]
\centering
\caption{Rank remaining after changing a constant fraction of an $\Nmat\times\Nmat$ matrix. For our row the fraction is $1/2-\varepsilon$ with fixed $0<\varepsilon<1/2$, and $\alpha\ge4$ is fixed.}
\label{tab:comparison}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}
 >{\raggedright\arraybackslash}p{0.20\textwidth}
 >{\raggedright\arraybackslash}p{0.23\textwidth}
 >{\raggedright\arraybackslash}X@{}}
\toprule
Construction & Field & Rank lower bound & Matrix selection \\
\midrule
CharRigid~\citep{ZhouLi26CharRigid} & Fixed $\F_q$, including $\Bit$ & $\Omega_q((\log\Nmat)^2)$ & Explicit matrices \\
Walsh--Hadamard~\citep{KominersThaler26} & Characteristic $\ne 2$ & $2^{\Omega(\sqrt{\log\Nmat})}$ at $1\%$ edits & Explicit sign matrix \\
Code-weight bit (Theorem~\ref{thm:joint}) & $\Bit$ & $\Omega((\log\Nmat)^{(\alpha+1)/2})$ & One nonuniform circuit for all charts \\
\bottomrule
\end{tabularx}
\end{table}

\section{Full-Rank Dense Code-Weight Bits and Depth-Three Realization}
\label{sec:prelim}

\subsection{Definitions and Affine Charts}
\label{sec:defs}

From here on we denote the maps $L_x,L_y$ by $A,B$ when the exponent $A$ of Theorem~\ref{thm:joint} is not in use.
Write $e(t)=\exp(2\pi i t)$, $\normcirc{t}=\min_{m\in\Z}|t-m|$, and call the absolute value of a normalized pairing its \emph{edge}.
Let $n \ge 1$ be the input length and $R = R(n) = \Theta(n^\alpha)$ with a fixed exponent $\alpha > 2$.
Draw $H = [h_1\ \cdots\ h_R] \in \Bit^{n \times R}$ with independent uniform columns $h_\nu \in \Bit^n$.
For each $w \in \Bit^n$, denote the code bits by $z_\nu(w) := h_\nu^\top w \bmod 2 \in \{0, 1\}$, the integer Hamming weight by $S(w) := |H^\top w| = \sum_{\nu=1}^R z_\nu(w) \in \{0, 1, \dots, R\}$, and the centered score by $S(w) - R/2$.
Given a dyadic half-period $D = 2^r$ ($r \ge 0$), write $M := 2D = 2^{r+1}$ and $\Delta := R/M^2 = R/(4D^2)$.
Define the periodic square wave $\psi : \Z \to \{\pm 1\}$ by $\psi(s) := (-1)^{\lfloor s/D \rfloor}$ (equivalently, $(-1)^{\mathrm{bit}_r(s)}$ where $\mathrm{bit}_r(s) \in \{0,1\}$ is the $r$-th binary digit of $s \ge 0$), and set
\[
  G_H(w) \;:=\; \psi(S(w)) \;=\; (-1)^{\lfloor |H^\top w| / D \rfloor} \;\in\; \{\pm 1\}.
\]

\begin{definition}[Legal affine charts and correlation measures]
\label{def:charts}
A \emph{legal two-party injective affine chart} consists of an offset $w_0 \in \Bit^n$ and linear maps $A : \Bit^{b_1} \to \Bit^n$, $B : \Bit^{b_2} \to \Bit^n$ such that $b_1, b_2 \ge b := \lceil n/8 \rceil$ and the block matrix $[A\ B]$ is injective over $\Bit$.
It induces the $2^{b_1} \times 2^{b_2}$ sign matrix $G_H^{\mathrm{chart}}(x, y) := G_H(w_0 + Ax + By)$ with independent uniform $(x, y) \in \Bit^{b_1} \times \Bit^{b_2}$.
More generally, for a fixed party cap $p \ge 2$ and $2 \le s \le p$, a \emph{legal $s$-party affine chart} is $w = w_0 + \sum_{i=1}^s A_i x_i$ on independent uniform blocks $x_1, \dots, x_s$, where each image satisfies $\dim \im(A_i) \ge b_p := \lceil n/(4p) \rceil$ (allowing overlapping images unless injectivity is stated).
Writing $x = x_1$, $y = x_2$, $z = (x_3, \dots, x_s)$, and denoting by $V_i(w_{-i}) \in [-1, 1]$ any bounded real function independent of block $i$, define on a given chart
\begin{equation}
  B_\rho(F) \;:=\; \sup_{\max_z \rk(Q_z) \le \rho,\; |V_i| \le 1}
  \left|\E_{x,y,z}\!\left[F(x,y,z)\,(-1)^{Q_z(x,y)}\prod_{i=1}^s V_i(w_{-i})\right]\right|,
  \label{eq:B-rho-def}
\end{equation}
where $\rk(Q_z)$ is the rank of the binary matrix $Q_z$ over $\Bit$.
The case $\rho = 0$, $B_0(F)$, is the \emph{pure-view correlation} of $F$.
\end{definition}

Overlapping two-party or $s$-party affine charts reduce directly to injective charts at a constant factor loss in block dimension: given $\dim \im(A_i) \ge b_p$ ($1 \le i \le s \le p$), greedily select a subspace $U_1 \subseteq \im(A_1)$ of dimension $b' := \lfloor b_p / p \rfloor$, and for each $i = 2, \dots, s$ choose a subspace $U_i \subseteq \im(A_i)$ of dimension $b'$ intersecting $\sum_{j < i} U_j$ trivially (possible since $\dim \sum_{j < i} U_j = (i-1)b' \le b_p - b'$).
Taking linear sections $A_i^{-1}(U_i)$ and averaging over product cosets reduces every pairing bound on overlapping charts to injective charts with block dimension $b'$.
Similarly, on an injective two-party chart with $b_1, b_2 \ge b = \lceil n/8 \rceil$, we write $X = \Bit^{b_1}$ and $Y = \Bit^{b_2}$ ($|X| = 2^{b_1}$, $|Y| = 2^{b_2}$, with $b_1 + b_2 \le n$), and reserve $\Nmat = 2^b$ specifically for minimal $b \times b$ square charts; averaging over all but $b$ coordinates on each side reduces any lower bound on correlations to minimal $b \times b$ square charts.

For a real matrix $M \in \R^{X \times Y}$, recall the \emph{factorization norm}
\[
  \gamma_2(M) \;:=\; \min_{U V^\top = M} \|U\|_{2 \to \infty} \|V\|_{2 \to \infty}
  \;=\; \min_{\langle u_x, v_y \rangle = M_{xy}} \max_{x \in X} \|u_x\|_2 \cdot \max_{y \in Y} \|v_y\|_2.
\]
For a sign matrix $M \in \{\pm 1\}^{X \times Y}$ and fixed $\delta \in [0, 1)$, define the \emph{entrywise $\delta$-approximate real rank} and \emph{$\delta$-approximate $\gamma_2$-norm} by
\[
  \ar_\delta(M) \;:=\; \min_{\|A - M\|_\infty \le \delta} \rankR(A),
  \qquad
  g_\delta(M) \;:=\; \min_{\|A - M\|_\infty \le \delta} \gamma_2(A).
\]
Notice $g_0(M) = \gamma_2(M)$, and $g_\delta(M)$ agrees up to the fixed factor $1/(1-\delta)$ with the $\gamma_2^\alpha(M)$ norm of \citet{LinialShraibman09} at $\alpha = (1+\delta)/(1-\delta)$.
For $\varepsilon \in (0, 1/2)$, $Q_\varepsilon(M)$ and $Q_\varepsilon^*(M)$ denote the worst-case $\varepsilon$-error two-party quantum communication complexities of $M$ without and with unbounded prior entanglement, respectively (counted in qubits exchanged).

\subsection{Full Rank and Depth-Three Majority Realization}
\label{sec:maj3-realization}

\begin{proposition}[Full row rank and polynomial-wire $\MAJ^3$ realization]
\label{prop:fullrank-maj3}
Let $H \in \Bit^{n \times R}$ have independent uniform columns.
\begin{enumerate}
  \item[(a)] \emph{(Full row rank.)} $\Pr[\ker H^\top \ne \{0\}] \le (2^n - 1) 2^{-R}$. In particular, for $R = \Theta(n^\alpha)$ ($\alpha > 1$), $\operatorname{rank}_{\Bit}(H) = n$ holds with probability $1 - 2^{-\Omega(n^\alpha)}$, so every $1 - o(1)$ property of $H$ holds with probability $1 - o(1)$ conditioned on $\operatorname{rank}_{\Bit}(H) = n$.
  \item[(b)] \emph{(Depth-three majority circuit.)} For every $H \in \Bit^{n \times R}$ and every integer half-period $1 \le D \le R$, $G_H(w) = (-1)^{\lfloor |H^\top w|/D \rfloor}$ is computed by an unweighted depth-three majority circuit (with signed literals and explicit constant pins) of at most $Rn + \lfloor R/D \rfloor + 1$ gates and $O(Rn^2 + R^2 n/D + 1)$ physical wires.
  \item[(c)] \emph{(Real score rank.)} On every two-party affine chart $w = w_0 + Ax + By$, the score $S(w)$ has exact real rank at most $R + 1$ and $\gamma_2(S - R/2) \le R/2$.
\end{enumerate}
\end{proposition}
\begin{proof}
For~(a), each nonzero $w \in \Bit^n$ satisfies $H^\top w = 0$ with probability $2^{-R}$; a union bound over $2^n - 1$ nonzero vectors yields $\Pr[\ker H^\top \ne \{0\}] \le (2^n - 1) 2^{-R}$.

For~(b), write each column parity $z_\nu(w) = h_\nu^\top w \bmod 2$ as an alternating sum of positive count cutoffs: letting $k_\nu = |h_\nu| \le n$ be the Hamming weight of $h_\nu$,
\[
  z_\nu(w) \;=\; \sum_{t=1}^{k_\nu} (-1)^{t-1}\, \ind\!\left[\sum_{j : (h_\nu)_j = 1} w_j \ge t\right].
\]
Each indicator $\ind[\sum_{j \in h_\nu} w_j \ge t]$ is a Layer-1 majority gate of fan-in at most $2k_\nu \le 2n$ (after constant padding), requiring at most $Rn$ gates and $O(Rn^2)$ physical wires in total.
Summing over $\nu = 1, \dots, R$ expresses $S(w)$ as a signed unit-weight sum of at most $Rn$ Layer-1 outputs.
Hence each Layer-2 threshold cutoff $c_j(w) := \ind[S(w) \ge jD]$ ($1 \le j \le L_0 := \lfloor R/D \rfloor$) is a single majority gate with $O(Rn)$ physical wires, contributing $L_0$ gates and $O(R^2 n/D)$ wires across Layer~2.
Finally let $p_D(s)=\lfloor s/D\rfloor\bmod 2$, which equals $\mathrm{bit}_r(s)$ for $D=2^r$. Then
\[
  p_D(S(w)) \;=\; \sum_{j=1}^{L_0} (-1)^{j-1} c_j(w) \;=\; \ind\!\left[\sum_{j=1}^{L_0} (-1)^{j-1} c_j(w) \ge 1\right],
\]
since the alternating sum equals $0$ when $\lfloor S(w)/D \rfloor$ is even and $1$ when it is odd.
Negating this Layer-3 threshold (testing $\sum_{j=1}^{L_0} (-1)^{j-1} c_j(w) \le 0$) outputs the sign $G_H(w) = (-1)^{p_D(S(w))}$ in $\{\pm 1\}$ convention, using a single unweighted Layer-3 majority gate (with signed literals and constant pins) of $O(R/D)$ wires, giving total physical wire count $O(Rn^2 + R^2 n/D + 1)$.

For~(c), each bit $z_\nu(w_0 + Ax + By)$ satisfies $1 - 2z_\nu(w) = (-1)^{h_\nu^\top w_0} (-1)^{h_\nu^\top Ax} (-1)^{h_\nu^\top By}$, so $S(w) - R/2 = -\frac{1}{2}\sum_{\nu=1}^R \sigma_\nu \chi_{a_\nu}(x)\chi_{b_\nu}(y)$ with $\sigma_\nu = (-1)^{h_\nu^\top w_0} \in \{\pm 1\}$.
Each rank-$1$ summand has $\gamma_2$-norm $1/2$, proving $\rankR(S) \le R + 1$ and $\gamma_2(S - R/2) \le R/2$.
\end{proof}

At $D = \Theta(n^{3/2})$, Proposition~\ref{prop:fullrank-maj3}(b) gives physical wire counts $O(n^{7.5})$ at $R = n^4$, $O(n^{9.5})$ at $R = n^5$, and $O(n^{11.5})$ at $R = n^6$.
Note that full row rank alone does \emph{not} imply any lower bound on $G_H$:

\begin{remark}[Full rank and density alone do not force hardness]
\label{rem:fullrank-counter}
Put $h := n - (r + 2)$ and $s := R/(4D)$.
Whenever $4D \mid R$, $h \ge 1$, and $h \le s \le 2^h - 1$ (satisfied for all polynomial $R = n^\alpha$ with $4D \mid R$ and $4nD \le R \ll 2^n$, covering our high-mixing regime), pick an $(r+2)$-dimensional subspace $V \subseteq \Bit^n$, choose a basis of $h$ nonzero elements of $\Bit^n / V$, and extend it to $s$ distinct nonzero cosets of $V$ (without the density conclusion below, the zero coset $V$ may also be included, allowing $h \le s \le 2^h$).
Let the $R = 4Ds$ columns of $H$ consist of the elements of these $s$ nonzero cosets.
Because any single nonzero coset $u + V$ spans $V$ via pairwise differences and the $s$ quotient images span $\Bit^n / V$, we have $\operatorname{rank}_{\Bit}(H) = n$, and every column of $H$ is nonzero.
Every linear functional $w \in \Bit^n$ is either constant ($0$ or $1$) on each coset of $V$ or balanced on it, contributing $0$, $2D$, or $4D$ ones per coset.
Hence $|H^\top w|$ is always an even multiple of $D$, so $G_H(w) \equiv +1$ identically even though $\operatorname{rank}_{\Bit}(H) = n$.
Moreover, because every column is nonzero, applying a uniformly random invertible linear map in $GL_n(\Bit)$ gives each column a uniform nonzero marginal on $\Bit^n \setminus \{0\}$, so for polynomially many columns $R = \poly(n)$ a Chernoff tail bound and union bound make all columns dense with probability $1 - o(1)$.
Thus full row rank and column density alone do not force hardness of $G_H$.
\end{remark}

\section{An Elementary Multilinear Random-Sign Small-Ball Lemma}
\label{sec:small-ball}

All of our rigidity, grid-moment, and spectral lower bounds rest on a single self-contained small-ball inequality for multilinear forms in independent uniform signs evaluated modulo~$1$ (cf.~\citealp{BHHKK20} for the finite-field bias setting).

\begin{lemma}[Multilinear random-sign small-ball estimate]
\label{lem:small-ball}
Fix an integer $d \ge 1$.
Let $\epsilon^1, \dots, \epsilon^d$ be $d$ independent lists of independent uniform $\{\pm 1\}$-valued random variables, and let $a = (a_{i_1 \dots i_d})$ be a finite array of real numbers (padding missing entries by zero).
Set
\[
  Z \;:=\; \sum_{i_1, \dots, i_d} a_{i_1 \dots i_d}\, \epsilon^1_{i_1} \cdots \epsilon^d_{i_d},
  \qquad
  B_d(a) \;:=\; \min\!\left(1,\; \sum_{I} \normcirc{2^d a_I}^2\right).
\]
There exists a constant $c_d > 0$, depending only on $d$, such that
\begin{equation}
  \Pr\!\big[\sin^2(\pi Z) \ge c_d B_d(a)\big] \;\ge\; c_d.
  \label{eq:small-ball}
\end{equation}
In particular, $1 - \Re \E[e(Z)] \ge 2 c_d^2 B_d(a)$ and $1 - |\cos(\pi Z)| \ge \frac{1}{2}\sin^2(\pi Z)$.
\end{lemma}
\begin{proof}
We proceed by induction on $d \ge 1$.
First observe the elementary bounds: for every $x \in \R$,
\begin{equation}
  \begin{aligned}
    |\cos(\pi x)| &\;\le\; \exp\!\big(-2\normcirc{x}^2\big), \qquad
    \sin^2(\pi x) \;\le\; \pi^2 \normcirc{x}^2, \\
    1 - |\cos(\pi x)| &\;\ge\; \frac{1 - \cos^2(\pi x)}{2} \;=\; \frac{\sin^2(\pi x)}{2}.
  \end{aligned}
  \label{eq:elem-trig}
\end{equation}
Indeed, for $|u| \le \pi/2$, $\ln \cos u = -\int_0^u \tan t\,dt \le -\int_0^u t\,dt = -u^2/2$, and substituting $u = \pi \normcirc{x}$ gives $|\cos(\pi x)| \le \exp(-\frac{\pi^2}{2}\normcirc{x}^2) \le \exp(-2\normcirc{x}^2)$.

\emph{Base case $d = 1$.}
Put $X := \sin^2(\pi Z) = \frac{1}{2}(1 - \Re e(Z))$ and $\mu := \E[X]$.
By independence and symmetry of the signs $\epsilon_i$,
\[
  \mu \;=\; \frac{1 - \prod_i \cos(2\pi a_i)}{2}.
\]
Applying the first inequality of~\eqref{eq:elem-trig} at $x = 2a_i$ gives $\prod_i |\cos(2\pi a_i)| \le \exp(-2\sum_i \normcirc{2a_i}^2)$, whence
\[
  \mu \;\ge\; \frac{1 - \exp(-2 B_1(a))}{2} \;\ge\; \frac{1 - e^{-2}}{2}\, B_1(a).
\]
If $B_1(a) = 0$,~\eqref{eq:small-ball} is trivial.
Otherwise $\mu > 0$, and we bound $\E[X^2]$ in two cases:
\begin{itemize}
  \item If $\mu \ge 1/4$, then $X \in [0, 1]$ immediately gives $\E[X^2] \le \mu \le 4\mu^2$.
  \item If $\mu < 1/4$, then $\prod_i \cos(2\pi a_i) = 1 - 2\mu > 1/2 > 0$.
  For each $i$, write $\pi a_i = m_i \frac{\pi}{2} + \delta_i$ with $m_i \in \Z$ and $|\delta_i| \le \pi/4$.
  Then $\cos(2\pi a_i) = (-1)^{m_i} \cos(2\delta_i)$ with $\cos(2\delta_i) \ge 0$, so positivity of the product forces $\sum_i m_i$ to be even.
  Because every sign satisfies $\epsilon_i \equiv 1 \pmod 2$, the integer $\sum_i m_i \epsilon_i \equiv \sum_i m_i \equiv 0 \pmod 2$ is even for \emph{every} realization of $\epsilon$, so $\sum_i m_i \epsilon_i \frac{\pi}{2}$ is always an integer multiple of $\pi$.
  Consequently $X = \sin^2(\sum_i \delta_i \epsilon_i)$ identically.
  Since $|2\delta_i| \le \pi/2$, the inequality $\cos u \le e^{-u^2/2}$ gives $1 - 2\mu = \prod_i \cos(2\delta_i) \le \exp(-2\sum_i \delta_i^2)$.
  Using $-\ln(1 - u) \le 2u$ on $u \in [0, 1/2]$ yields $\sum_i \delta_i^2 \le 2\mu$.
  Using $|\sin t| \le |t|$ and the fourth moment of independent signs,
  \[
    \E[X^2] \;\le\; \E\!\left[\Big(\sum_i \delta_i \epsilon_i\Big)^4\right]
    \;=\; \sum_i \delta_i^4 + 3\sum_{i \ne j} \delta_i^2 \delta_j^2
    \;\le\; 3\Big(\sum_i \delta_i^2\Big)^2 \;\le\; 12\mu^2.
  \]
\end{itemize}
In both cases $\E[X^2] \le 12\mu^2$.
By the Paley--Zygmund inequality, $\Pr[X \ge \mu/2] \ge \frac{1}{4}\frac{\mu^2}{\E[X^2]} \ge \frac{1}{48}$, proving~\eqref{eq:small-ball} for $d = 1$ with $c_1 = \min(\frac{1}{48}, \frac{1 - e^{-2}}{4})$.

\emph{Inductive step $d - 1 \to d$.}
Expose $\epsilon^2, \dots, \epsilon^d$ and write $Z = \sum_i \epsilon^1_i Z_i$, where $Z_i = \sum_{I'} a_{i, I'} \epsilon^2_{I'_2} \cdots \epsilon^d_{I'_d}$.
For each $i$, define the deterministic weight $w_i := B_{d-1}(2 a_{i, *}) \in [0, 1]$ and the event $E_i := \{\sin^2(2\pi Z_i) \ge c_{d-1} w_i\}$.
Applying the inductive hypothesis to $2Z_i$ (whose coefficient array is $2a_{i,*}$) gives $\Pr[E_i] \ge c_{d-1}$.
Observe that $\sum_i w_i \ge B_d(a)$: if any $w_i = 1$ then $\sum_i w_i \ge 1 \ge B_d(a)$, while if all $w_i < 1$ then $\sum_i w_i = \sum_i \sum_{I'} \normcirc{2^{d-1} \cdot 2 a_{i, I'}}^2 = \sum_I \normcirc{2^d a_I}^2 \ge B_d(a)$.
Define the nonnegative random variable $W := \sum_i w_i \ind_{E_i} \in [0, \sum_i w_i]$.
By linearity of expectation (requiring \emph{no} independence across $i$), $\E[W] \ge c_{d-1} \sum_i w_i$.
Therefore,
\[
  c_{d-1} \sum_i w_i \;\le\; \E[W] \;\le\; \frac{c_{d-1}}{2} \sum_i w_i + \Big(\sum_i w_i\Big)\Pr\!\left[W \ge \frac{c_{d-1}}{2}\sum_i w_i\right],
\]
whence $\Pr[W \ge \frac{c_{d-1}}{2}\sum_i w_i] \ge \frac{c_{d-1}}{2}$ (trivial if $\sum_i w_i = 0$).
On this event,~\eqref{eq:elem-trig} gives $\normcirc{2Z_i}^2 \ge \frac{1}{\pi^2}\sin^2(2\pi Z_i) \ge \frac{c_{d-1}}{\pi^2} w_i$ whenever $E_i$ holds, so
\[
  B_1(Z_*) \;=\; \min\!\left(1,\; \sum_i \normcirc{2Z_i}^2\right)
  \;\ge\; \min\!\left(1,\; \frac{c_{d-1}}{\pi^2} W\right)
  \;\ge\; \frac{c_{d-1}^2}{2\pi^2}\, B_d(a).
\]
Conditioning on $\epsilon^2, \dots, \epsilon^d$ in this event and applying the $d = 1$ bound over the independent list $\epsilon^1$ yields~\eqref{eq:small-ball} with $c_d := \min(\frac{c_1 c_{d-1}}{2}, \frac{c_1 c_{d-1}^2}{2\pi^2})$.

Finally, since $1 - \Re e(Z) = 2\sin^2(\pi Z)$, Markov's inequality on~\eqref{eq:small-ball} gives $1 - \Re\E[e(Z)] = 2\E[\sin^2(\pi Z)] \ge 2 c_d^2 B_d(a)$.
\end{proof}

\begin{corollary}[Conditional multi-column cosine product tail]
\label{cor:cond-cosine}
Fix $d \ge 1$ and $B \ge 0$.
Suppose $Z_1, \dots, Z_R$ are mutually independent random variables, each distributed as in Lemma~\ref{lem:small-ball} with a deterministic coefficient array $a^\nu$ satisfying $B_d(a^\nu) \ge B$ for every $\nu \in \{1, \dots, R\}$.
Then there exists a constant $c'_d > 0$, depending only on $d$, such that
\begin{equation}
  \Pr\!\left[\prod_{\nu=1}^R |\cos(\pi Z_\nu)| \;>\; \exp(-c'_d R B)\right]
  \;\le\; \exp(-c'_d R).
  \label{eq:cond-cosine}
\end{equation}
\end{corollary}
\begin{proof}
At $B = 0$, the product is at most $1$ deterministically and the event is empty.
For $B > 0$, by Lemma~\ref{lem:small-ball} and~\eqref{eq:elem-trig}, independently for each $\nu \in [R]$ the event
\[
  |\cos(\pi Z_\nu)| \;\le\; 1 - \frac{1}{2}\sin^2(\pi Z_\nu) \;\le\; \exp\!\left(-\frac{c_d B}{2}\right)
\]
occurs with probability at least $c_d$.
Let $K$ be the number of columns $\nu$ for which this holds.
By the multiplicative Chernoff bound, $\Pr[K < \frac{1}{2} c_d R] \le \exp(-c_d R / 8)$.
Whenever $K \ge \frac{1}{2} c_d R$, $\prod_{\nu=1}^R |\cos(\pi Z_\nu)| \le \exp(-\frac{1}{4} c_d^2 R B)$.
Setting $c'_d := \min(c_d^2 / 4,\, c_d / 8)$ proves~\eqref{eq:cond-cosine}.
\end{proof}

A decisive feature of Corollary~\ref{cor:cond-cosine} is that the failure exponent $c'_d R$ is \emph{independent of $B$} whenever $B > 0$: even when $B$ is tiny, the tail probability decays exponentially in $R$, which is what pays for the union bound over frequency arrays in Section~\ref{sec:rigidity}.

\paragraph{Distance of shifted odd frequencies.}
We record a calculation used in the grid proof and in Appendix~\ref{sec:per-column}.
Suppose $M=2D$ is a power of two, $M>2^d$, and $j$ is odd. Let $q$ be odd with $q'=q$, or dyadic with $q\mid D$ and $q'=1$.
For every integer $u$,
\begin{equation}
  \left\|2^d\left(\frac jM+\frac uq\right)\right\|_{\R/\Z}\ge \frac1{Mq'}.
  \label{eq:odd-shift-dist}
\end{equation}
For odd $q$, write the expression inside the norm with denominator $qM/2^d$ and numerator $qj+u(M/2^d)$.
For $q\mid D$, use denominator $M/2^d$ and numerator $j+u(M/q)$.
In both cases the numerator is odd and the denominator even. The distance to an integer is therefore at least the reciprocal of that denominator.

\section{All-Affine \texorpdfstring{$\Bit$}{F2}-Correlation Rigidity}
\label{sec:rigidity}

\subsection{Main Correlation-Rigidity Theorem and Corollaries}
\label{sec:rigidity-stmt}

\begin{theorem}[All-affine $\Bit$-correlation rigidity]
\label{thm:superquad-rigidity}
Fix $\alpha > 2$ and $A_0 > 0$.
Let $R = \Theta(n^\alpha)$, and let $M = 2D$ be a polynomially bounded growing power of two satisfying $\Delta = R/M^2 = \omega(\log n)$.
Then there exists a constant $c = c(\alpha, A_0) > 0$ such that, with probability $1 - o(1)$ over uniform $H \in \Bit^{n \times R}$ (and conditioned on $\operatorname{rank}_{\Bit}(H) = n$), simultaneously on \emph{every} legal two-party injective affine chart $w = w_0 + Ax + By$ ($\dim X, \dim Y \ge b = \lceil n/8 \rceil$), for \emph{every} $\gamma \in [n^{-A_0}, 1]$, every binary matrix $Q$, and all real unary factors $|V(x)|, |W(y)| \le 1$,
\begin{equation}
  \big|\E_{x,y}\big[G_H(w)\,(-1)^{Q(x,y)}\,V(x)W(y)\big]\big| \;\ge\; \gamma
  \quad\Longrightarrow\quad
  \rk(Q) + 2 \;\ge\; c\,\gamma\sqrt{\frac{nR}{\log(2/\gamma)}}.
  \label{eq:thm-rigidity}
\end{equation}
\end{theorem}

\begin{corollary}[Arbitrary polylogarithmic rigidity and nearest-codeword formulation]
\label{cor:polylog-rigidity}
Under the hypotheses of Theorem~\ref{thm:superquad-rigidity}, let $A_H^{\mathrm{chart}} \in \Bit^{\Nmat \times \Nmat}$ ($\Nmat = 2^b$, $\log \Nmat = \Theta(n)$) be the bit matrix $\mathrm{bit}_r(|H^\top(w_0 + Ax + By)|)$ on any legal $b \times b$ affine chart.
\begin{enumerate}
  \item[(a)] \emph{(Constant-advantage Hamming edit rigidity.)} For any fixed $\varepsilon \in (0, 1/2)$, every binary matrix $Q$ disagreeing with $A_H^{\mathrm{chart}}$ on at most a $(1/2 - \varepsilon)$-fraction of entries (or agreeing on at least a $(1/2 + \varepsilon)$-fraction) satisfies
  \[
    \rk(Q) \;=\; \Omega_{\alpha,\varepsilon}\!\big(n^{(\alpha+1)/2}\big) \;=\; \Omega_{\alpha,\varepsilon}\!\big((\log \Nmat)^{(\alpha+1)/2}\big),
  \]
  simultaneously across all legal affine charts.
  In particular, at $R = n^4, n^5, n^6$ the constant-edge rank lower bounds are $\Omega(n^{5/2})$, $\Omega(n^3)$, and $\Omega(n^{7/2})$, and for any fixed $c > 0$, choosing $\alpha > \max(2,2c - 1)$ achieves all-affine constant-edit rigidity $\Omega((\log \Nmat)^c)$ inside nonuniform $\MAJ^3[\poly(n)]$.
  \item[(b)] \emph{(Common row-space / nearest-codeword formulation.)} Without extra unary views, the maximum absolute correlation of $G_H^{\mathrm{chart}}$ with a binary phase of rank at most $\rho$ equals
  \[
    1 - 2 \min_{c \in \Bit,\; \dim U \le \rho} \E_x\!\left[\frac{\dHam\big((A_H^{\mathrm{chart}})_x + c\mathbf{1},\, U\big)}{2^b}\right],
  \]
  so~\eqref{eq:thm-rigidity} lower-bounds approximation by \emph{any} linear subspace $U \subseteq \Bit^{2^b}$ of dimension at most $\rho$, even one chosen adaptively after observing $H$ (the nearest-codeword view of rigidity; cf.~\citealp{APY09}).
  \item[(c)] \emph{(Inverse-polynomial edges.)} At $R = n^4$, edge $\gamma = n^{-a}$ requires $\rk(Q) + 2 = \Omega(n^{5/2 - a}/\sqrt{\log n})$ (hence $\rk(Q) = \Omega(n^{5/2 - a}/\sqrt{\log n})$ whenever $a < 5/2$, strictly superquadratic for $0 < a < 1/2$); at $R = n^5$ it requires $\rk(Q) + 2 = \Omega(n^{3 - a}/\sqrt{\log n})$ (hence $\rk(Q) = \Omega(n^{3 - a}/\sqrt{\log n})$ whenever $a < 3$, superquadratic for $0 < a < 1$).
\end{enumerate}
\end{corollary}
\begin{proof}
Part~(a) sets $\gamma = 2\varepsilon$ and $V = W \equiv 1$ in~\eqref{eq:thm-rigidity}.
For~(b), the rows of any binary matrix of rank at most $\rho$ lie in a subspace $U \subseteq \Bit^{2^b}$ of dimension at most $\rho$, and optimizing each row independently picks a nearest codeword in $U$ (up to global complement $c\mathbf{1}$).
Part~(c) substitutes $\gamma = n^{-a}$ directly into~\eqref{eq:thm-rigidity}.
\end{proof}

\begin{remark}[Information-theoretic scale of the sampling method]
\label{rem:sampling-scale}
At constant edge $\gamma = \Theta(1)$, the proof below samples a $T \times T$ submatrix with $T^2 = \Theta(nR)$ entries.
Because the random matrix $H \in \Bit^{n \times R}$ itself contains only $nR$ random bits, any proof requiring near-uniformity of all sign patterns on a submatrix of area $T^2$ satisfies $c T^2 \le nR$.
Since specifying a rank-$\rho$ binary factorization on a $T \times T$ rectangle costs $2T\rho$ bits, $2T\rho \lesssim T^2 \approx nR$ explains why $\rho \asymp \sqrt{nR}$ is the natural ceiling of template-sampling arguments.
This is a limitation of the proof technique, not an upper bound on the true rigidity of $G_H$.
\end{remark}

We prove Theorem~\ref{thm:superquad-rigidity} in Sections~\ref{sec:rigidity-sample}--\ref{sec:rigidity-moment}, paying close attention to the exact conditioning order and the acyclic choice of constants.

\subsection{Balanced Sampling of Conditionally Independent Templates}
\label{sec:rigidity-sample}

By fixing excess coordinates on an oriented chart, assume equal block dimensions $b_1 = b_2 = b = \lceil n/8 \rceil$.
Because the pairing $\E[G_H(-1)^Q V(x) W(y)]$ is multilinear in $V(x), W(y) \in [-1, 1]$, its maximum is attained at extreme points $V(x) = (-1)^{v(x)}, W(y) = (-1)^{w(y)} \in \{\pm 1\}$; absorbing $v(x) \oplus w(y)$ into $Q(x, y)$ adds at most~$2$ to $\rk(Q)$.
Fix a single target edge $\gamma \in [n^{-A_0}/2, 1]$ (a dyadic grid will make the bound simultaneous at the end).
Define the parameters
\begin{equation}
  L := 2\left\lfloor \frac{c_0 R}{2\log(2/\gamma)} \right\rfloor, \qquad
  N := \lfloor b/4 \rfloor, \qquad
  p_1 := \left\lceil \frac{\sqrt{C_0 L / N}}{\gamma} \right\rceil, \qquad
  p_2 := N p_1, \qquad
  m := p_1 p_2,
  \label{eq:thm5-params}
\end{equation}
where $C_0 > 0$ will be chosen sufficiently large and $c_0 > 0$ sufficiently small in an acyclic order specified below.
Thus $m \asymp C_0 L / \gamma^2$, and a sampled rectangle of $N$ row groups of size $p_1$ against $p_2$ common columns has both side lengths equal to $T := N p_1 = \sqrt{Nm}$.

\paragraph{Acyclic constant ordering.}
Notice first that $p_2 = O(n^{A_0 + (\alpha + 1)/2})$ with exponents depending \emph{only} on $\alpha$ and $A_0$ (not on $C_0$ or $c_0$, which enter only as multiplicative constants).
We therefore fix positive integers $d_x, d_y$ depending \emph{only} on $\alpha$ and $A_0$ so that $(A_0 + (\alpha + 1)/2) / d_y < 1/2$ and $(A_0 + (\alpha - 1)/2) / d_x < 1/2$.
Set $d := d_x + d_y$.
Then the list lengths $r_x := \lceil p_1^{1/d_x} \rceil$ and $r_y := \lceil p_2^{1/d_y} \rceil$ satisfy $d_x r_x = o(n)$ and $d_y r_y = o(n)$ independently of $C_0, c_0$.
This fixes the constants $c_d, c'_d$ of Lemma~\ref{lem:small-ball} and Corollary~\ref{cor:cond-cosine} \emph{before} $C_0$ and $c_0$ are chosen; later we choose $C_0$ large in terms of $d$, and finally $c_0$ small in terms of $d$ and $C_0$.

Index the first $p_1$ tuples $I = (I_1, \dots, I_{d_x}) \in [r_x]^{d_x}$ and the first $p_2$ tuples $J = (J_1, \dots, J_{d_y}) \in [r_y]^{d_y}$ in lexicographic order.
A \emph{template} consists of offsets $x_* \in \Bit^b, y_* \in \Bit^b$, group directions $u_1, \dots, u_N \in \Bit^b$, row residual lists $v_{j, h} \in \Bit^b$ ($1 \le j \le d_x$, $1 \le h \le r_x$), and column residual lists $w_{j, h} \in \Bit^b$ ($1 \le j \le d_y$, $1 \le h \le r_y$).
It samples the addresses
\begin{equation}
  x_{a, I} \;:=\; x_* + u_a + \sum_{j=1}^{d_x} v_{j, I_j},
  \qquad
  y_J \;:=\; y_* + \sum_{j=1}^{d_y} w_{j, J_j}
  \qquad (1 \le a \le N),
  \label{eq:template-addresses}
\end{equation}
reusing the same residual lists $v_{j,h}$ across every group $a \in [N]$.
Call a template \emph{admissible} for a chart $(w_0, A, B)$ if:
\begin{enumerate}
  \item[(i)] the $N + d_x r_x$ vectors $\{u_a\} \cup \{v_{j,h}\}$ are linearly independent in $\Bit^b$;
  \item[(ii)] the $d_y r_y$ vectors $\{w_{j,h}\}$ are linearly independent in $\Bit^b$; and
  \item[(iii)] the base address $w_* := w_0 + Ax_* + By_*$ lies outside $\operatorname{span}\{A u_a, A v_{j,h}, B w_{j,h}\} \subseteq \Bit^n$.
\end{enumerate}
Because $[A\ B]$ is injective, admissibility implies that the entire family $\{w_*\} \cup \{A u_a\} \cup \{A v_{j,h}\} \cup \{B w_{j,h}\}$ is \emph{linearly independent in $\Bit^n$}.
Since $N + d_x r_x \le b/4 + o(n) \le b/2$ and $d_y r_y = o(n) \le b/2$ for large $n$, under independent uniform choices of all template vectors, sequential exposure shows that~(i) and~(ii) fail with probability at most $2^{-\Omega(n)}$; moreover, $Ax_* + By_*$ is uniform on a $2b$-dimensional subspace while the combined direction span has dimension at most $b/2 + o(n) \le b$, so~(iii) fails with probability at most $2^{-b}$.
Thus a uniform random template is admissible with probability $1 - 2^{-\Omega(n)}$.

\begin{lemma}[Balanced sampling for arbitrary small edges]
\label{lem:balanced-sampling}
Fix a chart $(w_0, A, B)$ and a matrix $H$ such that some binary rank-$\rho$ phase $Q$ and unary signs $V, W \in \{\pm 1\}$ achieve $\E_{x,y}[G_H(w_0 + Ax + By)(-1)^{Q(x,y)} V(x) W(y)] \ge \gamma$.
Then for all sufficiently large $n$, there exists an admissible template~\eqref{eq:template-addresses} and a binary matrix $\widetilde{Q}$ of rank at most $\rho + 2$ on the $T \times T$ sampled rectangle such that at least $N/2$ of the $N$ groups $a \in [N]$ satisfy
\[
  \frac{1}{m} \sum_{I, J} G_H(w_0 + A x_{a, I} + B y_J)\, (-1)^{\widetilde{Q}((a, I), J)} \;\ge\; \frac{\gamma}{2}.
\]
\end{lemma}
\begin{proof}
Among all binary matrices $Q$ of rank at most $\rho$ and all unary signs $V, W \in \{\pm 1\}$ on the chart, choose a global maximizer of the agreement $F(x, y) := G_H(w_0 + Ax + By)(-1)^{Q(x,y)} V(x) W(y)$, and write $\lambda := \E_{x,y}[F(x, y)] \ge \gamma$.
By maximality, every row mean $r(x) := \E_y[F(x, y)]$ and every column mean $c(y) := \E_x[F(x, y)]$ is \emph{nonnegative} (otherwise flipping the sign $V(x)$ or $W(y)$ strictly increases $\E[F]$); hence $r(x), c(y) \in [0, 1]$.

Decompose $F(x, y) = F^\circ(x, y) + r(x) + c(y) - \lambda$, where the centered matrix $F^\circ(x, y) := F(x, y) - r(x) - c(y) + \lambda$ satisfies $\E_y[F^\circ(x, y)] = 0$ for every $x$, $\E_x[F^\circ(x, y)] = 0$ for every $y$, and $|F^\circ| \le 4$.
Now draw all template vectors uniformly and independently in $\Bit^b$ \emph{before} imposing admissibility.
For each fixed group $a$, any two distinct row tuples $I \ne I'$ differ in at least one coordinate $j$, so $(x_{a,I}, x_{a,I'})$ is uniform on $\Bit^b \times \Bit^b$ (one coordinate supplies a fresh difference while $x_* + u_a$ supplies an independent common offset); likewise $(y_J, y_{J'})$ is uniform for $J \ne J'$, and the row and column families are mutually independent.

For each group $a \in [N]$, define the three empirical averages
\[
  A_a := \frac{1}{m}\sum_{I, J} F^\circ(x_{a,I}, y_J), \qquad
  R_a := \frac{1}{p_1}\sum_{I} r(x_{a,I}), \qquad
  C := \frac{1}{p_2}\sum_{J} c(y_J).
\]
Then the group-$a$ agreement is $\lambda + A_a + (R_a - \lambda) + (C - \lambda)$.
Consider any two distinct cells $(I, J) \ne (I', J')$:
if $I \ne I'$ and $J \ne J'$, then $(x_{a,I}, y_J)$ and $(x_{a,I'}, y_{J'})$ are independent so $\operatorname{Cov}(F^\circ(x_{a,I}, y_J), F^\circ(x_{a,I'}, y_{J'})) = 0$;
if $I = I'$ and $J \ne J'$, conditioning on $x_{a,I}$ makes $y_J, y_{J'}$ independent uniform so $\E[F^\circ(x_{a,I}, y_J) F^\circ(x_{a,I}, y_{J'}) \mid x_{a,I}] = \E_y[F^\circ(x_{a,I}, y)]^2 = 0$;
and symmetrically if $I \ne I'$ and $J = J'$.
Thus all off-diagonal covariances vanish identically, giving $\operatorname{Var}(A_a) \le 16/m$.
For $R_a$ and $C$, pairwise independence and $r(x), c(y) \in [0, 1]$ yield
\[
  \operatorname{Var}(R_a) = \frac{\operatorname{Var}(r)}{p_1} \le \frac{\E[r^2]}{p_1} \le \frac{\E[r]}{p_1} = \frac{\lambda}{p_1},
  \qquad
  \operatorname{Var}(C) \le \frac{\lambda}{p_2}.
\]
By Chebyshev's inequality, a group $a$ fails the event $\{|A_a| \le \lambda/8,\; |R_a - \lambda| \le \lambda/8,\; |C - \lambda| \le \lambda/8\}$ with probability at most
\[
  \frac{16/m}{(\lambda/8)^2} + \frac{\lambda/p_1}{(\lambda/8)^2} + \frac{\lambda/p_2}{(\lambda/8)^2}
  \;=\; O\!\left(\frac{1}{m\lambda^2} + \frac{1}{\lambda p_1} + \frac{1}{\lambda p_2}\right)
  \;=\; O\!\left(\frac{1}{m\gamma^2} + \frac{1}{\gamma p_1} + \frac{1}{\gamma p_2}\right).
\]
Since $m\gamma^2 \ge C_0 L \to \infty$ and $\gamma p_1 \ge \sqrt{C_0 L / N} = \Omega(\sqrt{n^{\alpha - 1}/\log n}) \to \infty$ for every $\alpha > 2$ (noting $N \asymp n$ and $L \gtrsim n^\alpha/\log n$), this failure probability is $o(1)$ uniformly across $a \in [N]$.
By Markov's inequality on the fraction of failing groups (no independence across $a$ is needed), the probability that more than $N/2$ groups fail is $o(1)$.
Since admissibility fails with probability $2^{-\Omega(n)} = o(1)$, with probability $1 - o(1)$ a random template is admissible and achieves group mean $\ge \lambda - 3\lambda/8 > \gamma/2$ in at least $N/2$ groups.
Restricting $Q \oplus v(x) \oplus w(y)$ to this template yields $\widetilde{Q}$ of rank at most $\rho + 2$.
\end{proof}

\subsection{Residual Exposure, Fej\'er Majorants, and Even-Moment Counting}
\label{sec:rigidity-moment}

Fix any chart $(w_0, A, B)$ and any admissible template~\eqref{eq:template-addresses}.
Because $\{w_*\} \cup \{A u_a\} \cup \{A v_{j,h}\} \cup \{B w_{j,h}\}$ is linearly independent in $\Bit^n$, for each independent uniform column $h_\nu \in \Bit^n$ ($\nu \in [R]$) the binary inner products of $h_\nu$ with these vectors are mutually independent fair bits.

Expose $h_\nu^\top w_*$ and all residual list evaluations $h_\nu^\top A v_{j,h}$, $h_\nu^\top B w_{j,h}$ across all $\nu \in [R]$, leaving the $NR$ bits $h_\nu^\top A u_a$ ($a \in [N]$, $\nu \in [R]$) unexposed.
Define the unexposed signs $\eta_{a, \nu} := (-1)^{h_\nu^\top (w_* + A u_a)}$ (absorbing the exposed offset sign $(-1)^{h_\nu^\top w_*}$ preserves mutual independence and uniformity of $\{\eta_{a,\nu}\}$ across $a \in [N]$ and $\nu \in [R]$) and the exposed $d$-fold sign products
\[
  P_{I, J, \nu} \;:=\; \prod_{j=1}^{d_x} (-1)^{h_\nu^\top A v_{j, I_j}} \cdot \prod_{j=1}^{d_y} (-1)^{h_\nu^\top B w_{j, J_j}} \;\in\; \{\pm 1\}.
\]
Then the sampled score at group $a$ and cell $i = (I, J)$ is
\begin{equation}
  S_{a, i} \;=\; \frac{R - \sum_{\nu=1}^R \eta_{a, \nu} P_{i, \nu}}{2}.
  \label{eq:exposed-score}
\end{equation}
Crucially, conditional on the exposure, the $N$ score vectors $(S_{a, i})_{i \in [m]}$ are \emph{mutually independent} across $a \in [N]$.
For any integer frequency array $(j_i)_{i \in [m]} \in \Z_M^m$ on a single group $a$, averaging over the fresh signs $\eta_{a, 1}, \dots, \eta_{a, R}$ gives the exact conditional joint character modulus
\begin{equation}
  \left|\E_{\eta_a}\!\left[e\!\left(\frac{1}{M}\sum_{i=1}^m j_i S_{a, i}\right)\right]\right|
  \;=\; \prod_{\nu=1}^R \left|\cos\!\left(\pi \sum_{i=1}^m \frac{j_i}{M} P_{i, \nu}\right)\right|.
  \label{eq:joint-char}
\end{equation}
Because the $m$ cells $i = (I, J)$ correspond to \emph{distinct} $d$-tuples $(I_1, \dots, I_{d_x}, J_1, \dots, J_{d_y})$, there are zero index collisions in Lemma~\ref{lem:small-ball}.
Let $s$ be the number of cells $i \in [m]$ with $2^d j_i \not\equiv 0 \pmod M$; each such cell contributes $\normcirc{2^d j_i / M}^2 \ge 1/M^2$, so $B_d(j/M) \ge \min(1, s/M^2)$.
By Corollary~\ref{cor:cond-cosine}, for each fixed array $(j_i)$ with $s \ge 1$, the product~\eqref{eq:joint-char} exceeds $\exp(-c'_d \min(R, \Delta s))$ with probability at most $\exp(-c'_d R)$ over the exposed residual bits.

To keep the number of frequency arrays small while avoiding exceptional modes $2^d j \equiv 0 \pmod M$, we construct an explicit low-degree Fej\'er majorant for $\sigma \psi$ on $\Z_M$.

\begin{lemma}[Fej\'er majorant avoiding exceptional dyadic modes]
\label{lem:fejer-majorant}
Fix $d \ge 1$ and $\gamma \in (0, 1]$.
For every sufficiently large dyadic period $M > 2^d$ and each sign $\sigma \in \{\pm 1\}$, there exists a real function $P_\sigma : \Z_M \to \R$ satisfying
\begin{equation}
  P_\sigma \ge \sigma\psi, \qquad
  0 \le \overline{P_\sigma} \le \frac{\gamma}{8}, \qquad
  |P_\sigma| \le 2, \qquad
  |\supp \widehat{P_\sigma}| \le H_1 := C_d^{\mathrm{maj}} \gamma^{-3},
  \label{eq:fejer-majorant}
\end{equation}
such that every nonzero frequency $j \in \supp \widehat{P_\sigma}$ satisfies $2^d j \not\equiv 0 \pmod M$.
Here $\overline{P_\sigma} := M^{-1}\sum_{s \in \Z_M} P_\sigma(s)$ and $C_d^{\mathrm{maj}} > 0$ depends only on $d$.
\end{lemma}
\begin{proof}
Identify $\Z_M$ with $\{0, 1/M, \dots, (M-1)/M\} \subset \R/\Z$, on which $\sigma \psi$ is a $1$-periodic square wave jumping between $-1$ and $+1$ at two antipodal points $t_0, t_0 + 1/2$.
First construct a continuous $1$-periodic upper bound $g : \R/\Z \to [-1, 1]$ by modifying $\sigma \psi$ on the two intervals of length $\gamma/100$ inside the negative half immediately adjacent to the jumps: ramp linearly from $-1$ up to $+1$ across each interval, taking value $+1$ at both jumps.
Then $g \ge \sigma \psi$ everywhere, $\int_{\R/\Z} g(t)\,dt = \frac{2 \cdot (\gamma/100)}{1} = \frac{\gamma}{50} \le \frac{\gamma}{25}$, and $g$ is Lipschitz with constant $200/\gamma$.
Convolve $g$ with the nonnegative Fej\'er probability kernel $K_J(u) := J^{-1}|\sum_{k=0}^{J-1} e(ku)|^2$ ($J \ge 1$).
For any $\delta \in (0, 1/2)$, $|K_J(u)| \le (J \sin^2(\pi u))^{-1} \le (4 J \normcirc{u}^2)^{-1}$, so $\int_{\normcirc{u} > \delta} K_J(u)\,du \le (2 J \delta)^{-1}$.
Hence for every $t \in \R/\Z$,
\[
  |(g * K_J)(t) - g(t)| \;\le\; \frac{200}{\gamma}\delta + \frac{2}{2 J \delta}.
\]
Setting $\delta := \gamma^2 / 12800$ and $J := \lceil 64 \delta^{-1} \gamma^{-1} \rceil = \lceil 819200 \gamma^{-3} \rceil$ gives $|(g * K_J) - g| \le \gamma/32$ uniformly.
Define $\widetilde{P}_\sigma := g * K_J + \gamma/32$; then $\widetilde{P}_\sigma \ge g \ge \sigma \psi$, $|\widetilde{P}_\sigma| \le 1 + \gamma/32 \le 2$, $\int \widetilde{P}_\sigma \le \gamma/50 + \gamma/32 < \gamma/8$, and $\widehat{\widetilde{P}_\sigma}(k) = 0$ for $|k| \ge J$.

If $M > 2^d J$, restrict $\widetilde{P}_\sigma$ to $\Z_M$: because $J < M/2^d$, no aliasing occurs (preserving the mean $\overline{P_\sigma} = \int \widetilde{P}_\sigma \in [0, \gamma/8]$), $|\supp \widehat{P_\sigma}| \le 2J - 1$, and every nonzero mode $|k| \in [1, J - 1]$ satisfies $0 < 2^d |k| < M$, hence $2^d k \not\equiv 0 \pmod M$.
If instead $M \le 2^d J$ (while $M > 2^d$), simply take $P_\sigma := \sigma \psi$: its discrete Fourier transform is supported exclusively on the $M/2 \le 2^{d-1} J$ odd frequencies $j \in \Z_M$, none of which satisfies $2^d j \equiv 0 \pmod M$ because $M > 2^d$ is a power of two.
In both cases~\eqref{eq:fejer-majorant} holds with $C_d^{\mathrm{maj}} = 2^{d+21}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:superquad-rigidity}]
Set $f_\sigma := P_\sigma - \overline{P_\sigma}$ from Lemma~\ref{lem:fejer-majorant}, so $|f_\sigma| \le 3$, $\E_{s \in \Z_M}[f_\sigma(s)] = 0$, every Fourier coefficient of $f_\sigma$ has modulus at most~$3$, and the union of supports $\supp \widehat{f_{+1}} \cup \supp \widehat{f_{-1}}$ has size at most $2H_1$.

\emph{Step 1: Good exposure event.}
For a fixed admissible template, consider all frequency arrays $(j_i)_{i \in [m]} \in \Z_M^m$ arising from expanding a product of $L$ functions drawn from $\{f_{+1}, f_{-1}\}$ evaluated at cells $i_1, \dots, i_L \in [m]$.
The number of multiplicity vectors $(a_1, \dots, a_m)$ with $\sum_{i=1}^m a_i = L$ is $\binom{m + L - 1}{L} \le (e(m + L)/L)^L$, and for each multiplicity vector, choosing one Fourier mode from $\supp \widehat{f_{+1}} \cup \supp \widehat{f_{-1}}$ per factor and summing within each cell produces at most $(2H_1)^L$ frequency arrays.
Using $m/L = O(C_0/\gamma^2)$ and $H_1 = O_d(\gamma^{-3})$, the total number of arrays is at most $\exp(C_d^{\mathrm{cnt}} L (\log(2/\gamma) + \log(2C_0)))$.
Recall $L \le c_0 R / \log(2/\gamma)$ from~\eqref{eq:thm5-params}.
Once $C_0$ is fixed (in Step~2 below), choosing $c_0 = c_0(d, C_0) > 0$ small enough ensures $C_d^{\mathrm{cnt}} L (\log(2/\gamma) + \log(2C_0)) \le \frac{1}{2} c'_d R$.
By Corollary~\ref{cor:cond-cosine} and a union bound over all occurring arrays with $s \ge 1$, except on an exposure failure event of probability at most $\exp(-\frac{1}{2} c'_d R)$, every occurring array $(j_i)$ satisfies
\begin{equation}
  \prod_{\nu=1}^R \left|\cos\!\left(\pi \sum_{i=1}^m \frac{j_i}{M} P_{i, \nu}\right)\right|
  \;\le\; \exp(-c'_d \min(R, \Delta s))
  \;\le\; m^{-4s} + \exp(-c'_d R)
  \label{eq:good-exposure}
\end{equation}
(for $s = 0$ the bound is trivially $1$).
The last step uses $\exp(-\min(A, B)) \le e^{-A} + e^{-B}$ together with $c'_d \Delta \ge 4 \ln m$ for large $n$ (since $\Delta = \omega(\log n)$ and $m = \poly(n)$).
Call the complementary event \emph{good}; it depends solely on the exposed residual bits and is independent of both the unexposed signs $\eta_{a, \nu}$ and the candidate sign predictor $\sigma$.

\emph{Step 2: Even $L$-th moment on a fixed group.}
Condition on a good exposure, fix a group $a \in [N]$, and fix any candidate signs $\sigma_1, \dots, \sigma_m \in \{\pm 1\}$.
If $\frac{1}{m}\sum_{i=1}^m \sigma_i \psi(S_{a, i}) \ge \gamma/2$, then by Lemma~\ref{lem:fejer-majorant} ($\sigma_i \psi \le f_{\sigma_i} + \gamma/8$), we have $\sum_{i=1}^m f_{\sigma_i}(S_{a,i}) \ge \gamma m / 4$.
Expand the conditional even $L$-th moment over all $m^L$ ordered tuples $(i_1, \dots, i_L) \in [m]^L$:
\[
  \E_{\eta_a}\!\left[\Big(\sum_{i=1}^m f_{\sigma_i}(S_{a, i})\Big)^L\right]
  \;=\; \sum_{(i_1, \dots, i_L) \in [m]^L}
  \sum_{(k_1, \dots, k_L)} \Big(\prod_{r=1}^L \widehat{f_{\sigma_{i_r}}}(k_r)\Big)
  \E_{\eta_a}\!\left[e\!\left(\frac{1}{M}\sum_{r=1}^L k_r S_{a, i_r}\right)\right].
\]
For each tuple $(i_1, \dots, i_L)$, let $a_i$ be the multiplicity of cell $i$ and let $v := |\{i : a_i = 1\}|$ be the number of singleton cells.
Split the bound~\eqref{eq:good-exposure} into its two terms:
\begin{itemize}
  \item \emph{Saturated term $\exp(-c'_d R)$:} For each tuple, the $\ell_1$ Fourier mass of $\prod_{r=1}^L f_{\sigma_{i_r}}$ is at most $(3 \cdot 2H_1)^L = (6 H_1)^L$.
  Summing over all $m^L$ tuples contributes at most $(6 H_1 m)^L \exp(-c'_d R)$.
  \item \emph{Decaying term $m^{-4s}$:} Collect the Fourier expansion by occupied cells $i$ ($a_i \ge 1$), writing $f_{\sigma_i}^{a_i}(S) = \sum_{j \in \Z_M} c_{i, j} e(jS/M)$.
  Because $|f_{\sigma_i}| \le 3$, every discrete Fourier coefficient satisfies $|c_{i, j}| \le 3^{a_i}$.
  For a \emph{singleton} cell ($a_i = 1$), Lemma~\ref{lem:fejer-majorant} guarantees that $c_{i, j} = 0$ on all exceptional modes $2^d j \equiv 0 \pmod M$, so every nonzero mode of a singleton contributes a factor $m^{-4}$ to $m^{-4s}$; summing over the at most $M$ modes yields factor at most $3 M m^{-4} \le 3 m^{-2}$ (since $\Delta = \omega(\log n)$ implies $M = o(\sqrt{R/\log n}) = o(\sqrt{m}) \le m^2$, in fact $M \le m$ for large $n$).
  For a \emph{repeated} cell ($a_i \ge 2$), there are at most $2^d$ exceptional modes (each contributing factor $1$) and at most $M$ nonexceptional modes (each contributing $m^{-4}$), yielding total factor at most $3^{a_i}(2^d + M m^{-4}) \le 3^{a_i}(2^d + 1)$.
  Multiplying over all occupied cells gives contribution at most $(3(2^d + 1))^L m^{-2v}$ for this tuple.
\end{itemize}
Summing $m^{-2v}$ over all $m^L$ ordered tuples via exponential generating functions yields
\[
  \sum_{(i_1, \dots, i_L) \in [m]^L} m^{-2v}
  \;=\; L!\,[z^L]\!\left(1 + m^{-2} z + \sum_{j=2}^\infty \frac{z^j}{j!}\right)^m.
\]
Since all power-series coefficients are nonnegative, evaluating at $z_0 := \sqrt{L/m} \le 1$ (valid since $m/L \asymp C_0/\gamma^2 \ge 1$), using $\sum_{j \ge 2} z_0^j / j! \le 2 z_0^2$ and $L! \le L^L$, bounds the sum by
\[
  L^L\, z_0^{-L} \exp\!\big(m(m^{-2} z_0 + 2 z_0^2)\big)
  \;\le\; (\sqrt{mL})^L \exp(1 + 2L)
  \;\le\; (e^3 \sqrt{mL})^L.
\]
Combining both branches with Markov's inequality at threshold $(\gamma m / 4)^L$---noting that $m^L$ cancels \emph{identically} in the saturated branch---gives
\begin{equation}
  \Pr_{\eta_a}\!\left[\frac{1}{m}\sum_{i=1}^m \sigma_i \psi(S_{a, i}) \ge \frac{\gamma}{2}\right]
  \;\le\; \left(\frac{C_d \sqrt{L/m}}{\gamma}\right)^L
         + \left(\frac{24 H_1}{\gamma}\right)^L \exp(-c'_d R),
  \label{eq:group-markov}
\end{equation}
where $C_d := 12 e^3 (2^d + 1)$.
By~\eqref{eq:thm5-params}, $\sqrt{L/m}/\gamma \le C_0^{-1/2}$, so choosing $C_0 := (8 e^4 C_d)^2$ makes the first term at most $(e^{-4}/8)^L \le e^{-4L}/2$ (and simultaneously satisfies the stronger finite hypothesis $4 C_d \sqrt{L/m}/\gamma \le e^{-4}/2$ used in the Lean formalization).
Next, since $\log(48 H_1 / \gamma) = O_d(\log(2/\gamma))$, choosing $c_0 = c_0(d, C_0) > 0$ small enough makes $(24 H_1 / \gamma)^L \exp(-c'_d R) \le (48 H_1 / \gamma)^L \exp(-c'_d R) \le e^{-4L}/2$ as well (while also satisfying Step~1's exposure union bound).
Hence the group failure probability~\eqref{eq:group-markov} is at most $e^{-4L}$ (giving exponent $c_1 = 4$ below).

\emph{Step 3: Independence across groups, rank count, and union over all charts.}
Conditional on a good exposure, the $N$ groups $a = 1, \dots, N$ are mutually independent.
For any fixed candidate sign matrix on the $T \times T$ rectangle, the probability that at least $N/2$ groups have mean agreement $\ge \gamma/2$ is at most $\binom{N}{\lceil N/2 \rceil} \exp(-c_1 L N / 2) \le 2^N \exp(-c_1 L N / 2) \le \exp(-c_1 L N / 3)$.
There are at most $2^{2T(\rho + 2)}$ binary matrices $\widetilde{Q}$ of rank at most $\rho + 2$ on the $T \times T$ rectangle (specify two factors in $\Bit^{T \times (\rho+2)}$).
Taking $c_2 := c_1 / (12 \ln 2)$, whenever $\rho + 2 \le c_2 N L / T$ the conditional failure probability over all rank-$(\rho+2)$ predictors is at most $\exp(-c_1 N L / 6)$.

Adding the unconditional exposure failure probability $\exp(-\frac{1}{2} c'_d R)$ gives total failure probability at most $\exp(-\frac{1}{2} c'_d R) + \exp(-c_1 N L / 6)$ for one fixed chart and admissible template.
How many charts and templates exist?
A chart $(w_0, A, B)$ is specified by $n + 2bn \le 2n^2$ bits; a template $(x_*, y_*, \{u_a\}, \{v_{j,h}\}, \{w_{j,h}\})$ consists of $2 + N + d_x r_x + d_y r_y \le b$ vectors in $\Bit^b$, using at most $b^2 \le n^2$ bits.
Thus all charts and admissible templates combined have count $2^{O(n^2)}$.
Since $R = \Theta(n^\alpha) \gg n^2$ ($\alpha > 2$) and $NL = \Omega(n^{\alpha + 1}/\log n) \gg n^2$, the union bound over all charts and templates tends to~$0$ exponentially fast in $n^2$.
By Lemma~\ref{lem:balanced-sampling}, no chart can admit a rank-$\rho$ phase with edge $\ge \gamma$ whenever $\rho + 2 \le c_2 N L / T$.
Computing $N L / T = L / p_1 \asymp \gamma \sqrt{N L / C_0} \asymp \gamma \sqrt{n R / \log(2/\gamma)}$ establishes~\eqref{eq:thm-rigidity} for a fixed $\gamma$.
Finally take a union bound over the $O(\log n)$ dyadic values in $[n^{-A_0}/2,1]$.
Rounding $\gamma$ down to $\gamma_k$ gives $\gamma_k\ge\gamma/2$ and $\log(2/\gamma_k)\le 2\log(2/\gamma)$.
Reducing the constant by $2\sqrt{2}$ proves~\eqref{eq:thm-rigidity} simultaneously on $[n^{-A_0},1]$.
\end{proof}

\section{Simultaneous Grid Moments and Reed--Muller Bounds}
\label{sec:grid}

The rank bound in Theorem~\ref{thm:superquad-rigidity} decreases with the target edge $\gamma$.
To exclude inverse-polynomial correlation at ranks $o(n^2/\log n)$ and to control real approximation, we instead bound the $(k,k)$-grid moment
\[
  T_{k, k}(F) \;:=\; \E_{\mathbf{x}, \mathbf{y}}\!\left[\prod_{i=1}^k \prod_{j=1}^k F(x_i, y_j)\right]
\]
simultaneously across all $2^{n^2 + O(n)}$ affine charts, where $x_1, \dots, x_k \in \Bit^{b_1}$ and $y_1, \dots, y_k \in \Bit^{b_2}$ are sampled independently with replacement.
A direct single-grid bound suffers a deficient-tuple tail of $2^{-O(kb)}$, which fails to beat $2^{n^2}$ whenever $k \ll n$.
We break this barrier by amplifying the nonnegative moment $T_{k,k}(F)$ to power $a = \lceil 2^{24} b / k \rceil$, creating $t = ak = \Theta(b)$ labels per side and lifting the tail exponent to $\Omega(b^2) = \Omega(n^2)$ \emph{independently of $k$}.

\subsection{Constant-Bit Linear-Hash Thinning with Repeats}
\label{sec:thinning}

\begin{lemma}[Constant-bit linear-hash thinning]
\label{lem:thinning}
Fix $C_* := 2^{24}$, let $b' \ge b \ge 1$ be sufficiently large integers, and let $t$ be an integer with $C_* b \le t \le (C_* + 1)b$.
Draw $t$ independent uniform vectors $x_1, \dots, x_t \in \Bit^{b'}$.
Let $d_*$ be the least integer with $2^{d_*} \ge 2048(C_* + 1)$ (so $d_* = 36$).
Except with probability at most $2^{-bt/512}$, there exists a linear map $\phi : \Bit^{b'} \to \Bit^{d_*}$ such that for every color $c \in \Bit^{d_*}$, there is a linear functional $\ell_c : \Bit^{b'} \to \Bit$ satisfying:
\begin{enumerate}
  \item[(i)] the vectors $\{x_i : \phi(x_i) = c,\; \ell_c(x_i) = 1\}$ are distinct and linearly independent in $\Bit^{b'}$;
  \item[(ii)] $\ell_c(x_i) = 0$ for every other index $i \in [t]$ with $\phi(x_i) = c$ (including all copies of any repeated vector); and
  \item[(iii)] the total number of selected indices $|\{i \in [t] : \ell_{\phi(x_i)}(x_i) = 1\}|$ exceeds $3t/4$.
\end{enumerate}
\end{lemma}
\begin{proof}
First reduce to the square case $b' = b$: let $\pi : \Bit^{b'} \to \Bit^b$ be projection onto the first $b$ coordinates, so $\bar{x}_i := \pi(x_i)$ ($i \in [t]$) are independent uniform in $\Bit^b$.
If a linear map $\bar{\phi} : \Bit^b \to \Bit^{d_*}$ and per-color linear functionals $\bar{\ell}_c : \Bit^b \to \Bit$ satisfy~(i)--(iii) for $(\bar{x}_1, \dots, \bar{x}_t)$, then $\phi := \bar{\phi} \circ \pi$ and $\ell_c := \bar{\ell}_c \circ \pi$ lift directly to $(x_1, \dots, x_t)$: linear independence of the projected selected vectors implies distinctness and linear independence of their lifts in $\Bit^{b'}$, any repeated value $x_i = x_j$ projects to a repeat $\bar{x}_i = \bar{x}_j$ and is therefore annihilated by $\ell_c$, and the set of selected indices is unchanged.
(For $b \le b' \le 8b$---covering all injective charts since $b' \le n \le 8b$---the argument below also runs directly on $\Bit^{b'}$ without projection.)
Assume henceforth that $b' = b$.

Call an index $i \in [t]$ a \emph{repeat} if $x_i = x_j$ for some $j < i$, and a \emph{first occurrence} otherwise, and let $r_{\mathrm{rep}}$ be the number of repeats.
We bound two unconditional bad events separately before taking a union bound.
First, each repeat occurs with conditional probability at most $t 2^{-b}$ given earlier draws, so the bad event $\mathcal{B}_1 := \{r_{\mathrm{rep}} \ge \lceil t/64 \rceil\}$ satisfies
\[
  \Pr[\mathcal{B}_1]
  \;\le\; \binom{t}{\lceil t/64 \rceil} (t 2^{-b})^{\lceil t/64 \rceil}
  \;\le\; 2^t (t 2^{-b})^{\lceil t/64 \rceil}
  \;\le\; 2^{-bt/128}
\]
for large $b$.

Second, for any linear map $\phi : \Bit^b \to \Bit^{d_*}$ and color $c \in \Bit^{d_*}$, let $S_c := \{i \in [t] : \phi(x_i) = c\}$ be the color fiber; call color $c$ \emph{oversized} if $|S_c| > b/8$, and \emph{small} otherwise.
For each \emph{fixed} linear map $\phi : \Bit^b \to \Bit^{d_*}$, expose all colors $\phi(x_1), \dots, \phi(x_t)$ unconditionally (without conditioning on $\mathcal{B}_1^c$).
For every color $c \in \im(\phi)$, the nonempty affine fiber $\phi^{-1}(c)$ has size $2^{b - \operatorname{rank}(\phi)} \ge 2^{b - d_*}$, and conditional on $\phi(x_1), \dots, \phi(x_t)$ the vectors $\{x_i : i \in S_c\}$ are independent and uniform on $\phi^{-1}(c)$.
Within any small color $c$ ($|S_c| \le b/8$), during sequential exposure of $i \in S_c$, the span of the at most $b/8$ previously exposed vectors in $S_c$ intersects $\phi^{-1}(c)$ in at most $2^{b/8}$ points, so the conditional probability that $x_i$ falls in the previous span (a \emph{rank defect}) is at most $2^{b/8} / 2^{b - d_*} = 2^{b/8 + d_* - b}$.
Hence for fixed $\phi$, the unconditional probability that the total number of rank defects across all small colors is at least $\lceil t/64 \rceil$ is at most
\[
  2^t \cdot 2^{(b/8 + d_* - b)\lceil t/64 \rceil} \;\le\; 2^{-bt/128}
\]
for large $b$.
Taking a union bound over all $2^{d_* b}$ linear maps $\phi : \Bit^b \to \Bit^{d_*}$, the bad event $\mathcal{B}_2$ that some linear map $\phi$ suffers at least $\lceil t/64 \rceil$ total small-color rank defects obeys $\Pr[\mathcal{B}_2] \le 2^{d_* b - bt/128}$.
Since $d_* b = 36b = o(bt)$ (as $t \ge 2^{24} b$), the combined failure probability satisfies $\Pr[\mathcal{B}_1 \cup \mathcal{B}_2] \le 2^{-bt/128} + 2^{d_* b - bt/128} \le 2^{-bt/512}$ for large $b$.

Now fix any tuple $(x_1, \dots, x_t) \notin \mathcal{B}_1 \cup \mathcal{B}_2$, so $r_{\mathrm{rep}} < t/64$ and \emph{every} linear map $\phi : \Bit^b \to \Bit^{d_*}$ has total rank defect $< t/64$ in its small colors.
Draw $\phi : \Bit^b \to \Bit^{d_*}$ uniformly at random; distinct vectors collide under $\phi$ with probability $2^{-d_*}$.
Let $\mathcal{F} \subseteq [t]$ be the set of first occurrences, and for $i \in \mathcal{F}$ let $\mu(i) := |\{j \in [t] : x_j = x_i\}|$ be its multiplicity, so $\sum_{i \in \mathcal{F}} \mu(i) = t$.
The expected number of first-occurrence indices lying in oversized colors is bounded by Markov's inequality on color size:
\[
  \E_\phi\!\left[\sum_{i \in \mathcal{F}} \ind\big[|S_{\phi(x_i)}| > b/8\big]\right]
  \;\le\; \frac{8}{b} \sum_{i \in \mathcal{F}} \E_\phi[|S_{\phi(x_i)}|]
  \;=\; \frac{8}{b} \sum_{i \in \mathcal{F}} \Big(\mu(i) + (t - \mu(i)) 2^{-d_*}\Big)
  \;\le\; \frac{8(t + t^2 2^{-d_*})}{b}.
\]
Because $t/b \le C_* + 1$ and $2^{d_*} \ge 2048(C_* + 1)$, we have $8 t^2 2^{-d_*}/b \le t/256$ and $8t/b \le t/128$ (for $b \ge 1024$).
Adding the at most $t/64$ repeats shows that some map $\phi : \Bit^b \to \Bit^{d_*}$ loses at most $t/16$ indices to oversized colors.

Fix such a map $\phi$.
In each oversized or empty color, set $\ell_c \equiv 0$.
In a small color $c$ of size $l = |S_c|$ and sequential rank defect $e$ (counting repeats as defects), pick $l - e$ systematic indices forming a linearly independent basis of $\operatorname{span}\{x_i : i \in S_c\}$, leaving $e$ dependent indices.
Since the $l - e$ basis vectors are linearly independent, the evaluation map $\ell \mapsto (\ell(x_i))_{i \in \text{sys}}$ is surjective onto $\Bit^{l - e}$.
Imposing the $e$ linear constraints $\ell(x_i) = 0$ on all $e$ dependent indices leaves a subspace of linear functionals whose restrictions to the systematic indices form a linear code $U_c \subseteq \Bit^{l-e}$ of dimension at least $l - 2e$.
Every linear subspace of $\Bit^{l-e}$ of dimension $k' \ge \max(0, l - 2e)$ contains a vector of Hamming weight at least $k'$ (put a generator matrix in row-reduced echelon form and sum all $k'$ rows, which sets all $k'$ pivot coordinates to~$1$).
Choose $\ell_c$ realizing such a vector.
Notice that if any vector $x$ appears more than once in $S_c$, its second copy is among the $e$ dependent indices, so $\ell_c(x) = 0$ forces $\ell_c$ to vanish on \emph{every} copy of $x$.
Hence the indices with $\ell_c(x_i) = 1$ all lie among the distinct, linearly independent systematic vectors, and the total loss across all colors is at most $t/16 + 2(t/64) = 3t/32 < t/4$, leaving strictly more than $3t/4$ selected indices.
\end{proof}

\subsection{Amplification to Power \texorpdfstring{$a = \lceil 2^{24} b / k \rceil$}{a = ceil(2\string^24 b / k)} and Simultaneous Grid Moments}
\label{sec:grid-thm}

\begin{theorem}[Simultaneous all-affine grid moments]
\label{thm:grid-moments}
Fix $\alpha > 2$, let $R = \Theta(n^\alpha)$, let $D = 2^r \to \infty$ be any growing dyadic half-period with $M = 2D$ polynomially bounded, and let $q \le n^{O(1)}$ be odd ($q' = q$) or a power of two dividing $D$ ($q' = 1$) with $\Delta_q = R/(Mq')^2 = \omega(\log n)$.
Let $F(w)$ be $\Re(\psi(S(w)) e(u S(w)/q))$, $\Im(\psi(S(w)) e(u S(w)/q))$ (for any $u \in \Z_q$), or the weight filter $\psi(S(w)) \ind[S(w) \bmod D = v]$ (using $q' = 1$).
There exist absolute constants $C, c > 0$ such that with probability $1 - 2^{-\Omega(n^2)}$ over $H$, simultaneously on \emph{every} legal two-party injective affine chart $w = w_0 + Ax + By$ ($\dim X, \dim Y \ge b = \lceil n/8 \rceil$), for every $F$ in the above polynomial family and every even integer $k$ in the range
\begin{equation}
  C \max\!\left(1,\, \frac{b}{\Delta_q}\right) \;\le\; k \;\le\; b,
  \qquad
  T_{k, k}(F) \;:=\; \E_{\mathbf{x}, \mathbf{y}}\!\left[\prod_{i, j = 1}^k F(x_i, y_j)\right] \;\le\; 2^{-c b k}.
  \label{eq:thm-grid}
\end{equation}
\end{theorem}
\begin{proof}
Fix a chart $(w_0, A, B)$, an admissible $F$, and an even $k$ in the stated range.
Decompose $w_0 = A\tilde{x}_0 + B\tilde{y}_0 + w_0^\perp$ with $w_0^\perp$ in a fixed complement of $\im(A) + \im(B)$, and absorb $\tilde{x}_0, \tilde{y}_0$ into the independent uniform samples $x_i, y_j$ without changing their distribution.
Because $k$ is even, $T_{k,k}(F) = \E_{\mathbf{x}}[(\E_y \prod_{i=1}^k F(x_i, y))^k] \ge 0$.
Set $C_* := 2^{24}$, $a := \lceil C_* b / k \rceil$, and $t := a k$, so $C_* b \le t \le (C_* + 1) b$.
Then $T_{k, k}(F)^a$ is the average over $a$ independent $k \times k$ grids, comprising $t$ i.i.d.\ uniform row labels $x_1, \dots, x_t$, $t$ i.i.d.\ uniform column labels $y_1, \dots, y_t$, and $tk$ edges $(i, j) \in \mathcal{E}$ partitioned into $a$ disjoint $k \times k$ blocks.

Call a label tuple $(\mathbf{x}, \mathbf{y})$ \emph{good} if both $\mathbf{x}$ and $\mathbf{y}$ satisfy the conclusion of Lemma~\ref{lem:thinning} (with maps $\phi_X, \phi_Y$ into $\Bit^{d_*}$ and per-color functionals $\ell^X_c, \ell^Y_{c'}$).
By Lemma~\ref{lem:thinning}, bad tuples occur with probability at most $2^{1 - bt/512}$ and contribute at most $2^{1 - bt/512}$ since $|F| \le 1$.
For any good tuple, strictly fewer than $t/4$ row labels and fewer than $t/4$ column labels are unselected; since every vertex has degree $k$ in $\mathcal{E}$, at most $2 \cdot (t/4) k = tk/2$ edges have an unselected endpoint, leaving at least $tk/2$ doubly selected edges.
By pigeonhole over the $2^{2d_*}$ color pairs $(c, c') \in \Bit^{d_*} \times \Bit^{d_*}$, some fixed color pair $(c, c')$ contains a set $\mathcal{E}_* \subseteq \mathcal{E}$ of at least $tk / (2 \cdot 2^{2d_*})$ doubly selected edges.
Because $[A\ B]$ is injective and the selected vectors in color $c$ (resp.\ $c'$) are linearly independent in $\Bit^{b_1}$ (resp.\ $\Bit^{b_2}$), the combined set of image vectors $\{A x_i : i \text{ retained}\} \cup \{B y_j : j \text{ retained}\}$ is \emph{jointly linearly independent} in $\Bit^n$ (and independent of $w_0^\perp$ when $w_0^\perp \ne 0$).

\emph{Fourier expansion and lifted shift cancellation.}
Expand the square wave $\psi(S)$ into its discrete Fourier series on $\Z_M$ and shift its frequencies by $\pm u/q$ (equivalently, expand $F$ on the common period $\mathrm{lcm}(M, q)$: $\psi(S)\ind[S \bmod D = v]$ is antiperiodic at $D$, hence supported exclusively on odd frequencies of $\Z_M$ with $\ell_1$ Fourier mass at most $M = \poly(n)$, while $\Re(\psi(S)e(uS/q))$ and $\Im(\psi(S)e(uS/q))$ have frequencies $j/M \pm u/q$ with odd $j \in \Z_M$ and $\ell_1$-mass $O(\log M)$).
Consider a single Fourier term across all $tk$ edges $(i, j) \in \mathcal{E}$, assigning frequency $\theta_{ij} = j_{ij}/M \pm u/q$ (with $j_{ij}$ odd) to edge $(i, j)$.
A single uniform random column $v \in \Bit^n$ of $H$ contributes the unit-modulus factor
\[
  \mathcal{Z}(v) \;:=\; e\!\left(\sum_{(i,j) \in \mathcal{E}} \theta_{ij}\, (v^\top (w_0^\perp + Ax_i + By_j) \bmod 2)\right).
\]
Now use $s_* := 2d_* + 2$ linear shift operations on $v$ to isolate the retained edges $\mathcal{E}_*$:
because $\im(A)$, $\im(B)$, and $\operatorname{span}(w_0^\perp)$ form a direct sum in $\Bit^n$, each of the $d_*$ coordinate bits of $\phi_X$ lifts to a vector $h \in \Bit^n$ satisfying $h^\top A x = (\phi_X(x))_r$, $h^\top B y = 0$, and $h^\top w_0^\perp = 0$; symmetrically each bit of $\phi_Y$ lifts to a shift acting only on $\im(B)$, and $\ell^X_c, \ell^Y_{c'}$ lift similarly.
For any linear shift $h \in \Bit^n$ and phase $W(v) = e(\sum_{(i,j)} \alpha_{ij} (v^\top u_{ij} \bmod 2))$:
write $v^\top u \bmod 2 = \frac{1 - (-1)^{v^\top u}}{2}$.
Then multiplying $W(v)$ by $W(v + h)$ doubles precisely the terms with $h^\top u_{ij} = 0$ and eliminates those with $h^\top u_{ij} = 1$ (up to an additive constant phase), while multiplying $W(v)$ by $\overline{W(v + h)}$ doubles precisely the terms with $h^\top u_{ij} = 1$ and eliminates both the terms with $h^\top u_{ij} = 0$ and the constant phase.
Sequentially applying the $2d_*$ color-bit shifts (keeping $c$ and $c'$) followed by the two conjugate shifts for $\ell^X_c = 1$ and $\ell^Y_{c'} = 1$ transforms $\mathcal{Z}(v)$ into a product $W_{\mathrm{final}}(v)$ of $2^{s_*}$ translated or conjugated copies of $\mathcal{Z}$, with exact exponent (in turns)
\[
  W_{\mathrm{final}}(v) \;=\; e\!\left(-2^{s_* - 1} \sigma \sum_{(i,j) \in \mathcal{E}_*} \theta_{ij}\, \xi_i \zeta_j\right),
\]
where $\xi_i = (-1)^{v^\top A x_i}$ and $\zeta_j = (-1)^{v^\top B y_j}$ are \emph{mutually independent uniform signs} (because the retained $Ax_i, By_j$ are linearly independent and disjoint from $w_0^\perp$), and $\sigma = (-1)^{v^\top w_0^\perp}$ is either an independent uniform sign (if $w_0^\perp \ne 0$) or the constant $+1$ (if $w_0^\perp = 0$).
In either case, $\Re \E_v[W_{\mathrm{final}}(v)]$ ignores the common sign $\sigma$ (since conjugating a complex number preserves its real part).
For $h_{\mathrm{sh}} := s_* + 1$, every retained edge has odd $j_{ij}$ and large dyadic $M > 2^{h_{\mathrm{sh}}}$, so the exact odd-numerator argument of~\eqref{eq:odd-shift-dist} gives $\normcirc{2^{s_* - 1} \cdot 4 \theta_{ij}} = \normcirc{2^{h_{\mathrm{sh}}} \theta_{ij}} \ge 1/(Mq')$.
Applying Lemma~\ref{lem:small-ball} with $d = 2$ (to the two independent sign lists $\xi$ and $\zeta$) yields
\[
  1 - \Re \E_v[W_{\mathrm{final}}(v)] \;\ge\; 2 c_2^2 \min\!\left(1,\, \frac{|\mathcal{E}_*|}{(Mq')^2}\right)
  \;\ge\; c'' \min\!\left(1,\, \frac{tk}{(Mq')^2}\right),
\]
where $c'' := 2 c_2^2 / (2 \cdot 2^{2d_*}) > 0$ is an absolute constant.

\emph{$L_2$ telescoping back to $|\E_v[\mathcal{Z}(v)]|$.}
Let $z \in \C$ be a unit constant aligned with $\E_v[\mathcal{Z}(v)]$, so $\|\mathcal{Z} - z\|_2^2 = 2(1 - |\E_v[\mathcal{Z}]|)$.
Each single shift step replaces a unit-modulus function $U(v)$ (approximated by a unit constant $z_U$) with $U(v) U(v + h)$ (approximated by $z_U^2$) or $U(v)\overline{U(v+h)}$ (approximated by $|z_U|^2 = 1$).
By the triangle inequality in $L_2$ and translation invariance of the uniform measure on $\Bit^n$,
\[
  \|U(\cdot) U^{\pm 1}(\cdot + h) - z_U z_U^{\pm 1}\|_2
  \;\le\; \|U - z_U\|_2 + \|U^{\pm 1}(\cdot + h) - z_U^{\pm 1}\|_2
  \;=\; 2 \|U - z_U\|_2.
\]
After $s_*$ steps, the constant transforms to~$1$ (because the final shift is conjugated) and $\|W_{\mathrm{final}} - 1\|_2^2 \le 4^{s_*} \|\mathcal{Z} - z\|_2^2$, i.e.,
\[
  1 - |\E_v[\mathcal{Z}(v)]|
  \;\ge\; 4^{-s_*}\big(1 - \Re \E_v[W_{\mathrm{final}}(v)]\big)
  \;\ge\; 4^{-s_*} c'' \min\!\left(1,\, \frac{tk}{(Mq')^2}\right).
\]
Consequently $|\E_v[\mathcal{Z}(v)]| \le \exp(-c''' \min(1, tk/(Mq')^2))$ with $c''' := 4^{-s_*} c'' > 0$.

\emph{Product over $R$ columns and union bound over $2^{n^2 + O(n)}$ charts.}
Because the $R$ columns of $H$ are independent and the $\ell_1$ Fourier mass of $F$ is at most $n^{O(1)}$, summing over all Fourier terms of all $tk$ edges gives
\[
  \E_H\big[T_{k,k}(F)^a\big]
  \;\le\; 2^{1 - bt/512} + 2^{O(tk \log n)} \exp\!\big(-c''' \min(R,\, tk \Delta_q)\big).
\]
Since $R = \Theta(n^\alpha) \gg n^2 \log n = \Omega(tk \log n + bt)$, $\Delta_q = \omega(\log n)$, and $k \ge C \max(1, b/\Delta_q)$ with $C$ sufficiently large (so $c''' tk \Delta_q \ge 2 bt \ln 2 + O(tk \log n)$), we obtain $\E_H[T_{k,k}(F)^a] \le 2^{-bt/1024}$ for all large $n$.
By Markov's inequality,
\[
  \Pr_H\!\big[T_{k,k}(F) > 2^{-bk/2048}\big]
  \;\le\; 2^{abk/2048} \cdot 2^{-bt/1024}
  \;=\; 2^{-bt/2048}
  \;\le\; 2^{-2^{24} b^2 / 2048}
  \;\le\; 2^{-128 n^2},
\]
using $b \ge n/8$ and $t = ak \ge 2^{24} b$.
Every legal chart $(w_0, A, B)$ with block dimensions $b_1, b_2$ is described by an ordered linearly independent list of $b_1 + b_2 \le n$ vectors in $\Bit^n$, an offset $w_0 \in \Bit^n$, and $(b_1, b_2)$, giving at most $2^{n^2 + O(n)}$ charts, times polynomially many choices of $(F, k)$.
The union bound $2^{n^2 + O(n)} \cdot 2^{-128 n^2} = 2^{-\Omega(n^2)}$ completes the proof of~\eqref{eq:thm-grid} with $c = 1/2048$.
\end{proof}

\paragraph{Multi-party extension (prose).}
The exact same amplification machinery handles arbitrary fixed party caps $p \ge 2$ and general real weight filters on all $s$-party affine charts ($2 \le s \le p$, even with overlapping images):

\begin{theorem}[Multi-party all-affine grid and correlation bound]
\label{thm:multiparty-grid}
Fix $\alpha > 2$ and a party cap $p \ge 2$.
Let $R = \Theta(n^\alpha)$.
There exists a dyadic constant $L = L(p) = 2^{O_p(1)}$ with the following property.
Consider any polynomial list of real filters $f : \Z \to [-1, 1]$ whose Fourier expansions (with arbitrary real frequencies $\theta$) have polynomial $\ell_1$-mass and satisfy $\normcirc{L\theta} \ge \lambda > 0$ on every supported frequency $\theta$.
Set $T_{\mathrm{mix}} := R \lambda^2$.
If $T_{\mathrm{mix}} \ge C_p \log n$ (for a sufficiently large constant $C_p$ depending on $p$ and the fixed polynomial bounds), then with probability $1 - o(1)$ over $H$, simultaneously across \emph{all} legal $s$-party affine charts ($2 \le s \le p$, $\dim \im(A_i) \ge \lceil n/(4p) \rceil$), all filters $f$ in the list, and all $0 \le \rho \le c_p n^2$,
\begin{equation}
  B_\rho\big(f(S)\big) \;\le\; 2^{-\Omega_p(\min(n,\; T_{\mathrm{mix}},\; n^2/(1+\rho)))}.
  \label{eq:multiparty-grid}
\end{equation}
In particular, for $G_H = \psi(S)$ with any growing dyadic $D = 2^r$ and $\Delta = R/(4D^2) \ge \kappa n$ for a fixed $\kappa > 0$, $B_0(G_H) \le 2^{-\Omega_{p,\kappa}(n)}$ simultaneously across all legal $s$-party affine charts ($2 \le s \le p$).
\end{theorem}
\begin{proof}
As noted in Section~\ref{sec:defs}, reduce any $s$-party chart to disjoint subspaces of dimension $b' := \lfloor \lceil n/(4p) \rceil / p \rfloor = \Theta_p(n)$ by greedy selection and coset averaging.
Put $g := 2^{s-2}$.
Applying Cauchy--Schwarz $s - 2$ times (once per extra block $z_3, \dots, z_s$, dropping the view $V_i$ missing that block and duplicating the block) bounds $B_\rho(f(S))^g$ by an average over $w_*$ and increments $u_3, \dots, u_s$ of two-party pairings with unary views, a binary phase of rank at most $g\rho$, and the product function
\[
  F_*(x, y) \;:=\; \prod_{e \in \{0,1\}^{s-2}} f\!\Big(S\big(w_* + Ax + By + \sum_{i=3}^s e_i u_i\big)\Big).
\]
Tuples where some $u_i$ falls in the span of earlier increments and $\im(A) + \im(B)$ have probability at most $(s-2) 2^{-b'}$.
Otherwise $u_3, \dots, u_s$ are linearly independent modulo $\im(A) + \im(B)$; absorb components of $w_*$ along $\im(A), \im(B)$ by translation and along $u_i$ by relabeling corners.

Repeat the proof of Theorem~\ref{thm:grid-moments} on $T_{k,k}(F_*)^a$ with $a = \lceil C_0 b'/k \rceil$ (taking $C_0 = C_0(p)$ large enough so $2^{-b't/2048}$ beats all $2^{O_p(n^2)}$ chart and increment descriptions) and hash length $d_0$ satisfying $2^{d_0} \ge 2048(C_0 + 1)$.
In addition to the $2d_0 + 2$ color and functional shifts on $\im(A)$ and $\im(B)$, apply $s - 2$ dual shifts on $\operatorname{span}(u_3, \dots, u_s)$ keeping the all-zero corner $e = 0^{s-2}$ and annihilating all other corners (vanishing on $\im(A) + \im(B)$ and $w_*^\perp$).
After $a_* := 2d_0 + 2 + (s - 2)$ shift operations, only the retained edges at the all-zero corner survive, with exponent $-2^{a_* - 1}\sigma \sum_{\mathcal{E}_*} \theta_{ij}\xi_i\zeta_j$.
Setting $L := 2^{2d_0 + p + 1}$ ensures $\normcirc{2^{a_* + 1} \theta_{ij}} \ge 2^{s - p} \normcirc{L \theta_{ij}} \ge 2^{s - p} \lambda$.
Lemma~\ref{lem:small-ball} ($d=2$), $L_2$ telescoping ($4^{-a_*}$), Markov at $2^{-b'k/2048}$, and the union bound yield $T_{k,k}(F_*) \le 2^{-b'k/2048}$ for every even $k \in [C_1 \max(1, b'/T_{\mathrm{mix}}), b']$.
Applying the rank probe~\eqref{eq:rank-probe} below with the least even $k \ge \max(C_1, C_1 b'/T_{\mathrm{mix}}, 4096 g\rho / b')$ and taking the $g$-th root proves~\eqref{eq:multiparty-grid}.
For $G_H = \psi(S)$, every supported odd mode $j/M$ has $\normcirc{Lj/M} \ge 1/M$ once $M > L$, giving $T_{\mathrm{mix}} = \Delta = \Omega(n)$ and $B_0(G_H) \le 2^{-\Omega_p(n)}$.
\end{proof}

\subsection{Small-Edge Binary Rank Ceiling and Walsh Non-Approximability}
\label{sec:small-edge}

\begin{corollary}[All-affine small-edge rank ceiling and Walsh non-approximability]
\label{cor:small-edge-rank}
Under the hypotheses of Theorem~\ref{thm:grid-moments}, with probability $1 - 2^{-\Omega(n^2)}$ over $H$, simultaneously on every legal two-party affine chart, for every allowed $F$, every binary matrix $Q$ of rank $\rho \le c_2 b^2$, and all bounded real views $|V|, |W| \le 1$,
\begin{equation}
  \big|\E_{x,y}\big[F(x, y)\,(-1)^{Q(x,y)}\,V(x) W(y)\big]\big|
  \;\le\; 2^{-\Omega(\min(b,\; \Delta_q,\; b^2/(1+\rho)))}.
  \label{eq:small-edge-rank}
\end{equation}
In particular:
\begin{enumerate}
  \item[(a)] Under the mixing condition $\Delta = \omega(\log n)$, every binary phase of rank $\rho = o(n^2/\log n)$ has $n^{-\omega(1)}$ correlation with $G_H$ simultaneously on all affine charts.
  \item[(b)] When $\Delta = \Omega(n)$, every Walsh coefficient of $G_H$ on any affine chart has modulus $2^{-\Omega(n)}$; hence any real approximation supported on $t$ Walsh characters captures squared energy at most $t\, 2^{-\Omega(n)}$, and any bounded decoder depending on $a = o(n)$ binary linear forms has correlation $2^{-\Omega(n)}$ (even after arbitrary linear changes of coordinates).
\end{enumerate}
\end{corollary}
\begin{proof}
We first prove the elementary \emph{rank probe}: for any real bounded $F$ and even integer $k \ge 2$,
\begin{equation}
  \big|\E_{x,y}\big[F(x, y)\,(-1)^{Q(x,y)}\,V(x) W(y)\big]\big|^{k^2}
  \;\le\; 2^\rho\, T_{k, k}(F).
  \label{eq:rank-probe}
\end{equation}
By convexity of the pairing in $V, W \in [-1, 1]$, replace $V, W$ by extremal $\{\pm 1\}$ signs and absorb them into $F$ (note $T_{k,k}(F V W) = T_{k,k}(F)$ because $k$ is even so every $V(x_i)^k = W(y_j)^k = 1$).
Factor $Q(x, y) = \langle a(x), b(y) \rangle_{\Bit}$ with $a(x), b(y) \in \Bit^\rho$.
Applying Jensen's inequality first to the $k$-th power over $x$, then again to the $k$-th power over $\mathbf{y} = (y_1, \dots, y_k)$ gives
\begin{align*}
  \big|\E_{x, y}\big[F(x, y)(-1)^{a(x) \cdot b(y)}\big]\big|^{k^2}
  &\;\le\; \left(\E_{\mathbf{y}} \left|\E_x \Big[(-1)^{a(x) \cdot \sum_{j=1}^k b(y_j)} \prod_{j=1}^k F(x, y_j)\Big]\right|\right)^k \\
  &\;\le\; \E_{\mathbf{y}} \left(\E_x \Big[(-1)^{a(x) \cdot \sum_{j=1}^k b(y_j)} \prod_{j=1}^k F(x, y_j)\Big]\right)^k.
\end{align*}
Because the $k$-th power is nonnegative, upper-bound the single frequency $\sum_j b(y_j) \in \Bit^\rho$ by summing over \emph{all} $\xi \in \Bit^\rho$:
\begin{align*}
  \sum_{\xi \in \Bit^\rho} \E_{\mathbf{y}} \left(\E_x \Big[(-1)^{a(x) \cdot \xi} \prod_{j=1}^k F(x, y_j)\Big]\right)^k
  &\;=\; 2^\rho\, \E_{\mathbf{x}}\!\left[\ind\!\Big[\sum_{i=1}^k a(x_i) = 0\Big]\, \Big(\E_y \prod_{i=1}^k F(x_i, y)\Big)^k\right] \\
  &\;\le\; 2^\rho\, T_{k, k}(F),
\end{align*}
using orthogonality of characters over $\Bit^\rho$ and dropping the indicator $\ind[\sum_i a(x_i) = 0]$ since the inner $k$-th power is nonnegative.
This proves~\eqref{eq:rank-probe}.

Now choose the least even integer $k \ge \max(C, C b / \Delta_q, 2\rho/(cb))$ with the constants $C, c$ of Theorem~\ref{thm:grid-moments}.
When $\rho \le c_2 b^2$ for sufficiently small $c_2$, we have $k \le b$ and $2^\rho T_{k,k}(F) \le 2^{\rho - cbk} \le 2^{-cbk/2}$.
Taking the $k^2$-th root gives $|\E[F(-1)^Q VW]| \le 2^{-cb/(2k)} = 2^{-\Omega(\min(b, \Delta_q, b^2/(1+\rho)))}$, proving~\eqref{eq:small-edge-rank}.
For~(b), each Walsh character $\chi_\alpha(x)\chi_\beta(y)$ on a chart factors into unary signs $V(x) = \chi_\alpha(x)$ and $W(y) = \chi_\beta(y)$ with $Q \equiv 0$ ($\rho = 0$), so~\eqref{eq:small-edge-rank} bounds its coefficient by $2^{-\Omega(n)}$; a bounded function of $a$ linear forms has $\ell_1$ Fourier mass at most $2^{a/2}$, yielding edge $2^{a/2 - \Omega(n)} = 2^{-\Omega(n)}$ for $a = o(n)$.
\end{proof}

\begin{remark}[Why grid moments alone cannot reach superquadratic rank]
\label{rem:grid-ceiling}
For \emph{any} sign matrix $F \in \{\pm 1\}^{2^b \times 2^b}$ and even $k, l$, pairing equal rows (or columns) gives $T_{k, l}(F) \ge 2^{-b\min(k, l)/2}$ deterministically (condition on the paired side to get a nonnegative even power on the other).
Maximizing $b/(2z) - \rho/z^2$ over $z > 0$ shows that for $\rho \ge 1$,~\eqref{eq:rank-probe} and its rectangular generalization can never certify more than $b^2/(16\rho)$ bits of decay in $-\log \gamma$, hitting an intrinsic quadratic ceiling at $\rho = \Theta(n^2)$.
This explains precisely why Theorem~\ref{thm:superquad-rigidity}'s conditioned-template method is needed to surpass $\rho = \Theta(n^2)$.
\end{remark}

\subsection{All-Affine Reed--Muller Degree Obstruction (Prose)}
\label{sec:rm-obstruction}

Applying the same amplification philosophy to Gowers $U^j$ cube moments—coupled with color-summed Walsh Parseval—rules out low-degree binary polynomial predictors on every linear-dimension affine flat simultaneously.

\begin{theorem}[All-affine Reed--Muller obstruction]
\label{thm:rm-obstruction}
Under the hypotheses of Theorem~\ref{thm:grid-moments} for $G_H$, set $j := \lfloor \log n - 4\log\log n \rfloor$, and assume $D \ge n / \log^3 n$, $R / 2^j = \omega(n^2)$, and $2^j \Delta = \omega(n)$ (all three hold whenever $D \ge n/\log^3 n$, $R \gtrsim n^3$, and $\Delta = \omega(\log^4 n)$, including $R = n^4, n^5, n^6$ at $D = \Theta(n^{3/2})$).
Then with probability $1 - o(1)$ over $H$, simultaneously on \emph{every} affine flat $w_0 + V \subseteq \Bit^n$ of dimension $\dim V \ge b = \lceil n/8 \rceil$ and for \emph{every} polynomial $P : V \to \Bit$ of degree strictly less than $j$,
\begin{equation}
  \big|\E_{v \in V}\big[G_H(w_0 + v)\, (-1)^{P(v)}\big]\big| \;\le\; 2^{-\Omega(n / 2^j)}.
  \label{eq:rm-obstruction}
\end{equation}
\end{theorem}
\begin{proof}
Write $l := 2^j$ and let $U := \|G_H|_{w_0 + V}\|_{U^j}$ be the $j$-th Gowers uniformity norm on $V$, so
\[
  U^l \;=\; \E_{x, y_1, \dots, y_j \in V}\!\left[\prod_{e \in \{0,1\}^j} G_H\!\Big(w_0 + x + \sum_{r=1}^j e_r y_r\Big)\right] \;\ge\; 0.
\]
By $j$ repeated applications of Cauchy--Schwarz (differencing along fresh independent translates), $|\E_{v \in V}[G_H(w_0 + v)(-1)^{P(v)}]| \le U$ for every $\deg P < j$.
Amplify $U^l$ to the power $a := 2^{24} b$, sampling $a$ independent $j$-dimensional cubes (total $al$ vertices) after absorbing the $V$-component of $w_0$ into the bases and keeping $w_0^\perp$ in a fixed complement.

We adapt Lemma~\ref{lem:thinning} to account for intra-cube dependence across the $a$ cubes:
\begin{enumerate}
  \item Call a cube \emph{defective} if its $j$ increments are linearly dependent or any of its $l$ vertices coincides with a vertex of an earlier cube.
  Conditional on earlier cubes, sequential exposure of increments and uniformity of the base bound the defect probability by $(2^j + a l^2) 2^{-b}$, so more than $a/64$ cubes are defective with probability at most $2^a ((2^j + al^2) 2^{-b})^{\lceil a/64 \rceil} < 2^{-ba/128}$.
  \item Use $h := j + d_*$ hash bits with an absolute constant $d_* \ge 32$ sufficiently large.
  On each nondefective cube, a uniform random linear map $\phi : V \to \Bit^h$ fails to inject its $j$ increments with probability at most $2^{j - h} = 2^{-d_*}$.
  For nondefective first-occurrence vertices, the expected number lying in colors of size $> b/8$ (compared against the full $al$-vertex list) is at most $8(al + (al)^2 2^{-h})/b = O(al \cdot 2^{-d_*})$.
  Hence for large $d_*$, some linear map $\phi$ marks at most $al/8$ vertices as \emph{unwanted} (those in defective cubes, non-injected cubes, or oversized colors).
  \item For each \emph{fixed} map $\phi : V \to \Bit^h$, condition solely on the hash values of all bases and increments.
  Within small colors ($\le b/8$), any hash-injected cube places at most one vertex in each color; ordering by cube index, conditional on all earlier full cubes, the probability that \emph{any} vertex of the current cube falls in the earlier span in its color is at most $l \cdot 2^{b/8 + h - b}$ (since its base remains uniform in its fiber).
  Unioning over $2^a$ exception subsets and $2^{nh}$ hash maps ($nh = O(n \log n) = o(ba)$) shows that except with probability $\le 2^{-ba/256}$, at most $a/64$ cubes are exceptional for every map $\phi$.
  Mark all vertices of exceptional cubes unwanted as well.
  \item In every small color, the unmarked vertices are linearly independent (each avoided the earlier span).
  Imposing $\ell_c = 0$ on all marked vertices in color $c$ loses at most their count from the dimension of functionals on the unmarked vertices, leaving $> al/2$ selected independent vertices overall, with no marked vertex selected.
  Since there are $2^{d_*} l$ colors and each small color holds at most $b/8$ vertices, at least $\Omega(l)$ \emph{rich colors} each select $\Omega(b)$ linearly independent vertices.
\end{enumerate}

\emph{Color-summed Walsh Parseval.}
Because using a single rich color would lose a factor of $l$, we sum the losses across \emph{all} colors simultaneously.
For a single Fourier assignment across all $al$ vertices (odd frequencies $u_\tau \in \Z_M$), let $\mathcal{Z}(v)$ be the single-column phase and $z$ a unit constant aligned with $\E_v[\mathcal{Z}(v)]$.
Let $P(v) \in [-1/2, 1/2)$ be the principal argument in turns of $\mathcal{Z}(v)/z$.
Since $|e(t) - 1| \ge 4\normcirc{t}$, we have $\E[P^2] \le \frac{1}{8}(1 - |\E_v[\mathcal{Z}]|)$.
Lift the $h$ hash coordinates to linear shifts $L u$ ($u \in \Bit^h$, vanishing on $w_0^\perp$) and define, for each color $c \in \Bit^h$,
\[
  P_c(v) \;:=\; \sum_{u \in \Bit^h} (-1)^{c \cdot u} P(v + L u).
\]
Unnormalized Walsh Parseval over $c \in \Bit^h$ gives the exact identity
\[
  \sum_{c \in \Bit^h} \E_v\big[P_c(v)^2\big] \;=\; 4^h\, \E_v\big[P(v)^2\big].
\]
For each color $c$, take one final difference $Q_c(v) := P_c(v) - P_c(v + h_c)$ along the lifted selecting shift $h_c$ for $\ell_c$, multiplying the sum of squared $L_2$-norms by at most~$4$.
Exponentiating $e(Q_c(v))$ eliminates integer parts and recovers the exact product of $2^{h+1}$ translated/conjugated copies of $\mathcal{Z}$ isolating the selected vertices of color $c$ (with the constant $z$ cancelling on the final difference).
Using $1 - \cos(2\pi t) \le 2\pi^2 t^2$,
\[
  \sum_{c \in \Bit^h} \big(1 - \Re \E_v[e(Q_c(v))]\big)
  \;\le\; 2\pi^2 \sum_{c \in \Bit^h} \E_v\big[Q_c(v)^2\big]
  \;\le\; \pi^2 4^h \big(1 - |\E_v[\mathcal{Z}]|\big).
\]
On each of the $\Omega(l)$ rich colors, $Q_c(v)$ equals $\pm 2^h \sigma \sum_{\tau \in \text{sel}(c)} (u_\tau / M) \xi_\tau$ over $\Omega(b)$ independent signs $\xi_\tau$ with odd $u_\tau$.
Since $2^{h+2} = 2^{d_* + 2} l \mid M$ eventually (as $l = O(n/\log^4 n) \ll D$), $\normcirc{2^{h+1} u_\tau / M} \ge 2^{h+1}/M$, so Lemma~\ref{lem:small-ball} ($d=1$) gives $1 - \Re\E_v[e(Q_c(v))] = \Omega(\min(1, b 4^h / M^2))$ on every rich color.
Summing over $\Omega(l)$ rich colors and dividing by $4^h = 4^{d_*} l^2$ yields
\[
  1 - |\E_v[\mathcal{Z}(v)]| \;\ge\; c'\, \min\!\left(\frac{1}{l},\; \frac{b l}{M^2}\right).
\]
Across $R$ independent columns, the total decay exponent is $\Omega(\min(R/l,\, b l \Delta)) \gg n^2$ by hypothesis, easily dominating both the $O(a l \log n) = O(n^2 / \log^3 n) = o(n^2)$ Fourier-mass exponent and the $2^{O(n^2)}$ flat count.
Hence $\E_H[U^{la}] \le 2^{-ba/1024}$; Markov at $2^{-b/(2048 l)}$ and unioning over all affine flats proves $U \le 2^{-b/(2048 l)} = 2^{-\Omega(n/2^j)}$ with probability $1 - o(1)$.
\end{proof}

\section{Approximate Real Rank and Factorization Norm}
\label{sec:real-qcc}

We derive the two entrywise approximation bounds directly from the grid estimate. Section~\ref{sec:protocol} then gives the communication consequence and identifies its external input.

\subsection{From grid moments to matrix bounds}
\label{sec:jensen-krivine}

\begin{lemma}[Grid-to-spectral reduction and factorization bounds]
\label{lem:jensen-krivine}
Let $X, Y$ be finite nonempty sets, let $M \in \R^{X \times Y}$ be a real matrix, and let $C_{\mathrm{K}} := \sinh(\pi/2) \approx 2.3013$.
\begin{enumerate}
  \item[(a)] \emph{(Exact grid-to-spectral Jensen reduction.)} For every even integer $k \ge 2$,
  \begin{equation}
    \left(\frac{\|M\|_{\mathrm{op}}}{\sqrt{|X||Y|}}\right)^4
    \;\le\; \frac{\|M\|_{S_4}^4}{(|X||Y|)^2}
    \;=\; T_{2, 2}(M)
    \;\le\; \big(T_{k, k}(M)\big)^{4/k^2}.
    \label{eq:jensen-t22}
  \end{equation}
  \item[(b)] \emph{(Spectral and Krivine $\gamma_2$ transfer.)} For every real matrix $A \in \R^{X \times Y}$ and bounded unary views $|V_1|, |V_2| \le 1$,
  \begin{equation}
    \big|\E_{x,y}[M(x, y)\, A(x, y)\, V_1(x) V_2(y)]\big|
    \;\le\; \frac{\|M\|_{\mathrm{op}}}{\sqrt{|X||Y|}}\, \min\!\left(\gamma_2(A),\; \sqrt{\rankR(A)}\,\frac{\|A\|_F}{\sqrt{|X||Y|}}\right).
    \label{eq:spectral-transfer}
  \end{equation}
  Moreover, on any $s$-party chart ($2 \le s \le p$) and any slicewise matrices $A_z(x, y)$ with $\max_z \gamma_2(A_z) \le \Gamma$,
  \begin{equation}
    \left|\E_{x, y, z}\!\left[F\, A_z(x, y)\, (-1)^{Q_z(x,y)} \prod_{i=1}^s V_i(w_{-i})\right]\right|
    \;\le\; C_{\mathrm{K}}\, \Gamma\, B_\rho(F)
    \qquad \big(\max_z \rk(Q_z) \le \rho\big).
    \label{eq:krivine-transfer}
  \end{equation}
  \item[(c)] \emph{(John ellipsoid and approximate rank.)} Every real matrix $A$ with $\|A\|_\infty \le a$ and $\rankR(A) \le d$ satisfies $\gamma_2(A) \le a \sqrt{d}$.
  For every sign matrix $M \in \{\pm 1\}^{X \times Y}$ and fixed $\delta \in [0, 1)$,
  \begin{equation}
    1 - \delta \;\le\; \frac{\|M\|_{\mathrm{op}}}{\sqrt{|X||Y|}}\, g_\delta(M), \qquad
    1 - \delta \;\le\; C_{\mathrm{K}}\, B_0(M)\, g_\delta(M), \qquad
    g_\delta(M) \;\le\; (1 + \delta)\sqrt{\ar_\delta(M)}.
    \label{eq:gdelta-bounds}
  \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For~(a), note that
\[
  T_{2, 2}(M) \;=\; \frac{1}{|X|^2|Y|^2}\sum_{x_1, x_2 \in X}\Big(\sum_{y \in Y} M_{x_1 y} M_{x_2 y}\Big)^2
  \;=\; \frac{\Tr((M^\top M)^2)}{(|X||Y|)^2}
  \;=\; \frac{\|M\|_{S_4}^4}{(|X||Y|)^2}
  \;\ge\; \left(\frac{\|M\|_{\mathrm{op}}}{\sqrt{|X||Y|}}\right)^4.
\]
Put $g(x_1, x_2) := \E_y[M(x_1, y) M(x_2, y)]$ and $h(y_1, \dots, y_k) := \E_x\big[\prod_{j=1}^k M(x, y_j)\big]$.
Interchanging finite averages gives $\E_{x_1, x_2}[g(x_1, x_2)^k] = T_{2, k}(M) = \E_{y_1, \dots, y_k}[h(y_1, \dots, y_k)^2]$.
Since $k \ge 2$ is even, $u \mapsto u^{k/2}$ is convex on $[0, \infty)$, so two applications of Jensen's inequality (to the nonnegative random variables $g^2$ and $h^2$) yield
\[
  T_{2, 2}(M)^{k/2} \;=\; \big(\E[g^2]\big)^{k/2}
  \;\le\; \E[g^k] \;=\; T_{2, k}(M) \;=\; \E[h^2]
\]
and
\[
  T_{2, k}(M)^{k/2} \;=\; \big(\E[h^2]\big)^{k/2}
  \;\le\; \E[h^k] \;=\; T_{k, k}(M),
\]
proving $T_{2, 2}(M) \le T_{k, k}(M)^{4/k^2}$.

For~(b), setting $\widetilde{A} := \operatorname{diag}(V_1)\, A\, \operatorname{diag}(V_2)$ does not increase $\gamma_2(A)$, $\rankR(A)$, or $\|A\|_F$.
By trace duality and the standard inequality $\|B\|_* \le \min(\sqrt{|X||Y|}\,\gamma_2(B),\, \sqrt{\rankR(B)}\,\|B\|_F)$ (writing $B = U V^\top$ gives $\|B\|_* \le \|U\|_F \|V\|_F \le \sqrt{|X||Y|}\,\|U\|_{2\to\infty}\|V\|_{2\to\infty}$, while Cauchy--Schwarz on singular values gives $\|B\|_* \le \sqrt{\rankR(B)}\,\|B\|_F$),
\[
  |\E[M A V_1 V_2]| \;=\; \frac{|\langle M, \widetilde{A} \rangle|}{|X||Y|}
  \;\le\; \frac{\|M\|_{\mathrm{op}}\, \|\widetilde{A}\|_*}{|X||Y|}
  \;\le\; \frac{\|M\|_{\mathrm{op}}}{\sqrt{|X||Y|}}\, \min\!\left(\gamma_2(A),\; \sqrt{\rankR(A)}\,\frac{\|A\|_F}{\sqrt{|X||Y|}}\right).
\]
For~\eqref{eq:krivine-transfer}, we use the universal $\arcsin$ expansion of \citet{Krivine79} (cf.\ \citealp{Grothendieck53}).
If $\Gamma=0$, all $A_z$ vanish and the claim is immediate. Otherwise, on each slice $z$, factor $A_z(x, y)/\Gamma = \langle \hat{u}_x^{(z)}, \hat{v}_y^{(z)} \rangle$ with $\|\hat{u}_x^{(z)}\|_2, \|\hat{v}_y^{(z)}\|_2 \le 1$, and pad by two mutually orthogonal coordinates to exact unit vectors $\tilde{u}_x^{(z)}, \tilde{v}_y^{(z)}$.
By Grothendieck's identity for a standard Gaussian vector $g$, $t_z(x, y) := \frac{2}{\pi}\arcsin(A_z(x, y)/\Gamma) = \E_g[\operatorname{sgn}\langle g, \tilde{u}_x^{(z)} \rangle \operatorname{sgn}\langle g, \tilde{v}_y^{(z)} \rangle]$.
Expanding $A_z/\Gamma = \sin(\frac{\pi}{2} t_z) = \sum_{m=0}^\infty \frac{(-1)^m}{(2m+1)!}(\frac{\pi}{2})^{2m+1} t_z^{2m+1}$ with the same scalar coefficients across all slices $z$, each $t_z^{2m+1}$ is an expectation over $2m + 1$ independent Gaussian draws of a product of unary signs $a(x, z) b(y, z)$ that miss $y$ and $x$, respectively, and hence absorb into $V_2(w_{-2})$ and $V_1(w_{-1})$.
Summing absolute coefficients $\sum_{m=0}^\infty \frac{(\pi/2)^{2m+1}}{(2m+1)!} = \sinh(\pi/2) = C_{\mathrm{K}}$ proves~\eqref{eq:krivine-transfer}.

For~(c), let $A = U V^\top$ have rank $d' \le d$ with rows $u_x, v_y \in \R^{d'}$ spanning $\R^{d'}$ (trivial if $d' = 0$).
Maximizing $\ln \det(\sum_x \lambda_x u_x u_x^\top)$ over the probability simplex $\lambda \in \Delta(X)$~\citep{John48} yields a positive definite matrix $S = \sum_x \lambda_x u_x u_x^\top$ satisfying $u_x^\top S^{-1} u_x \le d'$ for every $x \in X$ (by first-order optimality and $\sum_x \lambda_x u_x^\top S^{-1} u_x = \Tr(S^{-1} S) = d'$), while $v_y^\top S v_y = \sum_x \lambda_x A_{xy}^2 \le a^2$ for every $y \in Y$.
Setting $\tilde{u}_x := S^{-1/2} u_x$ and $\tilde{v}_y := S^{1/2} v_y$ gives $\langle \tilde{u}_x, \tilde{v}_y \rangle = A_{xy}$ with $\|\tilde{u}_x\|_2 \|\tilde{v}_y\|_2 \le a\sqrt{d'} \le a\sqrt{d}$.
If $\|A - M\|_\infty \le \delta$, then $\|A\|_\infty \le 1 + \delta$ and $\E[M A] \ge 1 - \delta$, so~\eqref{eq:spectral-transfer}, \eqref{eq:krivine-transfer}, and the John bound prove~\eqref{eq:gdelta-bounds}.
\end{proof}

\subsection{Exponential bounds in the high-mixing regime}
\label{sec:real-qcc-main}

\begin{theorem}[All-affine approximation bounds]
\label{thm:real-qcc}
Fix $\alpha > 2$, let $R = \Theta(n^\alpha)$, let $D = 2^r$ be a growing dyadic half-period with $M = 2D$ polynomially bounded, and assume $\Delta = R/(4D^2) \ge \kappa n$ for a fixed constant $\kappa > 0$ (covering in particular $R = C_0 n^4, n^{4.5}, n^5, n^6$ at $D = \Theta(n^{3/2})$ for any fixed $C_0 > 0$, as well as moving $D = \Theta(\sqrt{R/n})$ for every $\alpha > 2$).
Then with probability $1 - o(1)$ over uniform $H \in \Bit^{n \times R}$ (and conditioned on $\operatorname{rank}_{\Bit}(H) = n$), simultaneously on \emph{every} legal two-party injective affine chart $M = G_H^{\mathrm{chart}} \in \{\pm 1\}^{X \times Y}$ ($X = \Bit^{b_1}$, $Y = \Bit^{b_2}$, $b_1, b_2 \ge b = \lceil n/8 \rceil$, $b_1 + b_2 \le n$, with $|X||Y| = 2^{b_1 + b_2}$):
\begin{enumerate}
  \item[(a)] \emph{(Exponential spectral and multi-party pure-view decay.)}
  $\|M\|_{\mathrm{op}} / \sqrt{|X||Y|} \le 2^{-c_0 n}$ for a constant $c_0 = c_0(\kappa) > 0$ depending on $\kappa$ (more generally, $\|M\|_{\mathrm{op}}/\sqrt{|X||Y|} \le 2^{-\Omega(\min(n,\Delta))}$ whenever $\Delta = \omega(\log n)$), and for every fixed party cap $p \ge 2$, $B_0(G_H) \le 2^{-\Omega_{p,\kappa}(n)}$ across all legal $s$-party affine charts ($2 \le s \le p$).
  \item[(b)] \emph{(Entrywise approximation.)}
  For every fixed $\delta \in [0,1)$,
  \begin{equation}
      \ar_\delta(M) = 2^{\Theta_{\delta,\kappa}(n)}, \qquad
      g_\delta(M) = 2^{\Theta_{\delta,\kappa}(n)}, \qquad
      \gamma_2(M) = 2^{\Theta_\kappa(n)}.
    \label{eq:thm-real-qcc}
  \end{equation}
  \item[(c)] \emph{(Hybrid real-$\times$-binary Pareto obstruction.)}
  For any real matrix $A$ with $\gamma_2(A) \le \Gamma$, any binary matrix $Q$ of rank $\rho \le c_2 b^2$, and bounded unary views $|V|, |W| \le 1$, achieving $|\E[M \cdot A \cdot (-1)^Q V W]| \ge \gamma$ on any legal injective affine chart requires
  \begin{equation}
    \log \Gamma + \log(1/\gamma) \;\ge\; c_1 \min\!\left(n,\; \Delta,\; \frac{n^2}{1 + \rho}\right),
    \label{eq:hybrid-pareto}
  \end{equation}
  and whenever $\Gamma = n^{O(1)}$ and $\gamma \ge n^{-A_0}$,
  \begin{equation}
    \rho + 2 \;\ge\; c\,\frac{\gamma}{\Gamma}\sqrt{\frac{nR}{\log(2\Gamma/\gamma)}}.
    \label{eq:hybrid-superquad}
  \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
For~(a), apply Theorem~\ref{thm:grid-moments} directly with $u = 0$ (which applies to every growing dyadic $D = 2^r \to \infty$ with polynomially bounded $M = 2D$): whenever $\Delta = \omega(\log n)$, choosing the least even integer $k \ge C \max(1, b/\Delta)$ yields $T_{k,k}(M) \le 2^{-cbk}$ simultaneously on every legal two-party injective affine chart, and Lemma~\ref{lem:jensen-krivine}(a) gives $\|M\|_{\mathrm{op}}/\sqrt{|X||Y|} \le T_{k,k}(M)^{1/k^2} \le 2^{-cb/k} = 2^{-\Omega(\min(n,\Delta))}$.
When $\Delta \ge \kappa n$, we have $b/\Delta \le \lceil n/8 \rceil / (\kappa n) = O_\kappa(1)$, so $k = O_\kappa(1)$ is a fixed even constant depending on $\kappa$ and $c_0 := c/(8k) > 0$ depends only on $\kappa$, giving $\|M\|_{\mathrm{op}}/\sqrt{|X||Y|} \le 2^{-c_0 n}$.
The $s$-party pure-view bound $B_0(G_H) \le 2^{-\Omega_{p,\kappa}(n)}$ is directly Theorem~\ref{thm:multiparty-grid}.

For~(b), let $B=\|M\|_{\mathrm{op}}/\sqrt{|X||Y|}\le 2^{-c_0 n}$.
If $\|A-M\|_\infty\le\delta$, then $\E[MA]\ge 1-\delta$ and $\|A\|_F\le(1+\delta)\sqrt{|X||Y|}$.
Applying the two bounds in~\eqref{eq:spectral-transfer} with $V_1=V_2=1$ gives
\[
  g_\delta(M)\ge (1-\delta)/B,\qquad
  \ar_\delta(M)\ge \left(\frac{1-\delta}{(1+\delta)B}\right)^2.
\]
This step needs neither rounding nor the John ellipsoid argument.
For the upper bounds use $M$ itself. Its rank is at most $\min(|X|,|Y|)\le 2^{n/2}$ and factoring through the identity on the smaller side gives $g_\delta(M)\le\gamma_2(M)\le \sqrt{\min(|X|,|Y|)}\le 2^{n/4}$.

For~(c), applying Krivine's splitting inequality~\eqref{eq:krivine-transfer} at $s = 2$ converts any hybrid correlation $|\E[M A (-1)^Q V W]| \ge \gamma$ into a pure binary-phase correlation $B_\rho(M) \ge \gamma / (C_{\mathrm{K}} \Gamma)$.
Comparing against Corollary~\ref{cor:small-edge-rank} yields~\eqref{eq:hybrid-pareto}, and comparing against Theorem~\ref{thm:superquad-rigidity} at edge $\gamma/(C_{\mathrm{K}} \Gamma)$ yields~\eqref{eq:hybrid-superquad}.
\end{proof}

\subsection{Quantum communication via an external protocol theorem}
\label{sec:protocol}

\begin{corollary}[Communication consequence of the matrix bounds]
\label{cor:protocol}
Fix $0<\varepsilon<1/2$. On the charts of Theorem~\ref{thm:joint} with $\delta=2\varepsilon$, the same code satisfies
\[
  Q_\varepsilon^*(F)\ge n/65536-2,\qquad
  Q_\varepsilon^*(F)\le Q_\varepsilon(F)\le b_1\le n.
\]
Under the more general hypotheses of Theorem~\ref{thm:real-qcc}, both communication costs are $\Theta_{\varepsilon,\kappa}(n)$ simultaneously on all legal charts with probability $1-o(1)$.
\end{corollary}
\begin{proof}
The external input is the protocol factorization bound of \citet[STOC version, Lemma~10 and Theorem~11]{LinialShraibman09} (see also \citealp{LeeShraibman09CCC,LeeShraibman09Survey}).
For a $c$-qubit protocol with prior entanglement, let $P(x,y)$ be the probability that the designated output party answers $+1$.
The bound gives $\gamma_2(P)\le2^c$.
With $J$ the all-ones matrix, the expected sign $A=2P-J$ has $|A_{xy}|\le1$ and worst-case error at most $\varepsilon$ gives $\|A-F\|_\infty\le2\varepsilon$.
Since $\gamma_2(J)=1$, an optimal protocol yields
\begin{equation}
  g_{2\varepsilon}(F)\le\gamma_2(A)\le 2\gamma_2(P)+1
  \le 2^{Q_\varepsilon^*(F)+1}+1\le 2^{Q_\varepsilon^*(F)+2}.
  \label{eq:qcc-bound}
\end{equation}
Apply~\eqref{eq:joint-real} or Theorem~\ref{thm:real-qcc}(b), respectively.
For the upper bound Alice sends her $b_1$ input bits to Bob, who evaluates the table.
\end{proof}

Lean proves a cost inequality assuming the corresponding approximating matrix and factorization exist (\id{LinialShraibmanInterface}).
The protocol model and the passage from a protocol to that matrix are external. Theorem~\ref{thm:joint} uses no such assumption.

\begin{remark}[Relation to quantum amplitude estimation]
\label{rem:qae}
One might ask whether Alice and Bob can compute the sign $G_H(x, y) = (-1)^{\lfloor S(x, y)/D \rfloor}$ with bounded error by simulating quantum counting / amplitude estimation~\citep{BHMT02} over the $R$-bit virtual XOR oracle $z_\nu(x, y) = \tilde a_\nu(x) \oplus b_\nu(y)$, with the offset included in $\tilde a_\nu$.
Corollary~\ref{cor:protocol} rules out \emph{every} $o(n)$-qubit bounded-error entangled protocol for computing the sign $G_H(x, y)$ in the high-mixing regime.
Moreover, an additive-$D/2$ weight estimate does not by itself determine $\lfloor S/D \rfloor \bmod 2$ near threshold boundaries (e.g.\ $S = D - 1$ versus $S = D$); even if one only runs generic amplitude estimation to additive accuracy $\varepsilon R$ using $O(1/\varepsilon)$ oracle queries (matching the $\Omega(1/\varepsilon)$ black-box query complexity around weight $R/2$ of \citealp{NayakWu99} for arbitrary strings) and simulates each query with $O(\log R)$ qubits of communication, at $\varepsilon \approx D/R$ that simulation costs $O((R/D)\log R)$ qubits (already $O(n^{2.5}\log n)$ at $R = n^4, D = n^{3/2}$), offering no advantage over transmitting Alice's input classically.
\end{remark}

\section{Verification and Formalization Status}
\label{sec:verification}

\subsection{Proof of the joint theorem and its Lean statement}
\label{sec:lean-status}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
We give the parameter choices in \id{AsymptoticMain.lean}. The finite estimates there use $b_*=\lfloor n/8\rfloor$ and the period parameter $r+1$, so $M=2^{r+1}=2D$.
For large $n$, $n\le 9b_*$ and
\[
  (2^{200}D)^2\le n^3\le 16(2^{200}D)^2,\qquad
  \Delta=R/M^2\ge 2^{398}n .
\]
The large fixed shift in $r$ makes the order-two grid estimate available already at $\alpha=4$.

\emph{Two grid orders.}
Put $K=2^{20}(A+1)$ and choose an even $k$ with $n\le kK\ln n\le 2n$, possible for large $n$.
For each $j\in\{2,k\}$ use $a_j=\lfloor 2^{24} b_*/j\rfloor+1$ and $t_j=a_j j$.
The finite grid estimate \id{theorem7\_finite\_of\_dim\_sum} bounds the probability that any chart violates $T_{j,j}(F)\le 2^{-b_* j/1024}$ by
\[
  3(n+1)^2\,2^{n(n+1)-b_*t_j/1024}<1/8.
\]
Here $2^{24}b_*\le t_j\le(2^{24}+1)b_*$, and the two numerical cost conditions of that estimate are
\[
  \max(t_j j,\,2^{73} M^2)
  \left(\ln(2\ln M+2)+\frac{b_*}{512j}\right)
  \le C_{\rm grid} R ,
\]
where $C_{\rm grid}$ is the explicit constant \id{theorem7Const}. Indeed, the parenthesis is at most $10n$, $t_j j=O(n^2)$, $M^2\le4n^3/2^{400}$ and $10\cdot2^{75}\le 2^{400} C_{\rm grid}$, as checked in \id{grid\_cost}.

The growing order and~\eqref{eq:rank-probe} give correlation strictly below $n^{-A}$ through rank
\[
  \rho_*=\left\lfloor\frac{n^2}{2^{36}(A+1)\ln n}\right\rfloor.
\]
Indeed, $\rho_*\le nk/65536$, so $2^{(\rho_*-b_* k/1024)/k^2}\le 2^{-n/(16384 k)}<n^{-A}$.
In particular this covers rank two for large $n$.

\emph{The correlation thresholds.}
Take the mesh $x=i/n^A$ for $1\le i\le n^A$.
At each point use the finite version of the rectangle estimate from Section~\ref{sec:rigidity} at rank
$\lfloor c x\sqrt{nR/\ln(2/x)}\rfloor$, for a sufficiently small $c=c(\alpha,A)>0$.
For ranks at least two the failure probability per point is below $1/(2n^A)$ by \id{theorem5\_finite} with the choices verified in \id{binary\_prob}.
Smaller ranks are covered by the growing grid.
The mesh costs less than $1/2$ in total failure probability. The two grid failures cost less than $1/8$ each and rank deficiency at most $1/4$ by Proposition~\ref{prop:fullrank-maj3}(a). Thus one full-row-rank $H$ satisfies all the bounds.
For each $\gamma\in[n^{-A},1]$, rounding down gives $x\le\gamma\le 2x$ and $\ln(2/x)\le 2\ln(2/\gamma)$.
Decreasing $c$ by a factor of four covers the whole interval. The formal statement excludes correlations at least $\gamma$ through the resulting floored rank. This implies~\eqref{eq:joint-binary} after changing the logarithm base.

\emph{Entrywise approximation and wires.}
Order two gives $\|F\|_{\rm op}/\sqrt{|X||Y|}\le 2^{-b_*/2048}$ by~\eqref{eq:jensen-t22}.
Since $\delta<1$ is fixed, $(1-\delta)2^{b_*/2048}/(1+\delta)\ge 2^{n/65536}$ eventually. The two trace estimates in~\eqref{eq:spectral-transfer} now give~\eqref{eq:joint-real}.
Finally \id{maj3OfGH\_eval} and \id{maj3OfGH\_wireCount\_le} give the circuit of Proposition~\ref{prop:fullrank-maj3}(b) with the stated wire count.
\end{proof}

The declaration \id{joint\_above\_cutoff} fixes the exponent constant $1/65536$.
The theorem \id{asymptotic\_joint\_rigidity\_and\_real\_rank} packages the result with positive existential constants and the usual $n\times R$ indexing of $H$.
For the chosen $A$, the code in the joint theorem also has the rank $\rho_*$ guarantee. The separate \id{asymptotic\_subquadratic\_rank\_negligible} specializes to $\delta=1/2$.
For integer $c\ge0$, \id{asymptotic\_exceeds\_any\_polylog\_power} chooses $\alpha=\max(4,2c+1)$ and proves correlation below $1/2$ through rank $b_*^c+1$.

\subsection{Scope of the formalization}
The companion Lean~4.36.0 package \id{MAJ3AllAffineRigidity} builds with Lean~4.36.0 and Mathlib~4.36.0, with \id{autoImplicit = false} and \id{warningAsError = true}.
It comprises 13 Lean source modules totaling 16{,}469 lines: eleven mathematical modules (including \id{AsymptoticMain.lean}, 1{,}180 lines) containing 421 source theorem and lemma declarations, together with the root aggregator and axiom-report module, which add no declarations.
The verification record in \id{TheoremMap.md} reports a fresh kernel replay of \id{MAJ3AllAffineRigidity.AxiomCheck} and a dependency audit of all 1{,}688 compiled project declarations, including generated helpers.
The audit found only the standard axioms \id{propext}, \id{Classical.choice}, and \id{Quot.sound}. The 84 named \id{\#print axioms} checks on selected declarations give the same three axioms.
Table~\ref{tab:lean-plan} distinguishes the formal results from the additional arguments in this paper.

\begin{table}[tbp]
\centering
\caption{What Lean verifies. The final column gives the scope of prose arguments and external hypotheses.}
\label{tab:lean-plan}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}
 >{\raggedright\arraybackslash}p{0.39\textwidth}
 >{\raggedright\arraybackslash}X@{}}
\toprule
Paper result & Lean proof & Additional scope \\
\midrule
\S2, Prop.~\ref{prop:fullrank-maj3} &
Kernel count, unweighted three-layer realization, gate count, physical wire
bound, score expansion, injective charts, restriction and binary rank. &
Conditioning, the score rank and norm conclusions, overlapping charts and
Remark~\ref{rem:fullrank-counter} are in prose. \\
\S3 &
Random-sign small-ball bound for all list depths, real-part loss and
independent-column cosine tail. &
The constants are explicit. Independence is represented by product sampling. \\
Thm.~\ref{thm:superquad-rigidity} and
Lemmas~\ref{lem:balanced-sampling}, \ref{lem:fejer-majorant} &
Balanced templates, majorants, moments, finite failure bound, and joint existence
for every $\gamma\in[n^{-A},1]$ on the schedule of Theorem~\ref{thm:joint}.
For rank $b_*^c+1$ at edge $1/2$ use $\alpha=\max(4,2c+1)$. &
High-probability $1 - o(1)$ limits, schedules outside Theorem~\ref{thm:joint}, and
the full nearest-codeword corollary are in prose. \\
Thm.~\ref{thm:per-column} &
Box inequality, modular distance, sign pairs and a finite union bound
for one bank and one fixed weight vector. &
Sampling, moment and selection arguments for multiple banks and the
adaptive union over weights and charts are in prose. \\
Lemma~\ref{lem:thinning}, Thm.~\ref{thm:grid-moments},
Cor.~\ref{cor:small-edge-rank} &
Thinning for $256\le b\le b'\le 8b$, shift cancellation, simultaneous
chart bound for $G_H$ at admissible even $k$, binary rank probe, and
all-large-$n$ $< n^{-A}$ correlation through rank
$\lfloor n^2/(2^{36}(A+1)\ln n)\rfloor$ in \id{AsymptoticMain.lean}. &
Other widths, modulations, residue filters, the simultaneous union over
all $k$, optimized constants and Walsh consequences are in prose. \\
Lemma~\ref{lem:jensen-krivine},
Thm.~\ref{thm:real-qcc}, Cor.~\ref{cor:protocol} &
Grid Jensen inequality, normalized bilinear bound, trace estimates,
finite $\ar_\delta$/$g_\delta$ bounds, and Theorem~\ref{thm:joint} giving $\ar_\delta, g_\delta \ge 2^{n/65536}$
on every eligible chart without external hypotheses. &
The rounding implication assumes a power-correlation bound.
The communication implication assumes an approximating factorization.
No protocol model, John ellipsoid proof or full hybrid theorem is included. \\
Thm.~\ref{thm:chebyshev-krawtchouk} &
Krawtchouk coefficients, binomial projection inequality for real
polynomials and square-wave $L_2$ bound. &
The Chebyshev construction, sharpness discussion, Bernstein bound,
finite differences and Gaussian window are in prose. \\
Thm.~\ref{thm:odd-modulus} &
Binomial Fourier identity, coprime lower bound and a sign lookup with
an explicit probability estimate on a prescribed flat. &
The converse, asymptotic regimes and comparisons across tests are in prose. \\
Other results &
The finite sanity theorems check small examples independently of the
Python experiments. &
The multi-party, Reed--Muller, central-transition, endpoint, collision,
split-score and odd-prime rank results, and phase diagram have no end-to-end Lean proofs here. \\
\bottomrule
\end{tabularx}
\end{table}

More precisely, write $b_x, b_y$ for the chart dimensions, $m = \min(b_x, b_y)$ and $B = 2^{-b/(1024k)}$.
Under the finite numerical hypotheses of \id{theorem7\_finite} and a failure bound strictly below one, the existence theorem \id{exists\_all\_affine\_real\_rank\_gamma2\_qcc} gives a single circuit with
\[
  (1 - \delta)/B \;\le\; g_\delta \;\le\; 2^{m/2},
  \qquad
  \left(\frac{1 - \delta}{(1 + \delta)B}\right)^2 \;\le\; \ar_\delta \;\le\; 2^m
  \qquad (0 \le \delta < 1).
\]
These bounds use neither external interface.
The separate rounding statement assumes \id{GrothendieckAngleIdentity}.
The cost bound $c \ge \log_2((1 - 2\varepsilon)/(4B))$ assumes $4B \le 1 - 2\varepsilon$ and \id{LinialShraibmanInterface}, an existential matrix condition. Corollary~\ref{cor:protocol} supplies the protocol argument in prose.
This finite theorem alone does not impose full row rank. Theorem~\ref{thm:joint} includes it.

\paragraph{A separate finite witness.}
\id{joint\_nonvacuity\_n2\_1024} in \id{SanityChecks.lean} instantiates \id{theorem5\_finite}, \id{theorem7\_finite}, full row rank, and inhabited legal charts simultaneously at $n = 2^{1024}$, $R = n^4$, $D = n$, $b = n/8$, $\rho = 2^{2160} > n^2$, $\gamma = 1/2$, and $k = 2$.
This finite example uses a different half-period from Theorem~\ref{thm:joint}.

\paragraph{Code availability.}
The paper and Lean project share a public release directory.
\begin{center}
  \footnotesize\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/MAJ3_AllAffine_Rigidity}
\end{center}
The same project is included under \id{anc/} in the arXiv sources and under \id{Lean4/} in the full bundle.
The release README gives the SHA-256 procedure for all 17 files, including the toolchain, Lake configuration, manifest and theorem map. The combined digest is
\[
  \texttt{fdde5a6121d0dce05fde33f97cda4b3d09630b0333fce5c0abe6e4bdab4b3317}\, .
\]

\subsection{Finite numerical checks}
\label{sec:python-verif}

Python checks supplement the proofs. They include all 64 inputs of a full-rank code with $(n,R,D)=(6,16,4)$, the binomial identity~\eqref{eq:eq-exact} for $D\in\{8,32\}$, $R\in\{256,1024,4096\}$ and $q\in\{3,9,27\}$, and 21{,}546 tuples in the singleton counting identity of Section~\ref{sec:rigidity-moment}.
Other checks cover the Fej\'er majorant, thinning with repeated labels, the grid-to-spectral inequality, the Krawtchouk projection and the dual bins of Appendix~\ref{sec:central-transition}.

For~\eqref{eq:mixed-offset} we checked all eight triples of bits $(c_\nu,a_\nu,b_\nu)$.
For each triple we also tested all integer weights $-q\le u_\nu\le q$ for odd $1\le q\le99$ and dyadic $2\le q\le256$.
The three phase numerators recombine modulo $q$ in the odd case and modulo $2q$ in the dyadic case, giving 48{,}624 exact modular checks.
These finite tests do not establish the asymptotic probability estimates.

\section{Open Problems}
\label{sec:open}

\begin{enumerate}
  \item \textbf{Binary rank beyond $\sqrt{nR}$.}
  At $R=n^5$ or $n^6$ and $D=\Theta(n^{3/2})$, can one rule out constant correlation on every chart for binary rank growing faster than any polynomial in $n$?
  Remark~\ref{rem:sampling-scale} explains the limitation of testing near-uniformity on a sampled rectangle.
  \item \textbf{Explicit codes.}
  Can a deterministic polynomial-time algorithm select $H$ with the guarantees of Theorem~\ref{thm:joint}?
  An intermediate goal is to reduce the random seed from $nR$ bits to $O(n^2)$ bits while retaining the same guarantees.
  \item \textbf{Odd-field bilinear predictors.}
  Theorem~\ref{thm:per-column} treats weighted residues of code bits, and Theorem~\ref{thm:odd-digits} bounds the ranks of particular score digits.
  At $R=n^5,n^6$ and $D=\Theta(n^{3/2})$, can low-rank bilinear forms over an odd prime field predict $G_H$ using arbitrary private features of $x$ and $y$?
  \item \textbf{Multi-party binary rigidity.}
  Can the superquadratic constant-correlation bound for $\alpha>3$ in Theorem~\ref{thm:superquad-rigidity} be extended to three or more parties with the views of Theorem~\ref{thm:multiparty-grid}?
\end{enumerate}

\section*{Disclosure of AI assistance}
This work relied extensively on AI assistance under human direction.
AI tools---including large language models from OpenAI and Google---assisted with mathematical exploration, proof discovery, parameter verification, independent adversarial auditing, standalone Python verification scripts, Lean~4 formalization, and manuscript drafting and revision.
Section~\ref{sec:verification} describes the finite checks and the scope of the Lean~4 formalization.
The authors take responsibility for the content.

\clearpage
\appendix
\section{Adaptive Per-Column Weighted Residue Obstruction}
\label{sec:per-column}

\paragraph{Verification scope.}
Lean verifies the box inequality, modular distances, independent sign pairs and a finite exposure bound for a fixed weight vector in one bank.
The mixed-product reduction, simultaneous sampling and the argument across banks and adaptive choices are proved here in prose.

The weights $t_\nu\in\Z_q$ below may be chosen separately for each column after observing $H$. The conclusion rules out inverse-polynomial correlation.

\begin{theorem}[Adaptive per-column weighted residue obstruction]
\label{thm:per-column}
Fix $\alpha > 2$, let $R = \Theta(n^\alpha)$, and let $M = 2D$ be a polynomially bounded growing power of two.
Let $q \le n^{O(1)}$ be either an odd integer (setting $q' := q$) or a power of two dividing $D$ (setting $q' := 1$), and put $\Delta_q := R / (M q')^2$.
If $\Delta_q = \omega(\log n)$, then for every fixed $A_0 > 0$, with probability $1 - o(1)$ over $H$, simultaneously on \emph{all} legal two-party injective affine charts $w = w_0 + Ax + By$,
\begin{equation}
  \sup_{t \in \Z_q^R,\; |V|, |W| \le 1}
  \left|\E_{x,y}\!\left[G_H(w)\, e\!\left(\frac{\sum_{\nu=1}^R t_\nu z_\nu(w)}{q}\right) V(x) W(y)\right]\right|
  \;<\; n^{-A_0},
  \label{eq:thm-per-col}
\end{equation}
where $V, W$ may be complex-valued with $|V|, |W| \le 1$.
Equivalently, the supremum is $n^{-\omega(1)}$ with high probability, simultaneously across any polynomial list of moduli sharing a common lower bound $\Delta_q / \log n \to \infty$.
\end{theorem}

Note that any bounded lookup function $\Phi(\sum_\nu t_\nu z_\nu \bmod q)$ has Fourier $\ell_1$-mass at most $\sqrt{q} = n^{O(1)}$, so~\eqref{eq:thm-per-col} immediately rules out every bounded real or complex residue lookup (and any polynomial-mass superposition across linear residues of the same modulus).

\paragraph{Mixed products with affine offsets.}
For column $\nu$, write $c_\nu=h_\nu^\top w_0$, $a_\nu=h_\nu^\top Ax$ and $b_\nu=h_\nu^\top By$ as bits, and set $\tilde a_\nu=a_\nu\oplus c_\nu$ and $\sigma_\nu=(-1)^{c_\nu}$.
When $c_\nu=1$ we have $a_\nu b_\nu=b_\nu-\tilde a_\nu b_\nu$. Thus a weight $u_\nu$ contributes the unary term $u_\nu b_\nu$ and the mixed coefficient changes to $-u_\nu$.
For either offset, $z_\nu=\tilde a_\nu\oplus b_\nu$ gives the integer identities
\begin{equation}
 \begin{aligned}
   a_\nu b_\nu &= c_\nu b_\nu+\sigma_\nu\tilde a_\nu b_\nu,\\
   2a_\nu b_\nu
      &=2c_\nu b_\nu+\sigma_\nu(\tilde a_\nu+b_\nu-z_\nu)
       =\sigma_\nu\tilde a_\nu+b_\nu-\sigma_\nu z_\nu .
 \end{aligned}
 \label{eq:mixed-offset}
\end{equation}
Here $2c_\nu+\sigma_\nu=1$. For integer representatives $u_\nu$ of the weights modulo $q$, this yields
\[
 e\!\left(\frac{\sum_\nu u_\nu a_\nu b_\nu}{q}\right)
 = e\!\left(\frac{\sum_\nu u_\nu\sigma_\nu\tilde a_\nu}{2q}\right)
   e\!\left(\frac{\sum_\nu u_\nu b_\nu}{2q}\right)
   e\!\left(-\frac{\sum_\nu u_\nu\sigma_\nu z_\nu}{2q}\right).
\]
The first two factors can be included in $V(x)$ and $W(y)$, respectively.
For dyadic $q$ with $2q\mid D$, apply Theorem~\ref{thm:per-column} at modulus $2q$ with $t_\nu=-\sigma_\nu u_\nu$.
For odd $q>1$, first reduce~\eqref{eq:mixed-offset} modulo $q$ and multiply by $2^{-1}\bmod q$.
All three factors then have denominator $q$ and their numerators are multiplied by $2^{-1}$, so $t_\nu=-2^{-1}\sigma_\nu u_\nu\bmod q$. The case $q=1$ is trivial.
Both reductions preserve $\Delta_q$ and the magnitude bounds on the views. They allow the weights to depend on $H$ because the theorem is simultaneous in $t$.

\begin{proof}[Proof of Theorem~\ref{thm:per-column}]
If either side has more than $b$ coordinates, fix excess coordinates so that the absolute correlation does not decrease, as in Section~\ref{sec:defs}.
There are $q^R$ possible weight vectors. For growing $q$ a failure bound of the form $\exp(-cR)$ alone need not cover this cost.
We first remove $V,W$ by a box average. We then sample $g=\lceil C'\log n\rceil$ independent sets of residual lists, called banks, to make the probability that every bank fails at most $\exp(-\Omega(Rg))$.

Fix $\gamma := n^{-A_0}$, set $\eta := \gamma^4$, and write $F(x, y) := G_H(w) e(\sum_{\nu=1}^R t_\nu z_\nu(w)/q)$.
By two applications of Cauchy--Schwarz, $|\E[F(x, y) V(x) W(y)]| \ge \gamma$ implies
\begin{equation}
  \E_{x_0, x_1, y_0, y_1}\!\big[F(x_0, y_0)\,\overline{F(x_0, y_1)}\,\overline{F(x_1, y_0)}\,F(x_1, y_1)\big] \;\ge\; \eta.
  \label{eq:box-eta}
\end{equation}
Set $N := \lfloor b/4 \rfloor$, $L := 2\lfloor c R / (2 \log n) \rfloor$, $m := \lceil C L / \eta^2 \rceil$, and $g := \lceil C' \log n \rceil$, where constants are fixed in the acyclic order $(\alpha, A_0) \to d \to (c_d, c'_d) \to C \to c \to C'$.
Specifically, pick fixed $d$ large enough in terms of $(\alpha, A_0)$ so that $g d \lceil m^{1/d} \rceil = o(n)$ independently of $C, c, C'$.

\emph{Step 1: Multi-bank template sampling.}
We draw $N$ common group directions $u_1, \dots, u_N \in \Bit^b$, and for each bank $\ell \in \{1, \dots, g\}$ we draw fresh offsets $x^{0,(\ell)}_*, x^{1,(\ell)}_*, y^{0,(\ell)}_*, y^{1,(\ell)}_* \in \Bit^b$ and four fresh $d$-list families $v^{0,(\ell)}_{j, h}, v^{1,(\ell)}_{j, h}, w^{0,(\ell)}_{j, h}, w^{1,(\ell)}_{j, h} \in \Bit^b$ ($1 \le j \le d$, $1 \le h \le \lceil m^{1/d} \rceil$).
Use the first $m$ tuples $I\in[\lceil m^{1/d}\rceil]^d$ in lexicographic order. Suppressing the bank index $\ell$, sample for each $a\in[N]$ and each such $I$ the four box labels
\begin{equation}
  x_0 = x^0_* + u_a + \sum_{j=1}^d v^0_{j, I_j}, \qquad
  x_1 = x^1_* + \sum_{j=1}^d v^1_{j, I_j}, \qquad
  y_i = y^i_* + \sum_{j=1}^d w^i_{j, I_j} \quad (i = 0, 1).
  \label{eq:bank-template}
\end{equation}
Call a multi-bank template \emph{admissible} if, after writing $w_0 = A \tilde{x}_0 + B \tilde{y}_0 + w_0^\perp$ (with $w_0^\perp$ in a fixed complement of $\im(A) + \im(B)$) and absorbing $\tilde{x}_0, \tilde{y}_0$ into the offsets, all $N + 2g(1 + d\lceil m^{1/d}\rceil)$ vectors $\{u_a\} \cup \{x^{i,(\ell)}_*, v^{i,(\ell)}_{j,h}\}$ are linearly independent in $\Bit^b$, all $2g(1 + d\lceil m^{1/d}\rceil)$ vectors $\{y^{i,(\ell)}_*, w^{i,(\ell)}_{j,h}\}$ are linearly independent in $\Bit^b$, and all bank counts fit inside $b/2$ per side.
Under uniform random draws, admissibility fails with probability $2^{-\Omega(n)}$.
Moreover, within every fixed bank $\ell$ and group $a$, any two distinct tuples $I \ne I'$ differ in some coordinate $j$, supplying fresh independent variables to all four labels simultaneously; hence the $m$ sampled $4$-tuples of box addresses are pairwise independent with uniform marginal on $(\Bit^b)^4$, so the $m$ sampled box values are pairwise independent with their induced law.
Under~\eqref{eq:box-eta}, Chebyshev and a union bound over all $gN$ bank-group pairs bound the probability that any group mean has real part below $\eta/2$ by at most $4gN / (m \eta^2) = o(1)$.
Therefore, whenever~\eqref{eq:box-eta} holds, there exists an admissible multi-bank template for which \emph{every} bank $\ell \in [g]$ and \emph{every} group $a \in [N]$ has box mean of magnitude at least $\eta/2$.

\emph{Step 2: Exposure and two-alphabet sign pairs in a fixed bank.}
Fix an admissible multi-bank template and a vector $t \in \Z_q^R$.
Expose $h_\nu^\top w_0^\perp$, all offset evaluations $h_\nu^\top A x^{i,(\ell)}_*$, $h_\nu^\top B y^{i,(\ell)}_*$, and all residual evaluations $h_\nu^\top A v^{i,(\ell)}_{j,h}$, $h_\nu^\top B w^{i,(\ell)}_{j,h}$, leaving the $NR$ bits $h_\nu^\top A u_a$ unexposed.
Note that conditional on the offset and $w_0^\perp$ evaluations, the residual evaluations of the $g$ banks are \emph{mutually independent}.

In a fixed bank $\ell$ write $\eta_{a,\nu}=(-1)^{h_\nu^\top A u_a}$ for the unexposed signs and $B_{a,I}$ for the box product in~\eqref{eq:box-eta} at tuple $I$.
Expand the conditional moment $\E_{\eta_a}|\sum_I B_{a,I}|^L$ using $L/2$ factors and $L/2$ conjugates.
The $x_1$-corners do not involve $u_a$, so they contribute exposed unit-modulus constants.
In the $x_0$-corners $(x_0, y_0)$ and $(x_0, y_1)$, expanding the product of $L$ box values (half conjugated) collects repeated tuples $I$: since $\psi^2 \equiv 1$, an index $I$ of \emph{even} total multiplicity leaves no $\psi$ factor at either $x_0$-corner, whereas an index $I$ of \emph{odd} multiplicity leaves one $\psi$ at $(x_0, y_0)$ and one $\psi$ at $(x_0, y_1)$.
Expand only the remaining $\psi$ factors in their discrete Fourier series on $\Z_M$ (supported on odd frequencies $j \in \Z_M$, with $\sum_{j\text{ odd}} |c_j| = O(\log M)$).
At each $x_0$-corner $(I, i)$ ($i \in \{0, 1\}$), column $\nu$ receives total phase coefficient
\[
  \theta_{I, i, \nu} \;=\; \frac{j_{I, i}}{M} + \frac{b_{I, i}\, t_\nu}{q},
\]
where $j_{I,i}$ is odd if $I$ has odd multiplicity and zero otherwise.
If $I$ occurs $m_I^+$ times in the unconjugated half and $m_I^-$ times in the conjugated half, then $b_{I,i}=(-1)^i(m_I^+-m_I^-)$ by~\eqref{eq:box-eta}, so $|b_{I,i}|\le L$.
For odd $j_{I,i}$ and $M>2^d$, equation~\eqref{eq:odd-shift-dist} gives $\normcirc{2^d\theta_{I,i,\nu}}\ge 1/(Mq')$.

Now inspect the exposed sign products at the two $x_0$-corners: for each coordinate $j \in [d]$ and position $h \in [\lceil m^{1/d} \rceil]$, define
\[
  \alpha^{(0)}_{j, h, \nu} := (-1)^{h_\nu^\top A v^0_{j, h}}\, (-1)^{h_\nu^\top B w^0_{j, h}},
  \qquad
  \alpha^{(1)}_{j, h, \nu} := (-1)^{h_\nu^\top A v^0_{j, h}}\, (-1)^{h_\nu^\top B w^1_{j, h}}.
\]
Conditional on $(-1)^{h_\nu^\top A v^0_{j, h}}$, the two bits from $w^0_{j,h}$ and $w^1_{j,h}$ are independent uniform, so $(\alpha^{(0)}_{j, h, \nu}, \alpha^{(1)}_{j, h, \nu})$ are \emph{independent uniform signs as a pair}, and mutually independent across $(j, h, \nu)$.
Indexing $d$ lists of length $2\lceil m^{1/d} \rceil$ by $(h, i) \in [\lceil m^{1/d}\rceil] \times \{0, 1\}$, all $2m$ corners $(I, i)$ correspond to \emph{distinct} $d$-tuples $((I_1, i), \dots, (I_d, i))$ (distinct $I$'s differ in some coordinate, while $(I, 0)$ and $(I, 1)$ differ in every coordinate), and offset evaluations supply deterministic signs outside the product.
In detail, put
\[
 \tau_{i,\nu}=(-1)^{h_\nu^\top(w_0^\perp+A x^0_*+B y^i_*)},
 \qquad P_{I,i,\nu}=\tau_{i,\nu}\prod_{j=1}^d\alpha^{(i)}_{j,I_j,\nu}.
\]
At corner $(I,i)$ the code bit is $(1-\eta_{a,\nu}P_{I,i,\nu})/2$.
The constant half contributes only a phase of modulus one. Averaging the other half over the fresh signs gives the exact modulus
\[
  \prod_{\nu=1}^R \left|\cos\!\left(\pi\sum_{I,i}\theta_{I,i,\nu}P_{I,i,\nu}\right)\right|.
\]
The offset signs $\tau_{i,\nu}$ leave each distance to the nearest integer unchanged.
If a tuple in the $L$-th moment has $s$ odd-multiplicity indices $I$, then at least $2s$ corners carry odd $j_{I, i}$, so by~\eqref{eq:odd-shift-dist}, $B_d(\theta^\nu) \ge \min(1, s/(Mq')^2)$ for every $\nu \in [R]$.
By Corollary~\ref{cor:cond-cosine}, each such coefficient array has conditional joint character modulus exceeding $\exp(-c'_d \min(R, \Delta_q s))$ with probability at most $\exp(-c'_d R)$ over bank $\ell$'s residual bits.

The total number of distinct frequency arrays occurring across all $m^L$ tuples in bank $\ell$ is at most $(2 m M^2)^{O(L)} = \exp(O(L \log n))$.
Choosing $c = c(d, \alpha, A_0) > 0$ small enough ensures $O(L \log n) \le \frac{1}{2} c'_d R$, so bank $\ell$ is \emph{good} (satisfies the cosine bound for all occurring arrays) except with probability at most $\exp(-\frac{1}{2} c'_d R)$.
Decrease $c$ further so $c'_d R\ge 3L\ln m$. Since $\Delta_q=\omega(\log n)$ and $m$ is polynomial, also $c'_d\Delta_q\ge 3\ln m$ eventually.
For $1\le s\le L$, the cosine bound is thus at most $m^{-3s}$.
The $2s$ square waves have total Fourier mass at most $(C_0\log M)^{2s}\le m^s$ for large $n$, leaving $m^{-2s}$. For $s=0$ use the bound $1$.
Since the singleton count $v$ satisfies $v\le s$, the generating-function estimate in Section~\ref{sec:rigidity-moment} now gives
\[
 \E_{\eta_a}\Big|\sum_I B_{a,I}\Big|^L\le (e^3\sqrt{mL})^L,\qquad
 \Pr_{\eta_a}\!\left[\left|\frac1m\sum_I B_{a,I}\right|\ge\frac{\eta}{2}\right]
 \le \left(\frac{2e^3\sqrt{L/m}}{\eta}\right)^L.
\]
Taking $C\ge4e^8$ makes the last base at most $e^{-1}$ because $m\ge C L/\eta^2$. Independence across the $N$ groups gives a bound of $\exp(-NL)$ on a good bank.

\emph{Step 3: Multi-bank union bound.}
Condition on the offsets and $w_0^\perp$.
Because the $g$ banks use disjoint independent residual evaluations, the probability that \emph{every} bank $\ell \in [g]$ is bad is at most $\exp(-\frac{1}{2} c'_d R g)$.
Otherwise, select the \emph{first} good bank $\ell^*$ before revealing the unexposed bits $h_\nu^\top A u_a$; conditional on this choice, the probability that all $N$ groups in bank $\ell^*$ have box mean of magnitude $\ge \eta/2$ is at most $\exp(-N L)$.
All multi-bank templates across all charts still use only $O(n^2)$ description bits (since $g d \lceil m^{1/d} \rceil = o(n)$).
Therefore the union bound over all charts, admissible templates, and $t \in \Z_q^R$ is at most
\begin{equation}
  2^{O(n^2)}\, q^R \left(\exp\!\Big(-\frac{1}{2} c'_d R g\Big) + \exp(-N L)\right) \;=\; o(1),
  \label{eq:bank-union}
\end{equation}
choosing $C'$ large enough that $\frac{1}{2} c'_d g \ge 2 \ln q+\ln n$ and noting $NL \asymp nR/\log n \gg R\log q + n^2$.
This proves~\eqref{eq:thm-per-col}.
\end{proof}

\section{Central transitions and entrywise approximation}
\label{sec:central-transition}

\paragraph{Verification scope.}
The signed-interval argument in this appendix is a prose extension beyond the certified dyadic schedule. The communication conclusion again uses~\eqref{eq:qcc-bound}.

When $D = \Theta(\sqrt{R})$ (so $\Delta = \Theta(1)$), $G_H$ can actually have inverse-polynomial correlation with a constant or a single column parity (Appendix~\ref{sec:odd-phase}), so $B_0(G_H)$ is \emph{not} exponentially small.
Nevertheless, the exponential \emph{entrywise} approximate real-rank, approximate $\gamma_2$-norm, and entangled QCC lower bounds survive across the \emph{entire} central-transition range $D \le C\sqrt{R}$.

\begin{theorem}[Exponential entrywise real rank and entangled QCC across all central transitions]
\label{thm:central-transition}
Fix $\alpha > 3$ (covering in particular $4 \le \alpha \le 6$), let $R = \Theta(n^\alpha)$, and let $D = 2^r \to \infty$ be any growing dyadic half-period such that some integer multiple $z_0$ of $D$ satisfies $|z_0 - R/2| \le C\sqrt{R}$ for a fixed constant $C > 0$ (in particular, this holds automatically for \emph{every} growing $D \le C'\sqrt{R}$).
Then with probability $1 - o(1)$ over $H$, simultaneously on \emph{every} legal two-party injective affine chart $M = G_H^{\mathrm{chart}} \in \{\pm 1\}^{X \times Y}$ ($|X| = 2^{b_1}, |Y| = 2^{b_2}$), for every fixed $\delta \in [0, 1)$ and $\varepsilon \in (0, 1/2)$,
\begin{gather*}
  \ar_\delta(M) = 2^{\Theta_{\delta, C}(n)}, \qquad
  g_\delta(M) = 2^{\Theta_{\delta, C}(n)}, \qquad
  \gamma_2(M) = 2^{\Theta_C(n)}, \\
  Q_\varepsilon^*(M) = \Theta_{\varepsilon, C}(n), \qquad
  Q_\varepsilon(M) = \Theta_{\varepsilon, C}(n),
\end{gather*}
with $Q_\varepsilon^*(M) \le Q_\varepsilon(M) \le b_1 \le n$.
Moreover, no single product $A \cdot (-1)^Q V W$ with $\gamma_2(A) \le 2^{o(n)}$, $\rk(Q) = O(n)$, and $|V|, |W| \le 1$ can approximate $G_H$ pointwise within fixed $\delta < 1$ on any legal injective affine chart.
\end{theorem}
\begin{proof}
Let $L = 2^{O(1)}$ be the constant dyadic integer of Theorem~\ref{thm:multiparty-grid} (at $p = 2$), let $P_0$ be the least power of two at least $4(R + 1)$, set $N_0 := P_0 / L$, and fix a decay exponent $K := \lceil \alpha / 2 \rceil + 3 > \alpha / 2 + 2$ (so $n^{-K} = o(R^{-1/2})$).

\emph{Step 1: Uniform local weight distribution on all affine flats.}
We first show that with probability $1 - o(1)$ over $H$, uniformly across all affine flats $w_0 + V$ of dimension $\ge b = \lceil n/8 \rceil$ and all cyclic length-$L$ intervals $I \subset \Z_{P_0}$,
\begin{equation}
  \Pr_{w \in w_0 + V}[S(w) \in I] \;=\; \Pr[\mathrm{Bin}(R, 1/2) \in I] + o(R^{-1/2}).
  \label{eq:local-weight}
\end{equation}
Expand $\ind[S \in I]$ by discrete Fourier inversion on $\Z_{P_0}$ over frequencies $\theta_h = h/P_0$ ($h \in \Z_{P_0}$), writing $\widehat{\ind}_I(\theta_h) = \sum_{u \in I} e(-u \theta_h)$ (unnormalized) and comparing $\E_{w \in w_0 + V}[e(\theta_h S(w))]$ against the binomial characteristic function $\phi_{\mathrm{Bin}}(\theta_h) = ((1 + e(\theta_h))/2)^R$.
Choosing a sufficiently large constant $A = A(\alpha, K, L) > 0$ (with $A\sqrt{\log n / R} < 1/2$ for large $n$), partition $\Z_{P_0}$ into three disjoint regions:
\begin{enumerate}
  \item \emph{Non-band frequencies} ($\normcirc{L\theta_h} \ge A\sqrt{\log n / R}$): apply the overlapping two-party version of Theorem~\ref{thm:multiparty-grid} ($p = s = 2$, $\rho = 0$, $V_1 = V_2 \equiv 1$) with both linear maps having image equal to the direction space $V$ (since $\dim V \ge b = \lceil n/8 \rceil$, the uniform distribution of $x + y$ over $(x, y) \in V \times V$ coincides with the uniform distribution on $V$) to the real filters $\cos(2\pi \theta_h S)$ and $\sin(2\pi \theta_h S)$, for which $T_{\mathrm{mix}} = R \lambda^2 \ge A^2 \log n$.
  Choosing $A$ sufficiently large in terms of $K$ bounds the flat characteristic function by $O(n^{-K})$ uniformly over all flats; likewise $\normcirc{\theta_h} \ge \normcirc{L\theta_h}/L \ge (A/L)\sqrt{\log n / R}$ gives $|\phi_{\mathrm{Bin}}(\theta_h)| = |\cos(\pi \theta_h)|^R \le \exp(-2 A^2 (\log n)/L^2) = O(n^{-K})$.
  Since $|\widehat{\ind}_I| \le L$, this region contributes $O(L n^{-K}) = o(R^{-1/2})$.
  \item \emph{Nonzero $1/L$-bands} ($\normcirc{L\theta_h} < A\sqrt{\log n / R}$ with $\theta_h \bmod 1$ within $\frac{A}{L}\sqrt{\log n / R}$ of $r/L$ for some $r \in \{1, \dots, L - 1\}$): at the band center $\theta = r/L$, the geometric sum $\sum_{u=0}^{L-1} e(-u r/L) = 0$, so by Lipschitzness $|\widehat{\ind}_I(\theta_h)| = O_L(\sqrt{\log n / R})$ throughout each band.
  There are $O(P_0 \sqrt{\log n / R})$ frequencies in these bands, so even with trivial characteristic-function bound~$2$, dividing by $P_0$ yields total contribution $O_L(\log n / R) = o(R^{-1/2})$.
  \item \emph{Zero band} (the remaining neighborhood of zero, $|\theta_h| < \frac{A}{L}\sqrt{\log n / R}$ taking representative in $(-1/2, 1/2]$): let $m_0$ be the least even integer $\ge C_2 \log n$ (with $C_2 = C_2(A, K)$ chosen sufficiently large after $A$ and $K$).
  On any direction space $V \subseteq \Bit^n$ of dimension $\ge b$, consider the span in $\Bit^R$ of all binary linear relations of Hamming weight $\le m_0$ among the restricted column masks $\{h_\nu|_V\}_{\nu=1}^R$.
  Any $l$ specified linearly independent relations occur with probability at most $2^{-bl}$, and there are at most $(\sum_{i \le m_0}\binom{R}{i})^l = 2^{O(l \log^2 n)}$ ordered $l$-tuples of short relations.
  Taking $l = C_3 n$ with $C_3$ large enough beats the $2^{O(n^2)}$ choices of $V$ (since $b l = \Theta(n^2) \gg O(l \log^2 n)$).
  Thus w.h.p.\ on every $V$, the short-relation span has dimension $< l$; choosing a basis of short relations and deleting the union of their supports removes at most $r \le l m_0 = O(n \log n)$ columns.
  Every nonempty subset of at most $m_0$ remaining columns has nonzero mask sum on $V$, so the remaining $R - r$ code bits are $m_0$-wise independent uniform fair bits on $w_0 + V$ (including the offset $w_0$).
  Replacing the $r$ deleted bits by fresh independent fair bits shifts $S(w)$ by at most $r$, changing $e(\theta_h S(w))$ by at most $2\pi |\theta_h| r = O(|\theta_h| n \log n)$.
  On the repaired sum $S'$, its first $m_0$ moments match $\mathrm{Bin}(R, 1/2)$ identically; expanding $e(\theta_h(S' - R/2))$ by Taylor's theorem through degree $m_0 - 1$ bounds the remainder in expectation by
  \[
    \frac{(2\pi |\theta_h|)^{m_0}}{m_0!}\,\E\!\big[|S' - R/2|^{m_0}\big]
    \;\le\; \frac{(2\pi |\theta_h|)^{m_0}}{m_0!}(C_4 \sqrt{R m_0})^{m_0}
    \;\le\; \big(C_5 |\theta_h| \sqrt{R/m_0}\big)^{m_0}
    \;\le\; n^{-K}
  \]
  for $C_2$ large enough after $A$ and $K$.
  Summing the zero-band error $O(|\theta_h| n \log n + n^{-K}) = O(n \log^{3/2} n / \sqrt{R} + n^{-K})$ over the $O(P_0 \sqrt{\log n / R})$ zero-band frequencies with weight $L/P_0$ contributes $O_L(n \log^2 n / R + n^{-K}\sqrt{\log n / R}) = o(R^{-1/2})$ since $\alpha > 3$ and $K > \alpha/2 + 2$.
\end{enumerate}
Summing the three regions establishes~\eqref{eq:local-weight}.

\emph{Step 2: Signed-interval dual witness $F$.}
Since $D \to \infty$ is larger than $L$ eventually, the two length-$L$ bins $[z_0, z_0 + L)$ and $[z_0 - L, z_0)$ lie on opposite sides of the jump at $z_0$ and therefore carry opposite signs of $\psi$.
Because $|z_0 - R/2| \le C\sqrt{R}$, Stirling's formula and~\eqref{eq:local-weight} show that each bin has probability $\Theta_C(R^{-1/2})$ on every legal chart, while every length-$L$ bin has probability $O(R^{-1/2})$.
Work cyclically modulo $P_0$ with origin $z_0$ and $N_0 = P_0 / L$ bins of length~$L$.
On $\Z_{N_0}$, define the oriented two-bin signed function $b_j := \psi(z_0)(\ind[j = 0] - \ind[j = -1])$, whose unnormalized DFT on $\Z_{N_0}$ is $\widehat{b}(i) = \psi(z_0)(1 - e(i/N_0))$.
Let $b_{\mathrm{lo}}$ be the low-frequency part of $b$ supported on centered indices $|i| \le W_0 := \lceil N_0 \sqrt{n/R} \rceil$.
By Cauchy--Schwarz and Parseval on $\Z_{N_0}$,
\begin{align*}
  \sum_{j \in \Z_{N_0}} |b_{\mathrm{lo}}(j)|
  &\;\le\; \sqrt{N_0} \left(\sum_{j \in \Z_{N_0}} |b_{\mathrm{lo}}(j)|^2\right)^{1/2}
  \;=\; \left(\sum_{|i| \le W_0} |1 - e(i/N_0)|^2\right)^{1/2} \\
  &\;=\; O\!\left(\frac{W_0^{3/2}}{N_0}\right)
  \;=\; O_L\!\left(n^{3/4} R^{-1/4}\right) \;=\; o(1),
\end{align*}
using $N_0 = \Theta_L(R)$ and $\alpha > 3$.
Lift $b - b_{\mathrm{lo}}$ to $\Z_{P_0}$ by repeating each entry across its length-$L$ bin, obtaining a real weight filter $F(S)$ with $\|F\|_\infty \le 1 + o(1)$ and polynomial $\ell_1$ Fourier mass.
At frequency $h/P_0$, the transform of $F$ factors as a translation phase times the bin sum times $\widehat{b - b_{\mathrm{lo}}}(h \bmod N_0)$, so every supported frequency of $F$ satisfies $\normcirc{L h / P_0} = \normcirc{h / N_0} \ge \sqrt{n/R}$, giving $T_{\mathrm{mix}} = R(\sqrt{n/R})^2 = n$.
Applying Theorem~\ref{thm:multiparty-grid} (after dividing $F$ by $2$) yields $B_\rho(F) \le 2^{-\Omega(n)}$ through $\rho = O(n)$ simultaneously on all legal affine charts.

Finally, let $a := \Pr[S \in [z_0 - L, z_0 + L)] = \Theta_C(R^{-1/2})$ on a given chart.
Because every length-$L$ bin has probability $O(R^{-1/2})$ and $\sum_j |b_{\mathrm{lo}}(j)| = o(1)$, we have $\E[|b_{\mathrm{lo}}(\mathrm{bin}(S))|] = o(R^{-1/2}) = o(a)$.
Since $G_H \cdot b(\mathrm{bin}(S)) = \ind[S \in [z_0 - L, z_0 + L)]$, it follows that
\[
  \E[G_H F] \;=\; a + o(a), \qquad \E[|F|] \;=\; a + o(a).
\]
Hence for \emph{any} entrywise $\delta$-approximant $H_{\mathrm{hyb}} := A \cdot (-1)^Q V W$ to $G_H$ with $\rk(Q) \le \rho = O(n)$ and $|V|, |W| \le 1$ (taking $Q \equiv 0$, $V = W \equiv 1$, $\rho = 0$ for a pure approximant $A$), we have $|\E[G_H F] - \E[H_{\mathrm{hyb}} F]| \le \delta\,\E[|F|] = (\delta + o(1))a$, so~\eqref{eq:krivine-transfer} yields
\[
  (1 - \delta - o(1)) a
  \;\le\; \big|\E\big[A\, (-1)^Q V W\, F\big]\big|
  \;\le\; C_{\mathrm{K}}\, \gamma_2(A)\, B_\rho(F)
  \;\le\; C_{\mathrm{K}}\, \gamma_2(A)\, 2^{-\Omega(n)}.
\]
Because $a = \Theta_C(R^{-1/2}) = n^{-O(1)}$, this forces $\gamma_2(A) \ge 2^{\Omega(n)}$ simultaneously across all legal injective affine charts, completing the proof via~\eqref{eq:gdelta-bounds}, \eqref{eq:qcc-bound}, and the matching classical upper bounds.
\end{proof}

\section{Chebyshev approximation and Krawtchouk bounds}
\label{sec:krawtchouk}

\paragraph{Verification scope.}
Lean proves the binomial projection inequality for real polynomials and a square-wave $L_2$ bound. The Chebyshev construction, Bernstein estimate and window analysis are prose arguments.

Because $S(x, y) - R/2$ has exact real rank at most $R$ (Proposition~\ref{prop:fullrank-maj3}(c)), it is natural to ask whether approximating the fundamental harmonic $\sin(\pi(S + 1/2)/D)$ by a low-degree polynomial $P(S)$ on the typical binomial window $|S - R/2| \le B_{\mathrm{typ}} = O(\sqrt{R \log n})$ could yield a subexponential-rank real approximant well past $R = n^4$.
Theorem~\ref{thm:chebyshev-krawtchouk} proves sharply why the global Chebyshev boundary sits at $\Delta = \Theta(n / \log^2 n)$ ($R = \Theta(D^2 n / \log^2 n)$) and why typical-window polynomials fail \emph{even in $L_2$}.

\begin{theorem}[Global Chebyshev collapse vs.\ Krawtchouk--Binomial $L_2$ and Bernstein $L_\infty$ obstructions]
\label{thm:chebyshev-krawtchouk}
Let $R = \Theta(n^\alpha)$ ($\alpha > 2$) and $D = 2^r$ with $\Delta = R/(4D^2) = \omega(\log n)$.
\begin{enumerate}
  \item[(a)] \emph{(Positive global Chebyshev approximation.)}
  With probability $1 - 2^{1-n}$ over $H$, every nonzero $w \in \Bit^n \setminus \{0\}$ obeys $|S(w) - R/2| \le B_{\max} := \sqrt{R n \ln 2}$.
  On the affine subcube $w_1 = 1$, truncating the Jacobi--Anger Chebyshev expansion of $\sin(\pi(S + 1/2)/D)$ on $[-B_{\max}, B_{\max}]$ at degree $d_{\mathrm{ch}} = \lceil e \pi B_{\max}/(2D) \rceil + 6 = \Theta(\sqrt{\Delta n})$ produces a globally $[-1, 1]$-bounded matrix $A(x, y)$ with constant correlation $|\E[G_H \cdot A]| \ge 0.55$ (w.h.p.) and exact real rank
  \[
    \rankR(A) \;\le\; \binom{R + d_{\mathrm{ch}}}{d_{\mathrm{ch}}} \;=\; 2^{O(\sqrt{\Delta n}\,\log n)}.
  \]
  In particular, this upper bound is subexponential ($2^{o(n)}$) whenever $\Delta = o(n / \log^2 n)$, i.e., $R = o(D^2 n / \log^2 n)$ (covering all $R = n^{4 - \varepsilon}$ with $\varepsilon \in (0, 1)$ at $D = \Theta(n^{3/2})$, where $\Delta = \omega(\log n)$ still holds); note that this produces a bounded correlated matrix on $w_1 = 1$, not an entrywise approximant or small-$\gamma_2$ factorization.
  \item[(b)] \emph{(Exact Krawtchouk--Binomial $L_2$ obstruction.)}
  For $S \sim \mathrm{Bin}(R, 1/2)$, \emph{every} complex polynomial $P(S)$ of degree at most $d \ge 0$, and \emph{every} real frequency $\omega \in \R$,
  \begin{equation}
    \big|\E_{S \sim \mathrm{Bin}(R, 1/2)}\big[P(S)\, e^{i\omega S}\big]\big|^2
    \;\le\; \E\big[|P(S)|^2\big] \cdot \Pr\!\big[\mathrm{Bin}\big(R,\, \sin^2(\omega/2)\big) \le d\big],
    \label{eq:krawtchouk-exact}
  \end{equation}
  with equality over complex polynomials attained by the orthogonal projection of $e^{-i\omega S}$ onto the span of the first $d + 1$ Krawtchouk polynomials.
  Over \emph{real} polynomials $P(S)$ of degree at most $d$, the sharp maximum of $|\E[P(S)e^{i\omega S}]|^2 / \E[P(S)^2]$ is $\max(\Pr[X \le d,\; X\text{ even}],\; \Pr[X \le d,\; X\text{ odd}])$ where $X \sim \mathrm{Bin}(R, \sin^2(\omega/2))$, which is always at most $\Pr[X \le d]$.
  Consequently, for \emph{every} real polynomial $P(S)$ of degree at most $d \le 2\Delta = R/(2D^2)$---without requiring $|P| \le 1$ anywhere---
  \begin{equation}
    \big|\E_{S \sim \mathrm{Bin}(R, 1/2)}\big[P(S)\, \psi(S)\big]\big|
    \;\le\; O(\log D)\, e^{-\Delta/4}\, \sqrt{\E\big[P(S)^2\big]}.
    \label{eq:krawtchouk-psi}
  \end{equation}
  \item[(c)] \emph{(Bernstein $L_\infty$ wall and finite-difference tail explosion.)}
  By Bernstein's inequality, any degree-$d$ polynomial bounded by $1$ on $[-B_{\max}, B_{\max}]$ that oscillates by $\Omega(1)$ across a half-period $[0, D]$ requires $d = \Omega(B_{\max}/D) = \Omega(\sqrt{\Delta n})$.
  Furthermore, on any prespecified linear-dimension flat $w_0 + V$ in the regime $4 \le \alpha < 5$ with $D = \Theta(n^{3/2})$, if a degree-$j$ polynomial $P(S)$ with $j \log R = o(n)$ approximates the aligned harmonic $\sin(\pi(S+1/2)/D)$ within $1/10$ on the typical window $|S - R/2| \le W = C\sqrt{R\log n}$, then $l := \Theta(W/D) = \Theta(\sqrt{\Delta \log n})$ alternating extrema force
  \begin{equation}
    \log \|P\|_2 \;\ge\; l \log\!\left(\frac{\sqrt{R}}{D \sqrt{j}}\right) - O(l),
    \label{eq:fwd-diff-l2}
  \end{equation}
  where $\|P\|_2$ is the empirical $L_2$-norm on $w_0 + V$ (superpolynomial growth $\exp(\Omega(l\log n))$ at $j = O(W/D)$).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(a), each nonzero $w \in \Bit^n$ has $S(w) \sim \mathrm{Bin}(R, 1/2)$, so Hoeffding's inequality gives $\Pr[|S(w) - R/2| > B_{\max}] \le 2 e^{-2 B_{\max}^2 / R} = 2 \cdot 2^{-2n}$; unioning over $2^n - 1$ nonzero vectors gives failure probability $\le 2^{1-n}$.
Set $u := (S - R/2)/B_{\max} \in [-1, 1]$ on $w_1 = 1$ and $\Omega := \pi B_{\max}/D = 2\pi\sqrt{\ln 2}\sqrt{\Delta n}$.
In the Jacobi--Anger expansion $e^{i\Omega u} = J_0(\Omega) + 2\sum_{k=1}^\infty i^k J_k(\Omega) T_k(u)$, the Bessel bound $|J_k(\Omega)| \le \frac{(\Omega/2)^k}{k!} \le (\frac{e\Omega}{2k})^k$ implies that truncating at $d_{\mathrm{ch}} = \lceil e\Omega/2 \rceil + 6$ gives uniform error $< 0.05$ on $[-1, 1]$ for $\sin(\pi(S+1/2)/D) = \sin(\Omega u + \phi_0)$.
Scaling by $1/1.05$ yields $|A| \le 1$ globally.
Under $S \sim \mathrm{Bin}(R, 1/2)$, the fundamental Fourier coefficient of $\psi$ is $c_1 = \frac{4}{M(1 - e(-1/M))}$ with $|c_1| = \frac{2}{M \sin(\pi/M)} \to 2/\pi$, so $\E[\psi(S)\sin(\pi(S+1/2)/D)] = \frac{2}{\pi} \pm O(D^{-2} + e^{-\Omega(\Delta)})$.
Pairwise independence of distinct nonzero codewords on $w_1 = 1$ gives variance at most $2^{1 - n}$, so Chebyshev's inequality transfers this expectation to the empirical mean up to $O(n 2^{-n/2}) = o(1)$ with probability $1 - O(n^{-2})$, giving $|\E[G_H A]| \ge (2/\pi - 0.05 - o(1))/1.05 \ge 0.55$, while multinomial expansion of powers of the rank-$\le R$ matrix $S - R/2$ bounds $\rankR(A) \le \binom{R + d_{\mathrm{ch}}}{d_{\mathrm{ch}}} = 2^{O(\sqrt{\Delta n}\log n)}$.

For~(b), let $\kappa_m(S) := \binom{R}{m}^{-1/2} \sum_{|I|=m} \prod_{\nu \in I} (1 - 2z_\nu)$ ($0 \le m \le R$) be the orthonormal Krawtchouk polynomials under $S \sim \mathrm{Bin}(R, 1/2)$.
For a single fair bit $z_\nu$, $\E[e^{i\omega(z_\nu - 1/2)}] = \cos(\omega/2)$ and $\E[(1 - 2z_\nu) e^{i\omega(z_\nu - 1/2)}] = -i\sin(\omega/2)$.
By independence across $\nu = 1, \dots, R$,
\[
  \alpha_m \;:=\; \E\big[\kappa_m(S)\, e^{i\omega(S - R/2)}\big]
  \;=\; \binom{R}{m}^{1/2} \big(-i\sin(\omega/2)\big)^m \big(\cos(\omega/2)\big)^{R - m}.
\]
Expanding any complex polynomial of degree at most $d$ as $P(S) = \sum_{m=0}^d \beta_m \kappa_m(S)$ with $\sum_{m=0}^d |\beta_m|^2 = \E[|P(S)|^2]$ and applying Cauchy--Schwarz yields
\[
  \big|\E\big[P(S)\, e^{i\omega S}\big]\big|^2
  \;=\; \big|\E\big[P(S)\, e^{i\omega(S - R/2)}\big]\big|^2
  \;\le\; \E\big[|P(S)|^2\big] \sum_{m=0}^d \binom{R}{m} \big(\sin^2(\omega/2)\big)^m \big(\cos^2(\omega/2)\big)^{R - m},
\]
which is~\eqref{eq:krawtchouk-exact}, with equality attained when $\beta_m$ is proportional to $\overline{\alpha_m}$ (i.e., when $P$ is proportional to the orthogonal projection of $e^{-i\omega S}$ onto $\operatorname{span}\{\kappa_0, \dots, \kappa_d\}$).
When $P$ is \emph{real}, every $\beta_m \in \R$, whereas $\alpha_m$ is real for even $m$ and purely imaginary for odd $m$.
Consequently $\E[P(S) e^{i\omega(S - R/2)}]$ splits orthogonally into real (even-$m$) and imaginary (odd-$m$) parts, so Cauchy--Schwarz on each parity gives
\begin{align*}
  \big|\E[P(S) e^{i\omega S}]\big|^2
  &\;=\; \Big|\sum_{\substack{m \le d \\ m\text{ even}}} \beta_m \alpha_m\Big|^2
        + \Big|\sum_{\substack{m \le d \\ m\text{ odd}}} \beta_m \alpha_m\Big|^2 \\
  &\;\le\; \E\big[P(S)^2\big]\,\max\!\big(\Pr[X \le d,\; X\text{ even}],\; \Pr[X \le d,\; X\text{ odd}]\big),
\end{align*}
attained by taking $\beta_m = \alpha_m$ on even $m$ (and $0$ on odd $m$) or $\beta_m = i\alpha_m \in \R$ on odd $m$ (and $0$ on even $m$).
For every odd harmonic $\omega_j = \pi j / D$ of $\psi(S)$ ($1 \le j < 2D$ odd), $\sin(\omega_j/2) \ge \sin(\pi/(2D)) \ge 1/D$, so the binomial mean is $\mu_j = R\sin^2(\omega_j/2) \ge R/D^2 = 4\Delta$.
By the multiplicative Chernoff bound, whenever $d \le 2\Delta \le \mu_j/2$, $\Pr[\mathrm{Bin}(R, \sin^2(\omega_j/2)) \le d] \le e^{-\mu_j/8} \le e^{-\Delta/2}$.
Taking square roots and summing against $\sum_{j\text{ odd}} |c_j| = O(\log D)$ proves~\eqref{eq:krawtchouk-psi}.

For~(c), Bernstein's inequality bounds $\sup_{|t| \le B_{\max}/2} |P'(t)| \le \frac{2d}{\sqrt{3} B_{\max}}$, immediately forcing $d = \Omega(B_{\max}/D) = \Omega(\sqrt{\Delta n})$.
For~\eqref{eq:fwd-diff-l2}, when $j \log R = o(n)$, a union bound costing $\binom{R}{\le 2j} 2^{-\dim V} = 2^{o(n) - \Omega(n)}$ shows that w.h.p.\ every nonempty subset of $\le 2j$ columns has nonzero mask sum on $V$, so the empirical $L_2$-norm of $P(S)$ on $w_0 + V$ equals its independent-sign norm $\|P\|_2 = (\sum_{i=0}^j \binom{R}{i} b_i^2)^{1/2}$ where $P(S) = \sum_{i=0}^j b_i K_i(S)$ and $K_i(S) = \sum_{|I|=i}\prod_{\nu \in I}(1 - 2z_\nu)$.
Select $l + 1$ integer weights $s_0, s_0 + D, \dots, s_0 + l D$ inside $|S - R/2| \le W/2$ near successive positive and negative extrema of $\sin(\pi(S+1/2)/D)$ (each weight occurs on $w_0 + V$ w.h.p.\ by Stirling and pairwise independence).
Their values alternate with magnitude at least $3/4$, so the $l$-th forward difference $\nabla_D^l P(s_0)$ at step $D$ satisfies $|\nabla_D^l P(s_0)| \ge \frac{3}{4} 2^l$.
The generating function of $\nabla_D^l K_i(s_0)$ is $(1 - t)^{s_0}(1 + t)^{R - s_0} \big(((1-t)/(1+t))^D - 1\big)^l$, which vanishes for $i < l$.
Applying Cauchy's integral bound on the circle $|t| = a := \sqrt{i/R}$ for $l \le i \le j$, using $|(1-t^2)^{R/2}| \le \exp(R a^2 / 2)$, $|(1-t)/(1+t)|^{s_0 - R/2} \le \exp(O(Wa))$, $|((1-t)/(1+t))^D - 1|^l \le (C D a \exp(C D a))^l$, and Stirling's $a^{-i} e^{i/2} / \sqrt{\binom{R}{i}} \le \exp(O(\log(i+1) + i^2/R))$ yields
\[
  \frac{|\nabla_D^l K_i(s_0)|}{\sqrt{\binom{R}{i}}}
  \;\le\; \big(C D \sqrt{j/R}\big)^l \exp\!\Big(O\big(\log R + j^2/R + W\sqrt{j/R} + l D \sqrt{j/R}\big)\Big).
\]
In the stated regime ($4 \le \alpha < 5$, $D = \Theta(n^{3/2})$, $j = o(n/\log n)$, $l = \Theta(\sqrt{\Delta \log n})$), the exponential overhead is $\exp(O(l))$.
Applying Cauchy--Schwarz over $l \le i \le j$ to $|\nabla_D^l P(s_0)| \ge \frac{3}{4} 2^l$ gives~\eqref{eq:fwd-diff-l2}.
\end{proof}

Notice also that~\eqref{eq:krawtchouk-psi} rules out bypassing the degree-$\Omega(\Delta)$ threshold even by truncating a Gaussian-windowed sinusoid $e^{-(S - R/2)^2/(2\sigma^2)}\sin(\pi(S - R/2)/D)$ to any real polynomial of degree $d \le 2\Delta$, because~\eqref{eq:krawtchouk-psi} bounds the $L_2$-normalized binomial correlation of \emph{every} degree-$d$ real polynomial with $\psi(S)$ regardless of its construction or pointwise envelope (see Section~\ref{sec:python-verif} for finite numerical Chebyshev-spectrum diagnostics of Gaussian windowing).

\section{Odd-modulus lookups, column collisions and digit ranks}
\label{sec:odd-phase}

\paragraph{Verification scope.}
Lean proves a finite harmonic identity, a coprime lower bound and a lookup guarantee on a prescribed flat.
The converse, parameter regimes, adaptive collision bounds and odd-prime digit ranks are proved in prose.
A result for each prescribed flat fixes the flat before drawing $H$. A simultaneous result holds for every eligible chart after the draw.

\subsection{Odd-modulus harmonics and endpoint regimes}
\label{sec:odd-collapse}

Recall that on $\Z_M$ ($M = 2D$), the discrete Fourier coefficients of $\psi(s) = (-1)^{\lfloor s/D \rfloor}$ vanish at all even indices and equal
\[
  c_j \;=\; \frac{4}{M(1 - e(-j/M))}, \qquad
  |c_j| \;=\; \frac{2}{M|\sin(\pi j/M)|} \qquad (j \text{ odd}),
\]
with $\sum_{j \text{ odd}} |c_j| = O(\log M)$.

\begin{theorem}[Odd-modulus harmonic collapse and sharp scalar boundary]
\label{thm:odd-modulus}
Let $R = \Theta(n^\alpha)$ ($\alpha > 2$), $D = 2^r$, $M = 2D$, and $\Delta = R/M^2 = \omega(\log n)$.
\begin{enumerate}
  \item[(a)] \emph{(Exact binomial harmonic identity and lower bound.)}
  For any odd integer $q \ge 3$, let $1 \le j < M$ satisfy $jq \equiv 1 \pmod M$ and put $t := (jq - 1)/M \in \Z$.
  For $Z \sim \mathrm{Bin}(R, 1/2)$,
  \begin{equation}
    E_q \;:=\; \E\big[\psi(Z)\, e(-tZ/q)\big]
    \;=\; \sum_{a \text{ odd}} c_a \left(\frac{1 + e(a/M - t/q)}{2}\right)^R,
    \label{eq:eq-exact}
  \end{equation}
  and there is an absolute constant $C > 0$ such that
  \begin{equation}
    |E_q| \;\ge\; \frac{2}{M}\exp(-C\Delta / q^2) - O(\log M)\exp(-\Delta / 2).
    \label{eq:eq-lower}
  \end{equation}
  Conversely, every bounded lookup $\Phi(Z \bmod q)$ obeys
  \[
    \big|\E[\psi(Z)\Phi(Z \bmod q)]\big| \;\le\; O(\sqrt{q}\log M)\exp(-2\Delta / q^2).
  \]
  \item[(b)] \emph{(Transfer to $G_H$ on any prescribed flat and deterministic lookup.)}
  Fix any affine flat $w_0 + V \subseteq \Bit^n$ of dimension $m \ge \omega(\log n)$ (for example, the full cube $m = n$ or any prescribed two-party cut).
  Whenever $\Delta / q^2 = O(\log n)$, with probability $1 - o(1)$ over $H$, there exists a deterministic real sign lookup $\Phi : \Z_q \to \{\pm 1\}$ achieving inverse-polynomial correlation
  \[
    \big|\E_{w \in w_0 + V}\big[G_H(w)\, \Phi(S(w) \bmod q)\big]\big|
    \;=\; \Omega\!\left(\frac{1}{M}\exp(-C\Delta / q^2)\right) \;=\; n^{-O(1)}.
  \]
  In particular, fixing all coordinates outside any prescribed two blocks of $n/8$ variables retains at least this signed average for some pin.
  \item[(c)] \emph{(Regimes for a single modulus.)}
  \begin{itemize}
    \item \emph{Moving $D = \Theta(\sqrt{R/n})$ (any fixed $\alpha > 2$, including $R = n^4, n^5, n^6$):} Here $\Delta = \Theta(n)$, and choosing $q = 3^{\lceil (3/4)\log_3 n \rceil}$ yields $\Delta/q^2 = \Theta(n^{-1/2}) = o(1)$ and edge $\Omega(1/M)$.
    \item \emph{Fixed $D = \Theta(n^{3/2})$ and $4 \le \alpha < 5$ (including $R = n^4, n^{4.5}$):} Choosing an odd prime power $q = \Theta(n^\theta)$ with $\theta \in [(\alpha - 3)/2,\, 1)$ (in particular $q = 3^{\lceil (3/4)\log_3 n \rceil}$ gives $\Delta/q^2 = O(1)$ throughout $\alpha \in [4, 9/2]$, and $\Delta/q^2 = o(1)$ whenever $\theta > (\alpha - 3)/2$) yields edge $\Omega(1/M)$.
    Combined with Theorem~\ref{thm:real-qcc} and Corollary~\ref{cor:protocol}, for $C_0 n^4 \le R \le n^{5 - \varepsilon}$ (e.g.\ $R = n^{4.5}$), the approximate real rank and approximate $\gamma_2$-norm are exponential and the entangled communication cost is linear on every legal chart. On any prescribed flat a single odd-modulus lookup still attains edge $\Omega(n^{-3/2})$.
    \item \emph{Fixed $D = \Theta(n^{3/2})$ and $\alpha \ge 5$ (including $R = n^5, n^6$):} Here $\Delta = \Omega(n^2)$, so for every odd modulus $q = O(n/\log n)$ and every dyadic modulus $q \mid D$, $\Delta_q = R/(M q')^2 = \Omega(\log^2 n) = \omega(\log n)$, and by Theorem~\ref{thm:per-column} \emph{all} corresponding scalar and adaptive per-column weighted residue lookups fail with $n^{-\omega(1)}$ edge simultaneously on every legal injective affine chart.
  \end{itemize}
\end{enumerate}
\end{theorem}
\begin{proof}
For~(a), expanding $\psi(Z) = \sum_{a \text{ odd}} c_a e(aZ/M)$ and using $\E[e(\theta Z)] = ((1 + e(\theta))/2)^R$ for $Z \sim \mathrm{Bin}(R, 1/2)$ gives~\eqref{eq:eq-exact} identically.
Notice that $j/M - t/q = 1/(Mq)$, so $|(1 + e(j/M - t/q))/2|^R = |\cos(\pi/(Mq))|^R \ge \exp(-C \Delta / q^2)$ by Taylor's bound near zero, while $|c_j| \ge 2/M$.
For every other odd $a \ne j$ modulo $M$, since $a/M - j/M$ is a nonzero even multiple of $1/M$ (distance $\ge 2/M$), the triangle inequality gives $\normcirc{a/M - t/q} \ge 2/M - 1/(Mq) \ge 5/(3M) > 1/(2M)$.
Using $|\cos(\pi x)| \le \exp(-2\normcirc{x}^2)$ yields~\eqref{eq:eq-lower}.
Conversely, every frequency $u/q$ ($u \in \Z_q$) has distance at least $1/(Mq)$ from every odd frequency $a/M$ (since $q$ is odd and $M$ is even, $a q - u M$ is odd and nonzero), so every character $e(-uZ/q)$ has pairing at most $O(\log M)\exp(-2\Delta/q^2)$, and Parseval bounds the $\ell_1$ Fourier mass of any bounded lookup $\Phi : \Z_q \to [-1, 1]$ by $\sqrt{q}$.

For~(b), on any fixed affine flat $w_0 + V$ of dimension $m$, every nonzero $w \in w_0 + V$ has uniform random codeword $H^\top w \in \Bit^R$, and any two distinct nonzero vectors $w \ne w'$ are linearly independent over $\Bit$, so $H^\top w$ and $H^\top w'$ are \emph{independent}.
Hence the empirical mean $Y := 2^{-m}\sum_{w \in w_0 + V} \psi(S(w)) e(-t S(w)/q)$ satisfies $\E_H[|Y - E_q|^2] \le 2^{-m} + 2^{2 - 2m}$ (accounting for the single possible zero vector $w = 0$), so $|Y - E_q| \le 2^{-m/3}$ with probability $1 - O(2^{-m/3})$.
Rotating $e(-tS/q)$ by a unit complex phase $\zeta$ so $\Re(\zeta Y) = |Y|$ yields a $[-1, 1]$-valued lookup $r \mapsto \Re(\zeta e(-tr/q))$ with correlation $|Y|$; writing any $[-1, 1]$-valued function as an average of thresholded $\{\pm 1\}$ sign functions (or taking $\Phi(r) := \operatorname{sgn}(\sum_{w : S(w) \equiv r} G_H(w))$) produces a deterministic sign lookup $\Phi : \Z_q \to \{\pm 1\}$ retaining at least edge $|Y|$.

Part~(c) follows immediately by substituting $\Delta = R/(4D^2)$ into~(b) and Theorem~\ref{thm:per-column}.
\end{proof}

\begin{remark}[Coprime modulus products as a control]
\label{rem:coprime-control}
Theorem~\ref{thm:per-column} rules out single-modulus lookups (and polynomial-mass sums of them) when $\Delta_q = \omega(\log n)$, but does \emph{not} rule out \emph{products} of characters of coprime moduli.
Indeed, taking $q_1 = 3^a = \Theta(n^{7/8})$ and $q_2 = 5^b = \Theta(n^{7/8})$, each modulus individually satisfies $q_i \ll n/\log n$, yet by B\'ezout's identity their product realizes the character~\eqref{eq:eq-exact} at $q = q_1 q_2 = \Theta(n^{7/4})$, for which $\Delta / q^2 = o(1)$ even at $R = n^5, n^6$ ($D = \Theta(n^{3/2})$).
Expanding the real part as a sum of two products of bounded functions (each an average of sign lookups) shows that a product of just two real residue lookups already collapses $R = n^5, n^6$.
This highlights why single-prime-power test classes versus mixed-characteristic products behave fundamentally differently.
\end{remark}

We also record the three elementary endpoint tests completing the phase diagram:

\begin{proposition}[Central, small-mixing, and small-period positive endpoints]
\label{prop:endpoints}
Let $R = \Theta(n^\alpha)$ ($\alpha > 2$) and $D = 2^r$.
\begin{enumerate}
  \item[(a)] \emph{(Small mixing $1/4 \le \Delta \le C_0 \log n$.)} Either the constant function~$1$ or a single column parity $(-1)^{z_1(w)}$ achieves edge $\Omega(M^{-1}\exp(-C\Delta)) = n^{-O(1)}$ on any prescribed linear-dimension flat w.h.p.
  \item[(b)] \emph{(Central scale $D = \Theta(\sqrt{R})$.)} Whenever $c_1 \le D / \sqrt{R} \le C_1$ for fixed constants $0 < c_1 \le C_1$, some bounded-size product of column parities $\prod_{\nu \in I}(-1)^{z_\nu(w)}$ ($|I| = O_{c_1, C_1}(1)$, a unary sign product on every chart) achieves inverse-polynomial edge $\Omega_{c_1, C_1}(R^{-O_{c_1, C_1}(1)})$ on any prescribed flat w.h.p.
  \item[(c)] \emph{(Small half-period $D \le n / \log^{2+\varepsilon} n$.)} For \emph{every} $H \in \Bit^{n \times R}$, $\mathrm{bit}_r(S(w)) = [z^D]\prod_{\nu=1}^R (1 + z\, z_\nu(w)) \in \Bit$ has raw $\Bit$-degree at most $D$.
  Grouping monomials on any two-party affine chart by the side of smaller degree gives exact binary rank
  \[
    \rk\big(\mathrm{bit}_r(S^{\mathrm{chart}})\big) \;\le\; 2 \sum_{i=0}^{\lfloor D/2 \rfloor} \binom{n}{i} \;=\; 2^{O(D\log(en/D))}.
  \]
  In particular, $D \le n/\log^{2+\varepsilon} n$ yields exact binary log-rank $o(n/\log^{1+\varepsilon/2} n)$ on every chart.
\end{enumerate}
\end{proposition}
\begin{proof}
For~(a), under $Z \sim \mathrm{Bin}(R, 1/2)$, set $A := \E[\psi(Z)]$ and $B := \E[\psi(Z)(-1)^{z_1}]$.
Because $\E[(-1)^{z_1} e(j z_1 / M)] = -i \tan(\pi j/M)\,\E[e(j z_1/M)]$, putting $z := c_1 e(R/(2M)) \cos(\pi/M)^R$ shows that the conjugate fundamental pair $j = \pm 1$ contributes $(2\Re z,\; 2\Im z)$ to $(A,\; B/\tan(\pi/M))$.
For odd centered $3 \le j < M/2$, cancelling the sine factors shows that the ratio of the $j$-th tail term to $|z|$ in both coordinates is at most $(\cos(\pi j/M)/\cos(\pi/M))^{R - 1} \le \exp(-\frac{\pi^2}{2}(R - 1)(j^2 - 1)/M^2)$ (since $(\ln \cos u)' = -\tan u \le -u$).
Summing over all $|j| \ge 3$ gives less than $1/10$ for large $M$ when $\Delta \ge 1/4$, leaving $\max(|A|, |B|) \gtrsim M^{-1}\exp(-C\Delta)$; pairwise independence transfers this to any fixed flat.

For~(b), standardize $X := (2Z - R)/\sqrt{R}$.
Along any convergent subsequence of $(D/\sqrt{R},\, (R/2 \bmod 2D)/(2D))$ in the compact set $[c_1, C_1] \times [0, 1]$ (bounded away from zero), the central limit theorem (truncating tails by the uniform subgaussian binomial bound and excising tiny neighborhoods of the finitely many jumps) shows that $\E[\psi(Z) X^k]$ converges to the $k$-th moment of the limiting signed Gaussian density.
Not all limiting moments can vanish (otherwise the entire moment generating function would vanish, contradicting Fourier uniqueness); compactness yields a uniform bounded degree $k \le K(c_1, C_1)$ and a uniform positive lower bound on $|\E[\psi(Z) X^k]|$.
Since $2z_\nu - 1 = -(-1)^{z_\nu}$, expanding $X^k = (-1)^k R^{-k/2}(\sum_{\nu=1}^R (-1)^{z_\nu})^k$ has $\ell_1$-mass at most $R^{k/2}$, so some parity product of size $\le K(c_1, C_1)$ retains edge $\Omega_{c_1, C_1}(R^{-K(c_1, C_1)/2})$ and transfers by pairwise independence.

For~(c), Lucas's theorem over $\Bit$ gives $\mathrm{bit}_r(S) = \binom{S}{D} \bmod 2 = [z^D]\prod_{\nu=1}^R (1 + z\, z_\nu)$, a polynomial of degree at most $D$ in the affine linear forms $z_\nu(w)$.
Every monomial of degree $\le D$ in $(x, y)$ has degree $\le \lfloor D/2 \rfloor$ in $x$ or in $y$; factoring out the smaller-degree side yields rank at most $2\sum_{i \le D/2}\binom{n}{i}$.
\end{proof}

\subsection{Sharp Adaptive Column Annihilation and Collisions}
\label{sec:annihilation}

On a fixed projection onto a $b$-dimensional subspace, a polynomial number $R$ of columns experiences zero collisions with probability $1 - O(R^2 2^{-b})$.
When the adversary may choose the $b$-dimensional subspace \emph{adaptively after observing $H$}, however, columns can be annihilated or forced to collide in numbers growing linearly with the codimension $d := n - b$ plus an exact logarithmic excess.

\begin{theorem}[Optimal adaptive column annihilation and collisions]
\label{thm:annihilation}
Fix $\alpha \ge 2$, let $R = \Theta(n^\alpha)$, and fix a dimension $b = \lceil n/8 \rceil$ or $\lceil n/4 \rceil$, setting codimension $d := n - b$.
For any $b$-dimensional direction subspace $U \subseteq \Bit^n$, restrict the $R$ column masks $h_1, \dots, h_R$ to $U^*$ (equivalently, project modulo $U^\perp$ of dimension $d$).
Define:
\begin{itemize}
  \item $K(U)$: the number of columns annihilated ($h_\nu|_U = 0$);
  \item $E(U)$: the minimum number of columns deleted to leave only distinct nonzero restrictions (equivalently, the total forest size across fibers after adjoining a zero vertex);
  \item $A(U)$: the number of columns whose restriction is either zero or collides with another column.
\end{itemize}
Maximizing each statistic separately over all $b$-dimensional subspaces $U \subseteq \Bit^n$, with probability $1 - o(1)$ over $H$:
\begin{equation}
  \begin{split}
    \max_U K(U) &\;=\; d + \Big(\frac{(\alpha - 1)d}{b} + o(1)\Big)\log n, \\
    \max_U E(U) &\;=\; d + \Big(\frac{(2\alpha - 1)d}{b} + o(1)\Big)\log n, \\
    \max_U A(U) &\;=\; 2d + \Big(\frac{2(2\alpha - 1)d}{b} + o(1)\Big)\log n.
  \end{split}
  \label{eq:thm-annihilation}
\end{equation}
Furthermore, the maximum number of unordered colliding pairs is $(1/2 + o(1)) d^2$.
\end{theorem}
\begin{proof}
\emph{Upper bounds.}
Adjoin a zero vertex $0$ to $[R]$ and choose a spanning tree in each fiber of $h_\nu|_U$ (attaching the zero fiber to $0$).
The total number of edges in this forest is exactly $E(U)$.
By repeatedly pruning leaves, the $s$ incidence vectors of any fixed forest of $s$ edges (with vertex $0$ omitted) are linearly independent in $\Bit^R$, so the $s$ corresponding column differences are independent uniform vectors in $\Bit^n$.
The number of $d$-dimensional annihilators $U^\perp \subseteq \Bit^n$ is the Gaussian binomial coefficient $\binom{n}{d}_2 \le 4 \cdot 2^{bd}$ (using $\prod_{i=1}^\infty (1 - 2^{-i}) = \frac{1}{2}\cdot\frac{3}{4}\prod_{i \ge 3}(1 - 2^{-i}) > \frac{3}{8}(1 - \sum_{i\ge 3} 2^{-i}) = \frac{9}{32} > \frac{1}{4}$).
For a fixed annihilator $U^\perp$, each of the $s$ independent differences lies in $U^\perp$ with probability $2^{-b}$, giving
\[
  \Pr\big[\max_U E(U) \ge s\big] \;\le\; 4 \cdot 2^{-b(s - d)} \binom{\binom{R+1}{2}}{s},
  \qquad
  \Pr\big[\max_U K(U) \ge s\big] \;\le\; 4 \cdot 2^{-b(s - d)} \binom{R}{s}.
\]
Setting $s = d + a$ with $a = O(\log n)$, $\log \binom{R}{s} = (\alpha - 1) d \log n + O(n + \log^2 n)$ and $\log \binom{\binom{R+1}{2}}{s} = (2\alpha - 1) d \log n + O(n + \log^2 n)$.
Choosing $a = ((\alpha - 1)d/b + \varepsilon)\log n$ (resp.\ $((2\alpha - 1)d/b + \varepsilon)\log n$) makes both probabilities $o(1)$ for every fixed $\varepsilon > 0$.
Since $A(U) \le 2 E(U)$ and the number of colliding pairs is at most $\binom{E(U) + 1}{2}$, this proves all four upper bounds.
(For the colliding-pair lower bound, annihilating the $d$ differences of $d + 1$ columns makes all $d + 1$ identical, giving $\binom{d+1}{2} = (1/2 + o(1))d^2$ pairs deterministically.)

\emph{Matching lower bounds via second moment on random relation spaces.}
Treat singletons ($j = 1$, for $K$) and disjoint pairs ($j = 2$, for $E$ and $A$) simultaneously.
Fix any small $\varepsilon > 0$ and set
\[
  a \;:=\; \left\lfloor \Big(\frac{(j\alpha - 1)d}{b} - \varepsilon\Big)\log n \right\rfloor,
  \qquad
  s \;:=\; d + a.
\]
Independently of $H$, sample an ordered list of $s$ disjoint $j$-element objects from $[R]$ uniformly at random, assign each object an independent uniform label in $\Bit^a$, and form the $a \times R$ binary matrix placing each object's label on all $j$ of its vertices (and zeros outside the $js$ chosen vertices).
Let $U_{\mathrm{rel}} \subseteq \Bit^R$ be its row space.
Condition this experiment on the event $\mathcal{G}$ that for every surjective linear map $F : \Bit^a \to \Bit^t$ ($1 \le t \le a$), at least $s(1 - 2^{-t} - s^{-1/3})$ objects have nonzero image under $F$ (\emph{active} objects), and every color in $\Bit^t$ receives at most $L_t := 2 s 2^{-t} + \lceil \log^3 n \rceil$ objects.
By Hoeffding's inequality and a standard Chernoff tail union-bounded over all $2^{O(\log^2 n)}$ maps and colors, $\Pr[\mathcal{G}] = 1 - o(1)$ (and $t = 1$ forces $\dim U_{\mathrm{rel}} = a$).
Conditioning on $\mathcal{G}$ multiplies upper-bound probabilities by at most~$2$.

For a given $H$, let $Z(H) := \Pr[U_{\mathrm{rel}} \subseteq \ker H \mid \mathcal{G}]$.
Since $\dim U_{\mathrm{rel}} = a$, $\E_H[Z] = 2^{-na}$, and for two independent conditioned draws $U_1, U_2$,
\begin{equation}
  \frac{\E_H[Z^2]}{(\E_H[Z])^2} \;=\; \E_{U_1, U_2}\!\left[2^{n \dim(U_1 \cap U_2)}\right].
  \label{eq:second-moment-rel}
\end{equation}
Condition on $U_1$.
If $\dim(U_1 \cap U_2) \ge t$ ($1 \le t \le a$), there exist surjections $F, G : \Bit^a \to \Bit^t$ displaying the same ordered basis of common rows (at most $2^{2at} = 2^{O(\log^2 n)}$ pairs $(F, G)$).
For fixed $(F, G)$, $U_1$ has $k \ge s(1 - 2^{-t} - s^{-1/3})$ active objects under $F$.
To match all $R$ columns of $F(U_1)$, the second placement $U_2$ must cover precisely those $jk$ active vertices by $k$ of its objects grouped within identical $F$-colors, and all remaining vertices of $U_2$ must map to $0$ under $G$.
For $j = 1$, assigning the $k$ specified vertices to $k$ of $U_2$'s $s$ slots has probability at most $(s / (R - 2s))^k$.
For $j = 2$, partitioning the $2k$ active vertices into $k$ intra-color pairs (at most $2 L_t$ partners for the first remaining vertex at each step), assigning the $k$ pairs to $k$ distinct slots ($s^k$ ways), and choosing their order ($2^k$ ways) bounds the placement probability by $(4 s L_t / (R - 2s)^2)^k$.
Given any compatible placement, matching all $s$ independent $G$-images has probability $2^{-st}$ before conditioning on $\mathcal{G}$.
Multiplying by $2^{nt}$ and taking $\log_2$, the $t$-th summand of~\eqref{eq:second-moment-rel} is at most
\[
  O(\log^2 n) + (b - a) t - s\big(1 - 2^{-t} - o(1)\big)\log n \cdot
  \begin{cases}
    \alpha - 1 - o(1) & (j = 1), \\
    2\alpha - 2 + \min(1,\, t/\log n) - o(1) & (j = 2).
  \end{cases}
\]
For $1 \le t \le \log n$, using $1 - 2^{-t} \ge 1/2$, $d/b \ge 3 - o(1)$, and $\alpha \ge 2$ shows that even the $j = 1$ penalty is at least $(3/2 - o(1)) b \log n$ while $(b - a)t \le b \log n$.
For $t > \log n$, $1 - 2^{-t} = 1 - o(1)$ and the penalty coefficient is $(j\alpha - 1 - o(1))$, exceeding $(b - a)t$ by the slack $\varepsilon b \log n$ since $s \ge d$ and $t \le a$.
Hence~\eqref{eq:second-moment-rel} equals $1 + o(1)$, so $Z(H) > 0$ with probability $1 - o(1)$ by Paley--Zygmund.
Whenever $U_{\mathrm{rel}} \subseteq \ker H$, the $s$ object vectors (columns for $j = 1$, pair differences for $j = 2$) satisfy $a$ independent linear relations (since disjoint incidences lift relation coefficients injectively), so their span has dimension at most $s - a = d$.
Taking $U^\perp$ to contain this span gives $K(U) \ge s$ (for $j = 1$) and $E(U) \ge s$, $A(U) \ge 2s$ (for $j = 2$), completing the proof of~\eqref{eq:thm-annihilation}.
\end{proof}

\begin{corollary}[Two-sided split and spectral residual of the score $S$]
\label{cor:split-score}
For $b = \lceil n/8 \rceil$, the maximum number of columns in $U_x^\perp \cup U_y^\perp$ over disjoint $b$-spaces $U_x \cap U_y = \{0\}$ is $2(n - b) + (2(\alpha - 1)(n - b)/b + o(1))\log n$ w.h.p.
Consequently, on every legal two-party affine chart, after deleting $O(n)$ columns the remaining $R - O(n)$ column masks are nonzero and distinct on \emph{each} side, so every real rank-$u$ approximation to the centered score $S(x, y) - R/2$ has mean-squared error at least $\max(0, R - u - O(n))/4$.
\end{corollary}
\begin{proof}
The upper bound adds two single-side bounds from Theorem~\ref{thm:annihilation}; for the lower bound, split $[R]$ into two halves and pick uniform independent maximizers $U_x, U_y$ for the two halves (each marginal is uniform by $GL_n(\Bit)$-invariance, so $U_x \cap U_y = \{0\}$ with probability $1 - O(2^{2b - n})$).
Split $S(x, y) - R/2 = S_{\mathrm{ret}}(x, y) + S_{\mathrm{del}}(x, y)$ into the $R' = R - r_{\mathrm{del}}$ retained columns and $r_{\mathrm{del}} = O(n)$ deleted columns (so $\rankR(S_{\mathrm{del}}) \le r_{\mathrm{del}}$).
On the retained $R'$ columns, the Walsh characters $\chi_{a_\nu}(x)$ and $\chi_{b_\nu}(y)$ are orthonormal on each side, giving $S_{\mathrm{ret}}$ exactly $R'$ normalized singular values equal to $1/2$.
For any real matrix $A$ of rank at most $u$, the matrix $A - S_{\mathrm{del}}$ has rank at most $u + r_{\mathrm{del}}$, so Eckart--Young applied to $S_{\mathrm{ret}}$ gives mean-squared error $\E[(S - R/2 - A)^2] = \E[(S_{\mathrm{ret}} - (A - S_{\mathrm{del}}))^2] \ge \max(0, R' - u - r_{\mathrm{del}})/4 = \max(0, R - u - O(n))/4$.
\end{proof}

\subsection{Actual Odd-Prime Ranks of Binomial Score Digits}
\label{sec:odd-digits}

Beyond the score itself, short-relation cleansing gives exact lower bounds on the $\F_p$-ranks of all low-order binomial digits $\binom{S(x,y)}{t} \bmod p$ simultaneously across every affine chart and every odd prime~$p$:

\begin{theorem}[Actual odd-prime ranks of binomial score digits]
\label{thm:odd-digits}
Fix $\alpha > 2$ and let $R = \Theta(n^\alpha)$.
Set $T_0 := \lfloor c_\alpha n / \log n \rfloor$ for a sufficiently small fixed constant $c_\alpha > 0$.
With probability $1 - o(1)$ over $H$, simultaneously on \emph{every} legal two-party affine chart, for \emph{every} odd prime $p$ and \emph{every} integer $1 \le t \le T_0$,
\begin{equation}
  \rankFp\!\left[\binom{S(x, y)}{t} \bmod p\right] \;\ge\; \binom{R - O(n T_0)}{t},
  \label{eq:odd-digits}
\end{equation}
and the same lower bound holds for any $\F_p$-linear combination of $\binom{S}{0}, \dots, \binom{S}{t}$ with nonzero leading coefficient.
In particular, at $t = p^j$, these are the actual base-$p$ digit ranks of $S(x, y)$.
\end{theorem}
\begin{proof}
As in Step~1 of Theorem~\ref{thm:central-transition}, on each side of a legal chart (dimension $\ge b = \lceil n/8 \rceil$), consider the span in $\Bit^R$ of all binary linear relations of weight at most $2 T_0$ among its projected column masks.
Choosing $c_\alpha > 0$ small enough ensures $\sum_{i \le 2T_0}\binom{R}{i} \le 2^{b/2}$.
For any fixed side, $l$ specified independent short relations occur with probability at most $2^{-bl}$, so choosing $l = C n$ with $C$ large enough beats the $2^{O(n^2)}$ choices of charts and sides: $(2^{b/2})^l \cdot 2^{-bl} \cdot 2^{O(n^2)} = 2^{O(n^2) - C b n / 2} = o(1)$.
Thus w.h.p.\ on every chart, the union of supports of a short-relation basis on the $x$-side and on the $y$-side involves at most $4 l T_0 = O(n T_0)$ column indices.
Call the remaining $R' = R - O(n T_0)$ column indices \emph{clean}.

Over any odd prime field $\F_p$, $2$ is invertible and the Walsh--Hadamard change of basis is invertible on both sides.
Write $z_\nu(x, y) = \frac{1}{2}(1 - \sigma_\nu \chi_{a_\nu}(x) \chi_{b_\nu}(y)) \in \F_p$, where $\sigma_\nu = (-1)^{h_\nu^\top w_0} \in \{\pm 1\}$.
Expand $\binom{S}{t} = \sum_{|I| = t} \prod_{\nu \in I} z_\nu$ in the Walsh basis.
For each clean $t$-subset $I$, consider the Walsh entry indexed by row character $\sum_{\nu \in I} a_\nu$ and column character $\sum_{\nu \in I} b_\nu$.
If another subset $J$ with $|J| \le t$ produced the same row or column character sum, then the symmetric difference $I \triangle J$ would be a binary relation of weight at most $2t \le 2T_0$ meeting a clean index (unless $J = I$), contradicting the definition of clean indices.
Therefore the $\binom{R'}{t} \times \binom{R'}{t}$ Walsh submatrix indexed by clean $t$-subsets is \emph{strictly diagonal} with nonzero diagonal entries $(-1/2)^t \prod_{\nu \in I} \sigma_\nu \in \F_p^\times$, and every lower-order term $\binom{S}{t'}$ ($t' < t$) vanishes identically on this minor.
This proves~\eqref{eq:odd-digits}; at $t = p^j$, Lucas's theorem identifies $\binom{S}{p^j} \bmod p = [X^{p^j}](1 + X)^S$ as the $j$-th base-$p$ digit of $S$.
\end{proof}

\subsection{Consolidated Phase Diagram for \texorpdfstring{$G_H$}{GH}}
\label{sec:phase-table}

Table~\ref{tab:phase} collects the estimates of Sections~\ref{sec:rigidity}--\ref{sec:real-qcc} and Appendices~\ref{sec:per-column}--\ref{sec:odd-phase}.

\begin{table}[t]
\centering
\caption{Consolidated phase diagram of full-rank $G_H(w) = (-1)^{\mathrm{bit}_r(|H^\top w|)} \in \MAJ^3[\poly(n)]$ for $R = \Theta(n^\alpha)$, $D = 2^r = \Theta(n^\beta)$ ($\Delta = R/(4D^2) = \Theta(n^{\alpha - 2\beta})$). Fixed-flat lookups concern a prescribed flat. The communication bounds use Corollary~\ref{cor:protocol} or its external input~\eqref{eq:qcc-bound}.}
\label{tab:phase}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.19\textwidth} >{\raggedright\arraybackslash}p{0.24\textwidth} >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
Regime ($R$, $D$) & Approx.\ real rank / $\gamma_2$ / $Q_\varepsilon^*$ & Odd-modulus \& simple tests & All-affine $\Bit$-rigidity \& hybrid status \\
\midrule
$D \le n/\log^{2+\varepsilon} n$ (growing $D$) & $2^{\Theta(n)}$ / $\Theta(n)$ when $\Delta = \Omega(n)$ (Thm.~\ref{thm:real-qcc}) or $\alpha > 3$ with $D \le C\sqrt{R}$ (Thm.~\ref{thm:central-transition}) & Exact binary degree $\le D$ (Prop.~\ref{prop:endpoints}(c)) & Collapses to exact $\rk \le 2^{O(D\log(en/D))}$ on all charts \\
$R \le c n^4 / \log^2 n$, $D \asymp n^{3/2}$ ($\Delta = \omega(\log n)$, $\Delta \ll n/\log^2 n$) & Correlated ($|\E| \ge 0.55$) bounded matrix on $w_1=1$ of real rank $2^{O(\sqrt{\Delta n}\log n)}$ (Thm.~\ref{thm:chebyshev-krawtchouk}(a); not entrywise) & Fixed-flat odd residue lookup succeeds (Thm.~\ref{thm:odd-modulus}) & $\rk + 2 = \Omega(\gamma\sqrt{nR/\log(2/\gamma)})$ (Thm.~\ref{thm:superquad-rigidity}) \\
$R = n^4$, $D \asymp n^{3/2}$ ($\Delta \asymp n$) & \textbf{$2^{\Theta(n)}$ / $\Theta(n)$} (Thm.~\ref{thm:real-qcc}); $s$-party $B_0 = 2^{-\Omega_p(n)}$ & Fixed-flat odd lookup succeeds at $q = 3^{\lceil (3/4)\log_3 n \rceil}$ (Thm.~\ref{thm:odd-modulus}) & Const-edge $\rk = \Omega(n^{5/2})$; corr.\ $\le n^{-\omega(1)}$ for $\rk = o(n^2/\log n)$ (no $n^{-O(1)}$ edge) \\
$R = n^{4.5}$, $D \asymp n^{3/2}$ ($\Delta \asymp n^{3/2}$) & \textbf{$2^{\Theta(n)}$ / $\Theta(n)$} (Thm.~\ref{thm:real-qcc}) & Fixed-flat odd lookup succeeds at $q = 3^{\lceil (3/4)\log_3 n \rceil}$ (Thm.~\ref{thm:odd-modulus}) & Const-edge $\rk = \Omega(n^{11/4})$; hybrid trade-offs~\eqref{eq:hybrid-pareto} ($\rho \le c_2 b^2$) and~\eqref{eq:hybrid-superquad} (Thm.~\ref{thm:real-qcc}(c)) \\
\textbf{$R = n^5, n^6$, $D \asymp n^{3/2}$} ($\Delta \asymp n^2, n^3$) & \textbf{$2^{\Theta(n)}$ / $\Theta(n)$} (two-party, all charts) and $s$-party $B_0 = 2^{-\Omega_p(n)}$ (Thms.~\ref{thm:real-qcc}, \ref{thm:multiparty-grid}) & \textbf{Fail} ($n^{-\omega(1)}$) for all odd $q = O(n/\log n)$ and dyadic $q \mid D$, even adaptive per-column (Thm.~\ref{thm:per-column}) & Const-edge $\rk = \Omega(n^3), \Omega(n^{7/2})$; RM deg $< \log n - 4\log\log n$ fails; exp.\ $\Bit$-rank \textbf{open} \\
Moving $D \asymp \sqrt{R/n}$ (any fixed $\alpha > 2$) & \textbf{$2^{\Theta(n)}$ / $\Theta(n)$} (Thm.~\ref{thm:real-qcc}) & Fixed-flat odd lookup succeeds at $q = 3^{\lceil (3/4)\log_3 n \rceil}$ (Thm.~\ref{thm:odd-modulus}) & Const-edge $\rk = \Omega(n^{(\alpha+1)/2})$ (for any fixed $c$, pick $\alpha > 2c-1$ to exceed $(\log \Nmat)^c$) \\
Central $D \asymp \sqrt{R}$ ($\alpha > 3$) & \textbf{$2^{\Theta(n)}$ / $\Theta(n)$} entrywise via dual bins (Thm.~\ref{thm:central-transition}) & Fixed-flat bounded parity product succeeds (Prop.~\ref{prop:endpoints}(b)) & Weak unary correlation survives; entrywise real compression still $2^{\Theta(n)}$ \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\setlength{\bibsep}{2pt plus 0.5pt}
\bibliographystyle{plainnat}
\bibliography{references}

\begin{thebibliography}{23}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Alman(2026)]{Alman26}
Josh Alman.
\newblock Superlogarithmic-rank matrix rigidity of the {Walsh--Hadamard} matrix
  over {$\mathbb{F}_3$}.
\newblock Preprint arXiv:2608.06592v1, 2026.

\bibitem[Alman and Chen(2019)]{AlmanChen19}
Josh Alman and Lijie Chen.
\newblock Efficient construction of rigid matrices using an {$\mathrm{NP}$}
  oracle.
\newblock In \emph{Proceedings of the 60th Annual IEEE Symposium on Foundations
  of Computer Science (FOCS 2019)}, pages 1034--1055, 2019.
\newblock \doi{10.1109/FOCS.2019.00067}.
\newblock Journal version in \emph{SIAM Journal on Computing},
  54(4):FOCS19-102--FOCS19-134, 2025.

\bibitem[Alman and Liang(2025)]{AlmanLiang25}
Josh Alman and Jingxun Liang.
\newblock Tight matrix rigidity of {Walsh--Hadamard} and distance matrices at
  logarithmic rank.
\newblock In \emph{Proceedings of the 57th Annual ACM Symposium on Theory of
  Computing (STOC 2025)}, 2025.
\newblock Preprint arXiv:2502.19580v1.

\bibitem[Alon et~al.(2009)Alon, Panigrahy, and Yekhanin]{APY09}
Noga Alon, Rina Panigrahy, and Sergey Yekhanin.
\newblock Deterministic approximation algorithms for the nearest codeword
  problem.
\newblock In \emph{Approximation, Randomization, and Combinatorial
  Optimization: Algorithms and Techniques (APPROX/RANDOM 2009)}, volume 5687 of
  \emph{Lecture Notes in Computer Science}, pages 339--351, 2009.
\newblock \doi{10.1007/978-3-642-03685-9_26}.

\bibitem[Bhangale et~al.(2020)Bhangale, Harsha, Paradise, and Tal]{BHPT20}
Amey Bhangale, Prahladh Harsha, Orr Paradise, and Avishay Tal.
\newblock Rigid matrices from rectangular {PCPs} or: Hard claims have complex
  proofs.
\newblock In \emph{Proceedings of the 61st Annual IEEE Symposium on Foundations
  of Computer Science (FOCS 2020)}, pages 858--869, 2020.
\newblock \doi{10.1109/FOCS46700.2020.00084}.
\newblock Preprint arXiv:2005.03123.

\bibitem[Bhrushundi et~al.(2020)Bhrushundi, Harsha, Hatami, Kopparty, and
  Kumar]{BHHKK20}
Abhishek Bhrushundi, Prahladh Harsha, Pooya Hatami, Swastik Kopparty, and
  Mrinal Kumar.
\newblock On multilinear forms: Bias, correlation, and tensor rank.
\newblock In \emph{Approximation, Randomization, and Combinatorial
  Optimization: Algorithms and Techniques (APPROX/RANDOM 2020)}, volume 176 of
  \emph{Leibniz International Proceedings in Informatics (LIPIcs)}, pages
  29:1--29:23, 2020.
\newblock \doi{10.4230/LIPIcs.APPROX/RANDOM.2020.29}.
\newblock Preprint arXiv:1804.09124.

\bibitem[Brassard et~al.(2002)Brassard, H{\o}yer, Mosca, and Tapp]{BHMT02}
Gilles Brassard, Peter H{\o}yer, Michele Mosca, and Alain Tapp.
\newblock Quantum amplitude amplification and estimation.
\newblock In \emph{Quantum Computation and Information}, volume 305 of
  \emph{Contemporary Mathematics}, pages 53--74. American Mathematical Society,
  2002.
\newblock \doi{10.1090/conm/305/05215}.

\bibitem[Chen and Lyu(2021)]{ChenLyu21}
Lijie Chen and Xin Lyu.
\newblock Inverse-exponential correlation bounds and extremely rigid matrices
  from a new derandomized {XOR} lemma.
\newblock In \emph{Proceedings of the 53rd Annual ACM SIGACT Symposium on
  Theory of Computing (STOC 2021)}, pages 761--771, 2021.
\newblock \doi{10.1145/3406325.3451132}.

\bibitem[Friedman(1993)]{Friedman93}
Joel Friedman.
\newblock A note on matrix rigidity.
\newblock \emph{Combinatorica}, 13\penalty0 (2):\penalty0 235--239, 1993.
\newblock \doi{10.1007/BF01303207}.

\bibitem[Goldreich and Tal(2018)]{GoldreichTal18}
Oded Goldreich and Avishay Tal.
\newblock Matrix rigidity of random {Toeplitz} matrices.
\newblock \emph{Computational Complexity}, 27\penalty0 (2):\penalty0 305--350,
  2018.
\newblock \doi{10.1007/s00037-016-0144-9}.

\bibitem[Grothendieck(1953)]{Grothendieck53}
Alexander Grothendieck.
\newblock R\'esum\'e de la th\'eorie m\'etrique des produits tensoriels
  topologiques.
\newblock \emph{Boletim da Sociedade de Matem\'atica de S\~ao Paulo},
  8:\penalty0 1--79, 1953.

\bibitem[John(1948)]{John48}
Fritz John.
\newblock Extremum problems with inequalities as subsidiary conditions.
\newblock In \emph{Studies and Essays Presented to {R.} {Courant} on his 60th
  Birthday}, pages 187--204. Interscience Publishers, New York, 1948.

\bibitem[Kominers and Thaler(2026)]{KominersThaler26}
Scott~Duke Kominers and Justin Thaler.
\newblock Inner product is outside the communication polynomial hierarchy.
\newblock Preprint
  \href{https://hexagonmath.org/2612.01917v1}{hexagon:2612.01917v1}, 2026.

\bibitem[Krivine(1979)]{Krivine79}
Jean-Louis Krivine.
\newblock Constantes de {Grothendieck} et fonctions de type positif sur les
  sph\`eres.
\newblock \emph{Advances in Mathematics}, 31\penalty0 (1):\penalty0 16--30,
  1979.
\newblock \doi{10.1016/0001-8708(79)90017-3}.

\bibitem[Lee and Shraibman(2009{\natexlab{a}})]{LeeShraibman09CCC}
Troy Lee and Adi Shraibman.
\newblock An approximation algorithm for approximation rank.
\newblock In \emph{Proceedings of the 24th Annual IEEE Conference on
  Computational Complexity (CCC 2009)}, pages 351--357, 2009{\natexlab{a}}.
\newblock \doi{10.1109/CCC.2009.25}.
\newblock Preprint arXiv:0809.2093.

\bibitem[Lee and Shraibman(2009{\natexlab{b}})]{LeeShraibman09Survey}
Troy Lee and Adi Shraibman.
\newblock Lower bounds in communication complexity.
\newblock \emph{Foundations and Trends in Theoretical Computer Science},
  3\penalty0 (4):\penalty0 263--399, 2009{\natexlab{b}}.
\newblock \doi{10.1561/0400000040}.

\bibitem[Linial and Shraibman(2009)]{LinialShraibman09}
Nati Linial and Adi Shraibman.
\newblock Lower bounds in communication complexity based on factorization
  norms.
\newblock \emph{Random Structures \& Algorithms}, 34\penalty0 (3):\penalty0
  368--394, 2009.
\newblock \doi{10.1002/rsa.20232}.
\newblock Preliminary version in STOC 2007.

\bibitem[Lokam(2009)]{Lokam09}
Satyanarayana~V. Lokam.
\newblock Complexity lower bounds using linear algebra.
\newblock \emph{Foundations and Trends in Theoretical Computer Science},
  4\penalty0 (1--2):\penalty0 1--155, 2009.
\newblock \doi{10.1561/0400000011}.

\bibitem[Nayak and Wu(1999)]{NayakWu99}
Ashwin Nayak and Felix Wu.
\newblock The quantum query complexity of approximating the median and related
  statistics.
\newblock In \emph{Proceedings of the 31st Annual ACM Symposium on Theory of
  Computing (STOC 1999)}, pages 384--393, 1999.
\newblock \doi{10.1145/301250.301349}.

\bibitem[Razborov(1989)]{Razborov89}
Alexander~A. Razborov.
\newblock On rigid matrices.
\newblock Technical report, Steklov Mathematical Institute, Moscow, 1989.
\newblock In Russian.

\bibitem[Shokrollahi et~al.(1997)Shokrollahi, Spielman, and Stemann]{SSS97}
M.~Amin Shokrollahi, Daniel~A. Spielman, and Volker Stemann.
\newblock A remark on matrix rigidity.
\newblock \emph{Information Processing Letters}, 64\penalty0 (6):\penalty0
  283--285, 1997.
\newblock \doi{10.1016/S0020-0190(97)00190-7}.

\bibitem[Valiant(1977)]{Valiant77}
Leslie~G. Valiant.
\newblock Graph-theoretic arguments in low-level complexity.
\newblock In \emph{Mathematical Foundations of Computer Science (MFCS 1977)},
  volume~53 of \emph{Lecture Notes in Computer Science}, pages 162--176, 1977.
\newblock \doi{10.1007/3-540-08353-7_135}.

\bibitem[Zhou and Li(2026)]{ZhouLi26CharRigid}
Hanchao Zhou and Jialei Li.
\newblock {CharRigid}: Explicit superlogarithmic matrix rigidity over finite
  fields.
\newblock Preprint
  \href{https://arxiv.org/abs/2612.18599v2}{arXiv:2612.18599v2}, 2026.

\end{thebibliography}

\end{document}